\documentclass[11pt,a4paper]{article}

\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage[english]{babel}
\usepackage{lmodern,microtype,graphicx}
\usepackage{amsmath,amssymb,amsthm,booktabs,array}
\usepackage[margin=2.5cm]{geometry}
\usepackage{xcolor,framed}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds,calc,patterns}
\usepackage{pgfplots}
\pgfplotsset{compat=1.17, illustration/.style={
  width=7.4cm, height=5.8cm, axis lines=left, axis line style={black!45,-}, tick style={black!45},
  grid=major, major grid style={black!10, line width=.4pt}, scaled ticks=false,
  tick label style={font=\footnotesize, /pgf/number format/fixed}, label style={font=\small}, title style={font=\small},
  legend style={draw=black!16, fill=white, fill opacity=0.94, rounded corners=1.5pt, inner sep=2.5pt, font=\scriptsize}, legend cell align=left}}
\definecolor{seriesone}{HTML}{257DE0}
\definecolor{seriestwo}{HTML}{F47230}
\definecolor{seriesthree}{HTML}{00B894}
\definecolor{seriesfour}{HTML}{5B4B8A}
\definecolor{seriesfive}{HTML}{A63A50}
\tikzset{series/.style={line width=1.2pt, line join=round, line cap=round}, reference/.style={black!55, line width=.85pt, dash pattern=on 4pt off 2.7pt}}
\usepackage{hyperref}

\definecolor{linkcolor}{HTML}{0F4F9E}
\hypersetup{
  colorlinks=true, linkcolor=linkcolor, citecolor=linkcolor, urlcolor=linkcolor,
  pdfauthor={Adrien Portier},
  pdftitle={The Expected Maximum of Gaussian Variables by Multiple Polylogarithms}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}{Definition}[section]
\newtheorem{example}{Example}[section]
\theoremstyle{remark}
\newtheorem{remark}{Remark}[section]
\numberwithin{equation}{section}

\newcommand{\oointerval}[2]{\mathopen{]}#1,#2\mathclose{[}}
\newcommand{\cointerval}[2]{\mathopen{[}#1,#2\mathclose{[}}
\newcommand{\PP}{\mathrm{P}}
\newcommand{\EE}{\mathrm{E}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\defeq}{\triangleq}

\newcommand{\eps}{\varepsilon}

\newenvironment{mainresult}
  {%
   \MakeFramed{\advance\hsize-\width\FrameRestore}}
  {\endMakeFramed}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\Cov}{\operatorname{Cov}}
\newcommand{\sgn}{\operatorname{sgn}}
\newcommand{\Li}{\operatorname{Li}}
\newcommand{\ii}{\mathrm i}
\newcommand{\ind}[1]{\mathbf 1_{#1}}

\title{The Expected Maximum of Gaussian Variables\\ by Multiple Polylogarithms}
\author{Adrien Portier\thanks{Email: \href{mailto:portier.adrien@outlook.com}{portier.adrien@outlook.com}.}}
\date{December 2026}

\begin{document}

\maketitle

\begin{abstract}
We establish explicit formulas for the expected maximum $\EE[\max(X_1,\dots,X_n)]$---and for all product moments of the order statistics---of $n$ centered, jointly Gaussian variables with an arbitrary (possibly singular) covariance matrix. For independent standard Gaussian variables $G_1,\dots,G_n$, classical elementary formulas stop at $n=5$; for every $n\ge2$ we prove the binomial expansion
\[
\EE[\max(G_1,\dots,G_n)]=\frac1{\sqrt\pi}\sum_{k=1}^{\lfloor n/2\rfloor}\Bigl(\binom{n}{2k}+\ind{\{n=2k\}}\Bigr)C_k,
\]
with $C_1=\frac12$, $C_2=-\frac3\pi\arctan\frac1{\sqrt2}$, and, as the first non-elementary closed forms ($n=6,7$),
\begin{align*}
\EE[\max(G_1,\dots,G_6)]&=\frac{45}{2\sqrt\pi}\Bigl(\frac13-\frac2\pi\arctan\frac1{\sqrt2}+U_2\Bigr),\\
\EE[\max(G_1,\dots,G_7)]&=\frac{315}{4\sqrt\pi}\Bigl(\frac2{15}-\frac4{3\pi}\arctan\frac1{\sqrt2}+U_2\Bigr),
\end{align*}
where $U_2$ is evaluated explicitly by the classical dilogarithm $\Li_2$. More generally, each $C_k$ is given by multiple polylogarithms of \emph{weight} $k-1$ ($1$ for $\log$ and $\arctan$, $2$ for $\Li_2$). For arbitrary covariances whose differences have rank $r\le n-1$, the weight is at most $\lfloor(r-1)/2\rfloor$ for the expected maximum (and $\lfloor r/2\rfloor$ for even moments), so fixed-rank models keep bounded weight for all $n$ (e.g., $L/(2\sqrt{2\pi})$ at rank $2$, where $L$ is the perimeter of the convex hull, and $\frac{n\sin(\pi/n)}{\sqrt{2\pi}}\to\sqrt{\pi/2}$ on the unit circle). A radial factor transfers all order-statistic product moments to elliptical laws, and in full rank $r=n-1$ a monodromy argument proves that the weight bound is optimal as a function of the covariance matrix (except for odd moments of an odd-sample median).

The main tool is a self-contained spherical quadrangulation formula (a Gaussian counterpart of Rudenko's hyperbolic formula) for $\EE[\prod_{i=1}^{2q}\sgn(N_i-N_{i+1})]$, with its exact domain of absolute convergence and a single explicit contour evaluating every term at every ordered real configuration, including endpoint poles. For large $n$, we complement the exact formulas with an always-convergent positive-term series and with sharp asymptotics, including $\EE[\max(G_1,\dots,G_n)]=\sqrt{2\log n}-\frac{\log(4\pi\log n)-2\gamma}{2\sqrt{2\log n}}+o((\log n)^{-1/2})$.
\end{abstract}



\section{Introduction}\label{sec:intro}

What closed-form expressions exist for the expected maximum $\EE[\max(X_1,\dots,X_n)]$ of $n$ centered, jointly Gaussian variables? Beyond order statistics and extreme-value analysis, this quantity is, up to a dimensional constant, the mean width of the convex hull of $n$ points in Euclidean space.

For $n$ independent standard Gaussian variables $G_1,\dots,G_n$, classical elementary formulas are known up to $n=5$:
\[
\EE[\max(G_1,G_2)]=\frac1{\sqrt\pi},\qquad
\EE[\max(G_1,G_2,G_3)]=\frac3{2\sqrt\pi},
\]
\[
\EE[\max(G_1,\dots,G_4)]=\frac3{\sqrt\pi}\Bigl(1-\frac2\pi\arctan\frac1{\sqrt2}\Bigr),\qquad
\EE[\max(G_1,\dots,G_5)]=\frac5{\sqrt\pi}\Bigl(1-\frac3\pi\arctan\frac1{\sqrt2}\Bigr),
\]
We are aware of no elementary formula for the independent case at $n=6$ or $n=7$.

The first two cases beyond this list give a sense of the formulas:
\begin{align*}
\EE[\max(G_1,\dots,G_6)]&=\frac{45}{2\sqrt\pi}\Bigl(\frac13-\frac2\pi\arctan\frac1{\sqrt2}+U_2\Bigr),\\
\EE[\max(G_1,\dots,G_7)]&=\frac{315}{4\sqrt\pi}\Bigl(\frac2{15}-\frac4{3\pi}\arctan\frac1{\sqrt2}+U_2\Bigr).
\end{align*}
The constant $U_2$ is a signed Gaussian expectation, evaluated in classical dilogarithms in Example~\ref{ex:hexagon}. Theorem~\ref{thm:iid} gives a binomial expansion for every $n$ in which each pair of sample sizes $2k,2k+1$ introduces one coefficient represented by polylogarithms of weight $k-1$. The weight counts the number of integrations in an iterated integral: logarithms and arctangents have weight~$1$, and the dilogarithm has weight~$2$.

For general centered Gaussian vectors, the expected maximum depends on the pairwise distances $\sqrt{\Var(X_i-X_j)}$. Theorem~\ref{thm:general} expresses it as a sum over the edges of a polytope, with coefficients of weight at most $\lfloor(r-1)/2\rfloor$, where $r$ is the rank of the differences. For example, at rank two the formula is $L/(2\sqrt{2\pi})$, where $L$ is the perimeter of that polytope. Theorem~\ref{thm:moments} gives all order-statistic product moments, with respective weight bounds $\lfloor r/2\rfloor$ and $\lfloor(r-1)/2\rfloor$ in even and odd degree. Theorem~\ref{thm:optimal} gives a matching lower bound for moments of a single order statistic on open sets of covariance matrices, with the symmetry exception for odd moments of the median. That lower bound concerns functions of the covariance and leaves open the simplification of individual constants such as $U_2$.

\paragraph{Method and related work.}
Afonja~\cite{Afonja1972} reduced the expected maximum of affinely independent centered Gaussian variables to $(n-2)$-dimensional orthant probabilities; more generally, Sudakov's formula expresses $\EE[\max_i\langle\mathbf a_i,\mathbf G\rangle]$ as a sum over the edges of the convex hull of $\mathbf a_1,\dots,\mathbf a_n$ weighted by their external angles~\cite[Eqs.~(16)--(17)]{KabluchkoZaporozhets2017} (see also~\cite{KLZ2017,KabluchkoZaporozhets2020}). Geometrically, an $m$-dimensional Gaussian orthant probability is the normalized volume of a spherical $(m-1)$-simplex in $S^{m-1}$, which can be dissected into \emph{spherical orthoschemes}~\cite{Abrahamson1964,MiwaHayterKuriki2003} (simplices whose non-consecutive facets are orthogonal). For $n\le5$, $m\le3$ gives circular arcs or spherical triangles (weight~$1$); from $n=6$ onward, $m\ge4$ enters the higher-dimensional Schl\"afli volume function, expressed by dilogarithms in $S^3$ by Coxeter~\cite{Coxeter1935}, as an iterated integral by Aomoto~\cite{Aomoto1977}, and linked to multiple polylogarithms by Goncharov~\cite{Goncharov1999} and Rudenko~\cite{Rudenko2023} (in the hyperbolic setting). Higher moments of normal order statistics were previously studied in small samples or via hyperspherical contents in~\cite{Jones1948,Godwin1949,Ruben1954,BoseGupta1959}.

Our contribution starts from a self-contained proof of a quadrangulation formula (Theorem~\ref{thm:main}) for signed Gaussian orthant expectations $U(x_0,\dots,x_{2q+1})$. It combines Plackett's differential identity~\cite{Plackett1954} with a cancellation across polygon dissections. The proof gives the exact domain $\mathcal D$ of absolute convergence and a common contour that defines each term at every ordered real configuration. The Gaussian applications use this same formula for the expected maximum, arbitrary covariance matrices including singular ones, and product moments of order statistics. Table~\ref{tab:known} summarizes the comparison with earlier results.

\begin{table}[htbp]
\centering\footnotesize
\renewcommand{\arraystretch}{1.28}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.5cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{3.3cm}>{\raggedright\arraybackslash}p{4.7cm}@{}}
\toprule
Setting & Earlier literature & Gap left open & This paper\\
\midrule
Independent max, $n\le5$ & Elementary $\arctan$ formulas~\cite{Jones1948,Godwin1949,Afonja1972} & Stops at $n=5$ ($S^2$ triangles) & Recovered cleanly as weight $\le1$ (Example~\ref{ex:hexagon}, Table~\ref{tab:exact})\\\addlinespace[2pt]
Independent max, $n=6,7$ & 4D orthant reduction~\cite{Afonja1972}; $S^3$ orthoscheme volume by $\Li_2$~\cite{Coxeter1935} & No explicit closed form in Gaussian maxima literature & Explicit closed form in classical $\Li_2$ inside the unit disc (Example~\ref{ex:hexagon}, \eqref{eq:S-dilog}--\eqref{eq:U2-dilog})\\\addlinespace[2pt]
Independent max, $n\ge8$ & Orthant probabilities~\cite{Afonja1972}; spherical simplex contents~\cite{Ruben1954} & No unified expansion across all $n$; series diverges for $n\ge8$ & Binomial expansion in $n$-independent constants $C_k$ (Theorem~\ref{thm:iid}), contour~\eqref{eq:quad-contour}, positive series (Prop.~\ref{prop:series}), and sharp asymptotics (Prop.~\ref{prop:asymp})\\\addlinespace[2pt]
Correlated / singular covariances & Nonsingular orthant reduction~\cite{Afonja1972}; edge--angle mean width~\cite{KabluchkoZaporozhets2017,KLZ2017}; orthoscheme dissections~\cite{Abrahamson1964,MiwaHayterKuriki2003} & External angles remain unevaluated orthant probabilities & Explicit polylogarithmic edge-angle formula valid for singular covariances, weight $\le\lfloor(r-1)/2\rfloor$ depending only on rank $r$ (Theorem~\ref{thm:general})\\\addlinespace[2pt]
Orthoscheme quadrangulation formula & Schl\"afli integrals~\cite{Aomoto1977}; trilogarithms in $\mathbb H^5$~\cite{Kellerhals1995}; hyperbolic / projective quadrangulations~\cite{Goncharov1999,Rudenko2023} & Hyperbolic/motive setting; no Gaussian convergence domain or real-slice contour & Self-contained Gaussian proof via Plackett~\cite{Plackett1954}, real series, exact domain $\mathcal D$, and single contour $\gamma$ handling endpoint poles (Theorem~\ref{thm:main})\\\addlinespace[2pt]
Order-statistic moments \& optimality & Low moments and hyperspherical contents for i.i.d.\ samples~\cite{Jones1948,Godwin1949,Ruben1954,BoseGupta1959} & No general covariance formula; no weight lower bound & All product moments for any centered covariance (Theorem~\ref{thm:moments}, Prop.~\ref{prop:iidmoments}) and matching monodromy lower bound in full rank (Theorem~\ref{thm:optimal})\\\addlinespace[2pt]
Elliptical / radial models & Radial representation~\cite{CambanisHuangSimons1981}; multivariate Student maximum~\cite{Afonja1972} & Treated case by case & Direct transfer of all Gaussian product moments to arbitrary integrable radial laws via~\eqref{eq:radial}\\
\bottomrule
\end{tabular}
\caption{Detailed comparison with the literature across the seven main settings treated in this paper. The weight counts iterated integrations ($1$ for $\log$/$\arctan$, $2$ for $\Li_2$); the lower bound in Theorem~\ref{thm:optimal} applies to functions on open sets of covariance matrices.}\label{tab:known}
\end{table}

\subsection{Quadrangulations and ordered Gaussian variables}

Let $m\ge1$ and $x_0<x_1<\dots<x_m<\infty$, and set $\Delta_i\defeq x_i-x_{i-1}>0$ for $1\le i\le m$. Let $N_1,\dots,N_m$ be independent centered Gaussian variables with variances $\Var N_i=1/\Delta_i$.

\begin{definition}[Spherical orthoschemes]\label{def:orthoscheme}
A \emph{spherical orthoscheme} in $S^{m-1}$ is a spherical $(m-1)$-simplex whose facets $F_1,\dots,F_m$ can be ordered so that non-consecutive facets are orthogonal, that is, the dihedral angle between $F_i$ and $F_j$ equals $\pi/2$ whenever $|i-j|\ge2$.
\end{definition}

Writing $N_i=G_i/\sqrt{\Delta_i}$ in terms of a standard Gaussian vector $\mathbf G=(G_1,\dots,G_m)$ in $\R^m$, the ordering event $\{N_1>\dots>N_m>0\}$ coincides with $\{\mathbf G\in K\}$, where $K$ is the simplicial cone
\[
K=\Bigl\{\mathbf y\in\R^m:\frac{y_1}{\sqrt{\Delta_1}}>\frac{y_2}{\sqrt{\Delta_2}}>\dots>\frac{y_m}{\sqrt{\Delta_m}}>0\Bigr\}.
\]
Its facets have inward normals $\mathbf u_i=\Delta_i^{-1/2}\mathbf e_i-\Delta_{i+1}^{-1/2}\mathbf e_{i+1}$ for $1\le i\le m-1$ and $\mathbf u_m=\Delta_m^{-1/2}\mathbf e_m$, which satisfy $\langle\mathbf u_i,\mathbf u_j\rangle=0$ whenever $|i-j|\ge2$. By rotational invariance of the standard Gaussian distribution, $\PP(N_1>\dots>N_m>0)$ is therefore the normalized $(m-1)$-dimensional spherical volume of the orthoscheme $K\cap S^{m-1}$. For $m=3$ this orthoscheme is a spherical triangle with one right angle, between the arcs orthogonal to $\mathbf u_1$ and $\mathbf u_3$ (Figure~\ref{fig:orthoscheme}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\draw[black!55] (0,0) circle (2.35);
\draw[black!40, line width=.5pt] (-0.222,2.340) -- (-0.189,2.338) -- (-0.156,2.326) -- (-0.122,2.304) -- (-0.088,2.272) -- (-0.053,2.230) -- (-0.018,2.179) -- (0.017,2.119) -- (0.052,2.049) -- (0.087,1.971) -- (0.121,1.884) -- (0.155,1.789) -- (0.189,1.687) -- (0.221,1.577) -- (0.253,1.461) -- (0.283,1.338) -- (0.312,1.210) -- (0.340,1.076) -- (0.367,0.938) -- (0.391,0.796) -- (0.415,0.650) -- (0.436,0.502) -- (0.456,0.351) -- (0.473,0.199) -- (0.489,0.046) -- (0.502,-0.107) -- (0.513,-0.259) -- (0.523,-0.411) -- (0.529,-0.561) -- (0.534,-0.708) -- (0.536,-0.852) -- (0.536,-0.993) -- (0.534,-1.130) -- (0.530,-1.261) -- (0.523,-1.387) -- (0.514,-1.508) -- (0.502,-1.622) -- (0.489,-1.728) -- (0.473,-1.828) -- (0.456,-1.919) -- (0.436,-2.003) -- (0.415,-2.078) -- (0.392,-2.144) -- (0.367,-2.200) -- (0.341,-2.248) -- (0.313,-2.286) -- (0.284,-2.313) -- (0.253,-2.331) -- (0.222,-2.340);
\draw[black!40, line width=.5pt] (-1.877,-1.414) -- (-1.878,-1.405) -- (-1.871,-1.389) -- (-1.856,-1.367) -- (-1.833,-1.340) -- (-1.802,-1.306) -- (-1.764,-1.267) -- (-1.718,-1.223) -- (-1.664,-1.173) -- (-1.604,-1.119) -- (-1.536,-1.059) -- (-1.462,-0.995) -- (-1.382,-0.927) -- (-1.296,-0.855) -- (-1.204,-0.779) -- (-1.107,-0.700) -- (-1.006,-0.618) -- (-0.900,-0.533) -- (-0.790,-0.446) -- (-0.677,-0.357) -- (-0.561,-0.266) -- (-0.442,-0.175) -- (-0.322,-0.082) -- (-0.200,0.010) -- (-0.078,0.103) -- (0.045,0.195) -- (0.168,0.287) -- (0.290,0.377) -- (0.411,0.466) -- (0.530,0.552) -- (0.646,0.637) -- (0.760,0.718) -- (0.871,0.797) -- (0.978,0.872) -- (1.081,0.943) -- (1.179,1.010) -- (1.272,1.073) -- (1.360,1.131) -- (1.442,1.185) -- (1.517,1.233) -- (1.586,1.277) -- (1.649,1.314) -- (1.704,1.346) -- (1.752,1.373) -- (1.793,1.393) -- (1.825,1.407) -- (1.850,1.416) -- (1.868,1.418) -- (1.877,1.414);
\draw[black!40, line width=.5pt] (2.350,0.000) -- (2.345,-0.062) -- (2.330,-0.124) -- (2.305,-0.185) -- (2.270,-0.246) -- (2.225,-0.305) -- (2.171,-0.364) -- (2.108,-0.420) -- (2.035,-0.475) -- (1.954,-0.528) -- (1.864,-0.578) -- (1.767,-0.626) -- (1.662,-0.672) -- (1.549,-0.714) -- (1.431,-0.754) -- (1.306,-0.790) -- (1.175,-0.823) -- (1.039,-0.852) -- (0.899,-0.878) -- (0.755,-0.900) -- (0.608,-0.918) -- (0.458,-0.932) -- (0.307,-0.942) -- (0.154,-0.948) -- (0.000,-0.950) -- (-0.154,-0.948) -- (-0.307,-0.942) -- (-0.458,-0.932) -- (-0.608,-0.918) -- (-0.755,-0.900) -- (-0.899,-0.878) -- (-1.039,-0.852) -- (-1.175,-0.823) -- (-1.306,-0.790) -- (-1.431,-0.754) -- (-1.549,-0.714) -- (-1.662,-0.672) -- (-1.767,-0.626) -- (-1.864,-0.578) -- (-1.954,-0.528) -- (-2.035,-0.475) -- (-2.108,-0.420) -- (-2.171,-0.364) -- (-2.225,-0.305) -- (-2.270,-0.246) -- (-2.305,-0.185) -- (-2.330,-0.124) -- (-2.345,-0.062) -- (-2.350,-0.000);
\filldraw[fill=seriesone!25, draw=seriesone, line width=1.3pt, line join=round] (-1.238,-0.807) -- (-1.172,-0.823) -- (-1.105,-0.838) -- (-1.037,-0.853) -- (-0.967,-0.866) -- (-0.896,-0.878) -- (-0.825,-0.890) -- (-0.752,-0.900) -- (-0.679,-0.909) -- (-0.605,-0.918) -- (-0.531,-0.925) -- (-0.455,-0.932) -- (-0.380,-0.937) -- (-0.304,-0.942) -- (-0.227,-0.945) -- (-0.151,-0.948) -- (-0.074,-0.949) -- (0.003,-0.950) -- (0.080,-0.949) -- (0.157,-0.948) -- (0.233,-0.945) -- (0.310,-0.942) -- (0.386,-0.937) -- (0.462,-0.931) -- (0.537,-0.925) -- (0.536,-0.869) -- (0.536,-0.813) -- (0.535,-0.757) -- (0.534,-0.700) -- (0.532,-0.642) -- (0.530,-0.584) -- (0.528,-0.526) -- (0.525,-0.468) -- (0.522,-0.409) -- (0.519,-0.349) -- (0.515,-0.290) -- (0.511,-0.230) -- (0.507,-0.171) -- (0.502,-0.111) -- (0.497,-0.051) -- (0.492,0.009) -- (0.486,0.069) -- (0.480,0.129) -- (0.474,0.189) -- (0.468,0.249) -- (0.461,0.308) -- (0.453,0.368) -- (0.446,0.427) -- (0.438,0.486) -- (0.365,0.432) -- (0.292,0.378) -- (0.217,0.324) -- (0.143,0.268) -- (0.068,0.213) -- (-0.006,0.157) -- (-0.081,0.101) -- (-0.156,0.044) -- (-0.230,-0.012) -- (-0.304,-0.069) -- (-0.378,-0.125) -- (-0.450,-0.181) -- (-0.523,-0.237) -- (-0.594,-0.292) -- (-0.665,-0.347) -- (-0.734,-0.402) -- (-0.802,-0.456) -- (-0.869,-0.509) -- (-0.935,-0.561) -- (-0.999,-0.612) -- (-1.061,-0.663) -- (-1.122,-0.712) -- (-1.181,-0.760) -- cycle;
\draw[line width=.6pt] (0.306,-0.942) -- (0.305,-0.724) -- (0.534,-0.706);
\fill (-1.238,-0.807) circle (1.6pt);
\node[below left=1pt] at (-1.238,-0.807) {$\mathbf e_1$};
\fill (0.537,-0.925) circle (1.6pt);
\node[below right=1pt] at (0.537,-0.925) {$\frac{\mathbf e_1+\mathbf e_2}{\sqrt2}$};
\fill (0.438,0.486) circle (1.6pt);
\node[above=1pt] at (0.438,0.486) {$\frac{\mathbf e_1+\mathbf e_2+\mathbf e_3}{\sqrt3}$};
\node[above=2pt, black!70] at (-0.222,2.340) {$y_1=y_2$};
\node[right=2pt, black!70] at (1.877,1.414) {$y_2=y_3$};
\node[right=2pt, black!70] at (2.350,0.000) {$y_3=0$};
\end{tikzpicture}
\caption{The orthoscheme for $m=3$ and equal variances. The event $\{G_1>G_2>G_3>0\}$ means that the direction of $\mathbf G$ lies in the shaded triangle of the unit sphere, bounded by the arcs $y_1=y_2$, $y_2=y_3$, and $y_3=0$. The arcs $y_1=y_2$ and $y_3=0$ meet at a right angle. The two other angles are $\pi/3$ and $\pi/4$, so that the area is $\pi/12$ and the probability is $\frac{\pi/12}{4\pi}=\frac1{48}$.}\label{fig:orthoscheme}
\end{figure}

To analyze these ordering probabilities, we introduce their even-order signed building blocks. Let $q\ge1$ and $x_0<x_1<\dots<x_{2q+1}\le\infty$, and let $N_1,\dots,N_{2q+1}$ be independent centered Gaussian variables with $\Var N_i=1/(x_i-x_{i-1})$, with the convention that $N_{2q+1}=0$ when $x_{2q+1}=\infty$. Define
\begin{equation}\label{eq:U}
U(x_0,\dots,x_{2q+1})\defeq\EE\Bigl[\prod_{i=1}^{2q}\sgn(N_i-N_{i+1})\Bigr].
\end{equation}
As we show in Lemma~\ref{lem:blocks}, the probability of any ordering of independent centered Gaussian variables is a polynomial in such expectations $U$.

The formula for $U$ is indexed by dissections of a polygon into quadrilaterals. Here the polygon is purely a combinatorial bookkeeping device, not a geometric object in $\R^{2q+1}$: its vertices $0,1,\dots,2q+1$ simply stand for the ordered points $x_0<x_1<\dots<x_{2q+1}$. Every dissection into $q$ quadrilaterals produces one term in the outer sum: each quadrilateral contributes one odd summation index $k_v$ and one cross-ratio $c_v$, the parent--child arrows encode the ordering inequalities among the indices $k_v$, and the parity of each quadrilateral (plain vs.\ hatched) fixes its sign, the exponent of $c_v$, and whether its children satisfy a weak ($\le$) or strict ($<$) inequality. The reader may consult Example~\ref{ex:q1} ($q=1$, a single quadrilateral) and Figure~\ref{fig:quad-reading} ($q=2$, a step-by-step reading of one hexagon dissection) alongside the formal definition below. The role of the parity rule in~\eqref{eq:admissible} is analytic: when the formula is differentiated with respect to $x_0$, each interior diagonal creates boundary terms, and under this rule they cancel pairwise across dissections (Lemma~\ref{lem:cancel}).

\begin{definition}[Rooted quadrangulations and admissible labelings]\label{def:quad}
Let $q\ge1$, and let $P$ be a convex $(2q+2)$-gon with vertices $0,1,\dots,2q+1$ in cyclic order.
\begin{enumerate}
\item A \emph{quadrangulation} $Q$ of $P$ is a dissection of $P$ into quadrilaterals by non-crossing diagonals. Every quadrangulation contains $q$ quadrilaterals, and the total number of quadrangulations of $P$ is the Fuss--Catalan number $\frac1{2q+1}\binom{3q}q$.
\item Each quadrilateral $v\in Q$ has vertices $v_0<v_1<v_2<v_3$ of alternating parity (since every diagonal splits $P$ into subpolygons with evenly many vertices). Given $x_0<\dots<x_{2q+1}\le\infty$, its \emph{cross-ratio} and \emph{parity} are
\begin{equation}\label{eq:cross}
c_v\defeq\frac{(x_{v_1}-x_{v_0})(x_{v_3}-x_{v_2})}{(x_{v_2}-x_{v_1})(x_{v_3}-x_{v_0})},\qquad\eps_v\defeq(-1)^{v_0};
\end{equation}
when $v_3=2q+1$ and $x_{2q+1}=\infty$, the ratio $(x_{v_3}-x_{v_2})/(x_{v_3}-x_{v_0})$ is replaced by $1$. We call $v$ \emph{even} if $\eps_v=1$ and \emph{odd} if $\eps_v=-1$.
\item The unique quadrilateral containing the boundary edge $\{0,2q+1\}$ is the \emph{root} of $Q$. It is always even, since $v_0=0$. For every other $v\in Q$, the unique quadrilateral on the opposite side of $\{v_0,v_3\}$ is the \emph{parent} of $v$, and $v$ is a \emph{child} of its parent. This equips $Q$ with a rooted tree structure in which each quadrilateral has at most three children, attached to its sides $\{v_0,v_1\}$, $\{v_1,v_2\}$, and $\{v_2,v_3\}$.
\item An \emph{odd labeling} $k=(k_v)_{v\in Q}$ assigns an odd positive integer $k_v\in\{1,3,5,\dots\}$ to each $v\in Q$. It is \emph{admissible} if for every parent $v\in Q$ and every child $w$ of $v$,
\begin{equation}\label{eq:admissible}
k_w\le k_v\ \text{ if $v$ is even},\qquad k_w<k_v\ \text{ if $v$ is odd}.
\end{equation}
\end{enumerate}
\end{definition}

Let $\mathcal D$ denote the set of all tuples $(x_0,\dots,x_{2q+1})$ with $x_0<\dots<x_{2q+1}\le\infty$ such that for every $1\le p\le q$ and all indices $0=j_0<j_1<\dots<j_{2p+1}=2q+1$ of alternating parity,
\begin{equation}\label{eq:C}
C(j_0,\dots,j_{2p+1})\defeq\frac{\prod_{i=0}^{p}(x_{j_{2i+1}}-x_{j_{2i}})}{(x_{j_{2p+1}}-x_{j_0})\prod_{i=1}^{p}(x_{j_{2i}}-x_{j_{2i-1}})}<1,
\end{equation}
again replacing the ratio of the two infinite factors by $1$ when $x_{2q+1}=\infty$. These products bound the ratios of successive terms of the series below. The inequalities with $p=1$ imply the others. Indeed, if $c(0,a,b,t)$ denotes the cross-ratio~\eqref{eq:cross} for the vertices $0,a,b,t$, then
\[
C(0,j_1,\dots,j_{2p+1})=\prod_{i=1}^pc(0,j_{2i-1},j_{2i},j_{2i+1}),
\]
and $c(0,a,b,t)=\frac{x_a-x_0}{x_b-x_a}\bigl(1-\frac{x_b-x_0}{x_t-x_0}\bigr)$ increases with $t$. Hence $\mathcal D$ is the set of all tuples with $c(0,a,b,2q+1)<1$ for every odd $a$ and every even $b$ with $a<b\le2q$.

\begin{mainresult}
\begin{theorem}[Quadrangulation formula]\label{thm:main}
For every $(x_0,\dots,x_{2q+1})\in\mathcal D$,
\begin{equation}\label{eq:main}
U(x_0,\dots,x_{2q+1})=\Bigl(\frac2\pi\Bigr)^q\sum_Q\ \sum_{k}\ \prod_{v\in Q}\eps_v\,\frac{(-1)^{(k_v+1)/2}}{k_v}\,c_v^{\eps_v k_v/2},
\end{equation}
where $Q$ runs over all quadrangulations of $P$ and $k$ over all admissible labelings of $Q$. The series converges absolutely, and its summands are real. At every ordered real configuration, each quadrangulation term is a finite linear combination of convergent iterated integrals of weight $q$ along the contour in~\eqref{eq:quad-contour}. These values extend the series on $\mathcal D$, and their sum, with the same prefactor, equals $U$.
\end{theorem}
\end{mainresult}

Because every label $k_v$ is odd, $(-1)^{(k_v+1)/2}=\ii\cdot\ii^{k_v}$, so each factor in~\eqref{eq:main} also admits the compact complex form $\frac{\ii\,\eps_v}{k_v}(\ii\,c_v^{\eps_v/2})^{k_v}$. This rewriting shows directly that each inner sum over $k$ in~\eqref{eq:main} is a linear combination of multiple polylogarithms.

\begin{definition}[Multiple polylogarithms]\label{def:mpl}
For integers $n_1,\dots,n_d\ge1$ and complex arguments $z_1,\dots,z_d$ satisfying $|z_r z_{r+1}\cdots z_d|<1$ for every $1\le r\le d$ (in particular, on the open unit polydisc $|z_1|,\dots,|z_d|<1$), the \emph{multiple polylogarithm} of \emph{weight} $n_1+\dots+n_d$ and \emph{depth} $d$ is the absolutely convergent series
\[
\Li_{n_1,\dots,n_d}(z_1,\dots,z_d)\defeq\sum_{0<m_1<\dots<m_d}\frac{z_1^{m_1}\cdots z_d^{m_d}}{m_1^{n_1}\cdots m_d^{n_d}}.
\]
\end{definition}

For a fixed quadrangulation $Q$, partitioning the admissible labelings according to the weak total order (strict inequalities and equalities) among the labels $(k_v)_{v\in Q}$ turns the tree constraints into nested sums with strict inequalities, while restricting each index to odd integers is effected by averaging over signs $\pm$ of the corresponding arguments (since $\frac12(z^m-(-z)^m)$ selects odd $m$). Consequently, each sum over $k$ in~\eqref{eq:main} is $\pm\ii^q$ times a finite $\mathbb Q$-linear combination of multiple polylogarithms of weight $q$ and depth at most $q$, evaluated at products of the numbers $\pm\ii\,c_v^{\eps_v/2}$.

\paragraph{A contour for all ordered configurations.}
Group the quadrilaterals of a fixed $Q$ by their equal labels, in order of increasing label. In an admissible ordered partition let $n_j$ be the size of group $j$ and let $z_j$ be the product of its factors $\ii c_v^{\eps_v/2}$, multiplied by one of the two signs from the odd-index projection. For each such choice the corresponding polylogarithm can be written as $(-1)^d$ times the iterated integral
\begin{equation}\label{eq:quad-contour}
G_\gamma(0^{n_d-1},a_d,\dots,0^{n_1-1},a_1),\qquad
a_j=(z_j\cdots z_d)^{-1},\qquad
\gamma:\ 0\longrightarrow (1+\ii)/2\longrightarrow 1 .
\end{equation}
Here $G_\gamma(b_1,\dots,b_q)$ integrates $\prod_{j=1}^q dt_j/(t_j-b_j)$ over points on $\gamma$ ordered with $t_1$ nearest its end and $t_q$ nearest its start. The formula follows by expanding the kernels on the straight segment when the suffix products have modulus less than one, with the convention of Definition~\ref{def:mpl} (see also~\cite[Section 2]{DuhrGanglRhodes2012}). The contour in~\eqref{eq:quad-contour} gives the same value there. At a real configuration every nonzero letter is real or purely imaginary. The first letter is $0$ or the reciprocal of the signed argument of the root alone, which is purely imaginary. The last letter is nonzero. These endpoint conditions allow us to use the contour even when an inner letter equals $1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, name=left, width=7.4cm, height=5.8cm,
  title={A pole reaches the endpoint},
  xlabel={leftmost point $x_0$}, ylabel={letter $a=C(H)^{-1/2}$},
  xmin=-2.1, xmax=0.72, ymin=0.54, ymax=1.72,
  xtick={-2,-1,0,0.5}]
  \addplot[reference] coordinates {(-2.1,1) (0.72,1)};
  \addplot[seriestwo, series] coordinates {(-2.000,0.6325) (-1.940,0.6373) (-1.880,0.6423) (-1.819,0.6475) (-1.759,0.6528) (-1.699,0.6584) (-1.639,0.6641) (-1.578,0.6701) (-1.518,0.6763) (-1.458,0.6828) (-1.398,0.6895) (-1.337,0.6964) (-1.277,0.7037) (-1.217,0.7113) (-1.157,0.7192) (-1.097,0.7275) (-1.036,0.7362) (-0.976,0.7453) (-0.916,0.7548) (-0.856,0.7649) (-0.795,0.7754) (-0.735,0.7866) (-0.675,0.7983) (-0.615,0.8108) (-0.555,0.8240) (-0.494,0.8380) (-0.434,0.8530) (-0.374,0.8690) (-0.314,0.8861) (-0.253,0.9045) (-0.193,0.9243) (-0.133,0.9457) (-0.073,0.9690) (-0.012,0.9944) (0.048,1.0223) (0.108,1.0531) (0.168,1.0872) (0.228,1.1254) (0.289,1.1684) (0.349,1.2175) (0.409,1.2740) (0.469,1.3401) (0.530,1.4188) (0.590,1.5146) (0.650,1.6345)};
  \addplot[only marks, mark=*, mark size=2.3pt, draw=white, fill=seriestwo] coordinates {(-1,0.7416) (0,1)};
  \node[below=3pt, font=\footnotesize] at (axis cs:-1,0.7416) {$x_0=-1$};
  \node[anchor=east, font=\footnotesize] (x0lbl) at (axis cs:-0.25,1.32) {$x_0=0$ ($n=10$)};
  \draw[seriestwo, line width=.65pt] (x0lbl.east) -- (axis cs:-0.04,1.03);
\end{axis}
\begin{axis}[illustration, at={(left.outer east)}, anchor=outer west, xshift=5mm,
  width=7.1cm, height=5.8cm,
  title={One contour for both configurations},
  xlabel={$\operatorname{Re} t$}, ylabel={$\operatorname{Im} t$},
  xmin=-0.12, xmax=1.35, ymin=-0.20, ymax=0.66,
  xtick={0,0.5,1}, ytick={0,0.25,0.5}]
  \draw[black!35, line width=.6pt] (axis cs:-0.12,0) -- (axis cs:1.35,0);
  \draw[black!35, line width=.6pt] (axis cs:0,-0.20) -- (axis cs:0,0.66);
  \draw[seriesone, line width=1.4pt] (axis cs:0,0) -- (axis cs:0.5,0.5) -- (axis cs:1,0);
  \draw[-{Stealth[length=2.3mm]}, seriesone, line width=1.2pt] (axis cs:0.20,0.20) -- (axis cs:0.32,0.32);
  \draw[-{Stealth[length=2.3mm]}, seriesone, line width=1.2pt] (axis cs:0.68,0.32) -- (axis cs:0.80,0.20);
  \node[above=2pt, font=\small, text=seriesone] at (axis cs:0.52,0.50) {$\gamma$};
  \fill[seriesone] (axis cs:0,0) circle (2pt);
  \fill[seriestwo, draw=white, line width=.6pt] (axis cs:0.7416,0) circle (2.6pt);
  \fill[white, draw=seriestwo, line width=1.2pt] (axis cs:1,0) circle (2.8pt);
  \node[below=4pt, font=\footnotesize, text=seriestwo!90!black] at (axis cs:0.68,0) {$a(-1)$};
  \node[below=4pt, font=\footnotesize, text=seriestwo!90!black] at (axis cs:1.08,0) {$a(0)=1$};
\end{axis}
\end{tikzpicture}
\caption{An inner letter for the subpolygon $H=(0,1,2,7,8,9)$ as the configuration moves along $(x_0,1,2,\ldots,8,10)$. The positive letter $a=C(H)^{-1/2}$ lies inside the real segment at $x_0=-1$ and reaches $1$ at the i.i.d.\ configuration for $n=10$. The contour $\gamma$ passes above any pole inside the segment; when the inner pole reaches $1$, the outer kernel stays bounded and the integral remains convergent.}\label{fig:contour}
\end{figure}

\begin{example}[Weight $q=1$: a single quadrilateral]\label{ex:q1}
For $q=1$, the polygon $P$ is the quadrilateral $0123$, which has a single quadrangulation consisting solely of the even root $v=0123$ ($\eps_v=1$). Its cross-ratio is
\[
c_{0123}=\frac{(x_1-x_0)(x_3-x_2)}{(x_2-x_1)(x_3-x_0)},
\]
and the domain $\mathcal D$ is defined by the single inequality $c_{0123}<1$. An admissible labeling simply assigns an odd integer $k=2r+1$ ($r\ge0$) to $v$. Since $(-1)^{(k+1)/2}=-(-1)^r$, Theorem~\ref{thm:main} yields directly
\[
U(x_0,x_1,x_2,x_3)
=\frac2\pi\sum_{r=0}^\infty\frac{-(-1)^r}{2r+1}\,c_{0123}^{r+1/2}
=-\frac2\pi\arctan\sqrt{\frac{(x_1-x_0)(x_3-x_2)}{(x_2-x_1)(x_3-x_0)}}.
\]
\begin{equation}\label{eq:q1}
\text{In particular,}\qquad
U(x_0,x_1,x_2,x_3)=-\frac2\pi\arctan\sqrt{c_{0123}}
\end{equation}
extends by analytic continuation to all $x_0<x_1<x_2<x_3\le\infty$ because $\arctan\sqrt c$ is analytic on $\oointerval0\infty$. Evaluating at $(0,1,2,4)$ gives $c_{0123}=\frac{1\cdot2}{1\cdot4}=\frac12<1$, so $(0,1,2,4)\in\mathcal D$ and
\[
U(0,1,2,4)=-\frac2\pi\arctan\frac1{\sqrt2}.
\]
\end{example}

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\small]
\begin{scope}[shift={(0,0)}]
  \node[anchor=west, font=\small] at (-2.2,2.15) {(a) Quadrangulation and tree ($q=2$)};
  \foreach \i/\w in {0/240,1/180,2/120,3/60,4/0,5/300} \coordinate (p\i) at (\w:1.45);
  \fill[seriesone!20] (p0)--(p1)--(p4)--(p5)--cycle;
  \fill[pattern=north east lines, pattern color=black!35] (p1)--(p2)--(p3)--(p4)--cycle;
  \draw[black!80, line width=.7pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5);
  \draw[black, line width=2.0pt, line cap=round] (p5)--(p0);
  \draw[seriesone, line width=1.15pt] (p1)--(p4);
  \foreach \i/\w in {0/240,1/180,2/120,3/60,4/0,5/300} \node at (\w:1.75) {$\i$};
  \coordinate (croot) at (0,-0.63);
  \coordinate (cchild) at (0,0.63);
  \draw[-{Stealth[length=2.2mm]}, black!85, line width=1.05pt, shorten >=4pt, shorten <=4pt] (croot) -- (cchild);
  \fill[black!85] (croot) circle (1.7pt) (cchild) circle (1.7pt);
  \node[fill=white, inner sep=1.5pt, rounded corners=1pt, font=\footnotesize] at (-0.82,-0.63) {$0145$};
  \node[fill=white, inner sep=1.5pt, rounded corners=1pt, font=\footnotesize] at (0.78,-0.63) {root, $l$};
  \node[fill=white, inner sep=1.5pt, rounded corners=1pt, font=\footnotesize] at (-0.82,0.63) {$1234$};
  \node[fill=white, inner sep=1.5pt, rounded corners=1pt, font=\footnotesize] at (0.80,0.63) {child, $k$};
  \node[fill=white, inner sep=1.2pt, rounded corners=1pt, font=\footnotesize, text=seriesone!90!black] at (0.55,0.0) {$k\le l$};
  \fill[seriesone!20, draw=black!75] (-2.1,-2.25) rectangle (-1.75,-2.00);
  \node[anchor=west, font=\footnotesize] at (-1.68,-2.12) {root (even, $\eps=+1$)};
  \fill[pattern=north east lines, pattern color=black!45, draw=black!75] (1.65,-2.25) rectangle (2.00,-2.00);
  \node[anchor=west, font=\footnotesize] at (2.07,-2.12) {odd ($\eps=-1$)};
\end{scope}

\begin{scope}[shift={(5.45,0.15)}]
  \node[anchor=west, font=\small] at (-0.4,2.00) {(b) Points $(x_0,\dots,x_5)=(0,1,2,3,4,6)$ and cross-ratios};
  \draw[black!80, line width=.9pt] (-0.25,0.25) -- (6.35,0.25);
  \foreach \i/\x in {0/0,1/1,2/2,3/3,4/4,5/6}{
    \draw[black!80, line width=.9pt] (\x,0.13) -- (\x,0.37);
    \node[below=2pt, font=\footnotesize] at (\x,0.13) {$x_{\i}=\x$};
  }
  \draw[seriestwo!90!black, line width=.8pt] (1,0.55) -- (1,0.72) -- (2,0.72) -- (2,0.55);
  \node[above=0pt, font=\scriptsize, text=seriestwo!90!black] at (1.5,0.72) {$1$};
  \draw[seriestwo!90!black, line width=.8pt] (3,0.55) -- (3,0.72) -- (4,0.72) -- (4,0.55);
  \node[above=0pt, font=\scriptsize, text=seriestwo!90!black] at (3.5,0.72) {$1$};
  \draw[black!65, line width=.7pt] (2,1.05) -- (2,1.20) -- (3,1.20) -- (3,1.05);
  \node[above=0pt, font=\scriptsize, text=black!75] at (2.5,1.20) {$1$};
  \draw[black!65, line width=.7pt] (1,-0.45) -- (1,-0.60) -- (4,-0.60) -- (4,-0.45);
  \node[below=0pt, font=\scriptsize, text=black!75] at (2.5,-0.60) {$x_4-x_1=3$};
  \node[anchor=west, font=\footnotesize] at (-0.25,-1.55) {$c_{0145}=\dfrac{(x_1-x_0)(x_5-x_4)}{(x_4-x_1)(x_5-x_0)}=\dfrac{1\cdot2}{3\cdot6}=\dfrac19$,};
  \node[anchor=west, font=\footnotesize] at (-0.25,-2.35) {$c_{1234}=\dfrac{(x_2-x_1)(x_4-x_3)}{(x_3-x_2)(x_4-x_1)}=\dfrac{1\cdot1}{1\cdot3}=\dfrac13$.};
\end{scope}

\begin{scope}[shift={(-2.2,-3.45)}]
  \node[anchor=west, font=\small] at (0,0.45) {(c) Reading the real factors in Theorem~\ref{thm:main}};
  \node[anchor=north west, inner sep=0pt] at (0,0.15) {%
    \small
    \begin{tabular}{@{}lcccc@{}}
      \toprule
      piece $v$ & parity $\eps_v$ & $c_v$ & general factor (odd $k_v$) & value at $(l,k)=(3,1)$ \\
      \midrule
      $0145$ (root, $l$) & $+1$ (even) & $1/9$ & $\dfrac{(-1)^{(l+1)/2}}{l}\,(1/9)^{l/2}=\dfrac{(-1)^{(l+1)/2}}{l}\,3^{-l}$ & $+\dfrac{1}{3}\cdot\dfrac{1}{27}=+\dfrac{1}{81}$ \\[8pt]
      $1234$ (child, $k$) & $-1$ (odd) & $1/3$ & $-\dfrac{(-1)^{(k+1)/2}}{k}\,(1/3)^{-k/2}=-\dfrac{(-1)^{(k+1)/2}}{k}\,3^{k/2}$ & $-\dfrac{-1}{1}\cdot\sqrt3=+\sqrt3$ \\
      \bottomrule
    \end{tabular}%
  };
  \node[anchor=north west, font=\footnotesize] at (0,-2.60) {Multiplying the two factors and summing over all odd $1\le k\le l$ yields $\displaystyle\sum_{l\text{ odd}}\sum_{\substack{k\le l\\k\text{ odd}}}\frac{(-1)^{(k+l)/2}}{kl}\,3^{k/2-l}$ (the middle term of~\eqref{eq:U2}).};
\end{scope}
\end{tikzpicture}%
}
\caption{Step-by-step reading of one quadrangulation of the hexagon ($q=2$) at $(x_0,\dots,x_5)=(0,1,2,3,4,6)$. Each quadrilateral $v$ gives one odd summation index ($l$ or $k$) and one real factor built from its cross-ratio $c_v$ and parity $\eps_v$; the arrow from the even root $0145$ to its child $1234$ imposes $k\le l$. Because $1234$ is odd (hatched, $\eps_{1234}=-1$), its factor flips sign and carries the negative exponent $-k/2$.}\label{fig:quad-reading}
\end{figure}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0, font=\small]
\foreach \s/\a/\b/\u/\v/\r/\z/\rx/\ry/\cx/\cy/\cinfo/\term in {
  0/0/3/0/3/4/5/0.46/-0.36/-0.46/0.36/{$c_{0345}=1$, $c_{0123}=\tfrac13$}/{$-\dfrac{(-1)^{(k+l)/2}}{kl}\,3^{-k/2}$},
  5.1/1/4/0/1/4/5/0/-0.55/0/0.55/{$c_{0145}=\tfrac19$, $c_{1234}=\tfrac13$}/{$+\dfrac{(-1)^{(k+l)/2}}{kl}\,3^{k/2-l}$},
  10.2/2/5/0/1/2/5/-0.46/-0.36/0.46/0.36/{$c_{0125}=\tfrac23$, $c_{2345}=\tfrac12$}/{$-\dfrac{(-1)^{(k+l)/2}}{kl}\,(\tfrac23)^{l/2}2^{-k/2}$}
}{
\begin{scope}[xshift=\s cm]
  \foreach \i/\w in {0/240,1/180,2/120,3/60,4/0,5/300} \coordinate (p\i) at (\w:1.25);
  \fill[seriesone!20] (p\u)--(p\v)--(p\r)--(p\z)--cycle;
  \ifnum\a=1 \fill[pattern=north east lines, pattern color=black!35] (p1)--(p2)--(p3)--(p4)--cycle;\fi
  \draw[black!80, line width=.65pt] (p0)--(p1)--(p2)--(p3)--(p4)--(p5);
  \draw[black, line width=2.0pt, line cap=round] (p5)--(p0);
  \draw[seriesone, line width=1.15pt] (p\a)--(p\b);
  \foreach \i/\w in {0/240,1/180,2/120,3/60,4/0,5/300} \node[font=\footnotesize] at (\w:1.52) {$\i$};
  \draw[-{Stealth[length=2mm]}, black!85, line width=.95pt, shorten >=6pt, shorten <=6pt] (\rx,\ry) -- (\cx,\cy);
  \node[fill=white, inner sep=1pt, rounded corners=1pt, font=\footnotesize] at (\rx,\ry) {$l$};
  \node[fill=white, inner sep=1pt, rounded corners=1pt, font=\footnotesize] at (\cx,\cy) {$k$};
  \node[font=\footnotesize] at (0,-1.80) {\cinfo};
  \node[font=\footnotesize] at (0,-2.45) {\term};
\end{scope}}
\begin{scope}[shift={(-0.55,-3.35)}]
  \fill[seriesone!20, draw=black!75] (0,0) rectangle (0.35,0.24);
  \node[anchor=west, font=\footnotesize] at (0.43,0.12) {root $l$ (even, $\eps=+1$)};
  \fill[white, draw=black!75] (4.05,0) rectangle (4.40,0.24);
  \node[anchor=west, font=\footnotesize] at (4.48,0.12) {even child $k$ ($\eps=+1$)};
  \fill[pattern=north east lines, pattern color=black!45, draw=black!75] (8.10,0) rectangle (8.45,0.24);
  \node[anchor=west, font=\footnotesize] at (8.53,0.12) {odd child $k$ ($\eps=-1$)};
\end{scope}
\end{tikzpicture}
\caption{The three quadrangulations of the hexagon ($q=2$) at $(x_0,\dots,x_5)=(0,1,2,3,4,6)$, corresponding to the three diagonals $\{0,3\}$, $\{1,4\}$, and $\{2,5\}$. In each panel, the arrow goes from the even root (label $l$, containing the thick edge $\{0,5\}$) to its child (label $k$, with $k\le l$). Below each hexagon are its cross-ratios and its real summand in~\eqref{eq:U2}; adding the three panels and multiplying by $(2/\pi)^2$ gives $U_2$.}\label{fig:hexagon}
\end{figure}

\begin{remark}[Relation to Rudenko's hyperbolic formula]\label{rem:rudenko}
Rudenko~\cite{Rudenko2023} develops the quadrangulation formula for projective orthoschemes and derives the hyperbolic volume formula via periods. The signed square roots of cross-ratios and the quadrangulation indexing in~\eqref{eq:main} have this precedent. Here $U$ is a signed combination of spherical orthoscheme volumes. Theorem~\ref{thm:main} supplies a direct Gaussian proof, an exact series convergence criterion, and the contour prescription in Figure~\ref{fig:contour}. The proof uses Gaussian conditioning and a combinatorial cancellation.
\end{remark}

\subsection{Expected maxima of Gaussian vectors}

Write $\Phi$ and $\varphi$ for the standard Gaussian distribution function and density. For independent standard Gaussian variables, only the values of $U$ at the integer configurations $(0,1,\dots,2q,2q+2)$ arise. Set $U_0\defeq1$, and for $q\ge1$ define
\begin{equation}\label{eq:Uq}
U_q\defeq U(0,1,\dots,2q,2q+2),\qquad w_0\defeq1,\qquad w_N\defeq\frac{2^{N-1}}{N!}\quad(N\ge1).
\end{equation}

\begin{mainresult}
\begin{theorem}[Independent variables]\label{thm:iid}
For every $n\ge2$ and independent standard Gaussian variables $G_1,\dots,G_n$,
\begin{equation}\label{eq:iid}
\EE[\max(G_1,\dots,G_n)]=\frac{n!}{2^{n-1}\sqrt\pi}\sum_{q=0}^{\lfloor n/2\rfloor-1}w_{n-2-2q}\,U_q.
\end{equation}
Equivalently,
\begin{equation}\label{eq:binomial}
\EE[\max(G_1,\dots,G_n)]=\frac1{\sqrt\pi}\sum_{k=1}^{\lfloor n/2\rfloor}
\Bigl(\binom n{2k}+\ind{\{n=2k\}}\Bigr)C_k,\qquad
C_k\defeq\frac{(2k)!}{4^k}U_{k-1}.
\end{equation}
This is $1/\sqrt\pi$ times a finite $\mathbb Q(\ii)[1/\pi]$-linear combination of multiple polylogarithms of weight at most $\lfloor n/2\rfloor-1$, with arguments given by square roots of positive rational numbers times $\pm1$ or $\pm\ii$. Outside $\mathcal D$ the contour in~\eqref{eq:quad-contour} specifies the values. For example, at $(0,1,\dots,8,10)$ the subpolygon $0,1,2,7,8,9$ has $C(H)=1$, so an inner letter can equal $1$.
\end{theorem}
\end{mainresult}

\begin{example}[Small $n$, the hexagon $q=2$, and explicit dilogarithms]\label{ex:hexagon}
In~\eqref{eq:binomial}, the first three constants are $C_1=\frac12$, $C_2=-\frac3\pi\arctan\frac1{\sqrt2}$, and $C_3=\frac{45}4 U_2$. Substituting $U_0=1$ and $U_1=-\frac2\pi\arctan\frac1{\sqrt2}$ (from Example~\ref{ex:q1}) recovers the classical elementary formulas for $n\le5$ (summarized in Table~\ref{tab:exact}).

The first constant of weight~$2$ is $U_2=U(0,1,2,3,4,6)$, corresponding to the three quadrangulations of the hexagon in Figure~\ref{fig:hexagon}. Labeling the even root by an odd integer $l$ and its child by an odd integer $k$, the admissibility rule~\eqref{eq:admissible} imposes $k\le l$ in all three cases. (For $q\ge3$, an odd quadrilateral such as $1234$ can itself have children, which are then subject to the strict inequality in~\eqref{eq:admissible}.) Since $(-1)^{(k+1)/2}(-1)^{(l+1)/2}=-(-1)^{(k+l)/2}$, reading the three panels of Figure~\ref{fig:hexagon} gives directly
\begin{equation}\label{eq:U2}
U_2=\frac4{\pi^2}\sum_{l}\ \sum_{k\le l}\frac{(-1)^{(k+l)/2}}{k\,l}\Bigl(3^{k/2-l}-3^{-k/2}-\bigl(\tfrac23\bigr)^{l/2}2^{-k/2}\Bigr),
\end{equation}
where $k$ and $l$ range over the odd positive integers. The configuration $(0,1,2,3,4,6)$ lies on $\partial\mathcal D$ because $c_{0345}=1$, and the outer sum over $l$ of the term $-3^{-k/2}$ converges conditionally (justified via Abel's theorem in the proof of Theorem~\ref{thm:iid}).

In weight~$2$, every hexagon double sum reduces explicitly to the classical single-variable dilogarithm $\Li_2$. Indeed, for any $a,b>0$ with $b\le1$ and $ab<1$, set
\[
S(a,b)\defeq\sum_{\substack{1\le k\le l\\ k,l\text{ odd}}}\frac{(-1)^{(k+l)/2}}{k\,l}\,a^k b^l.
\]
Writing $k=2r+1$, $l=2s+1$ ($0\le r\le s$), differentiating term by term in $b\in\oointerval01$, and summing the geometric series $\sum_{s\ge r}(-b^2)^s=(-1)^r b^{2r}/(1+b^2)$ yields
\[
\frac{\partial S}{\partial b}(a,b)=-\sum_{r=0}^\infty\frac{a^{2r+1}b^{2r}}{(2r+1)(1+b^2)}=-\frac{1}{2b(1+b^2)}\log\frac{1+ab}{1-ab}.
\]
Integrating over $t\in[0,b]$ (and passing to $b=1$ by Abel's theorem) gives the single real integral $S(a,b)=-\frac12\int_0^b\frac1{t(1+t^2)}\log\frac{1+at}{1-at}\,dt$. Splitting $\frac1{t(1+t^2)}=\frac1t-\operatorname{Re}\frac1{t+\ii}$, the first part integrates to $\frac12(\Li_2(-ab)-\Li_2(ab))$, while for $\alpha=\pm a$ the substitution $1+\alpha t=(1-\ii\alpha)(1-u(t))$ with $u(t)\defeq-\frac{\alpha(t+\ii)}{1-\ii\alpha}$ (which stays inside the open unit disc $|u(t)|<1$ for all $t\in[0,b]$ since $\alpha^2b^2<1$) gives
\[
\int_0^b\frac{\log(1+\alpha t)}{t+\ii}\,dt=\log(1-\ii\alpha)\log(1-\ii b)-\Li_2\Bigl(-\frac{\alpha(b+\ii)}{1-\ii\alpha}\Bigr)+\Li_2\Bigl(-\frac{\ii\alpha}{1-\ii\alpha}\Bigr).
\]
Subtracting $\alpha=-a$ from $\alpha=a$ and taking $\frac12\operatorname{Re}$ cancels the $t=0$ dilogarithms (whose arguments are complex conjugates) and yields the closed form
\begin{equation}\label{eq:S-dilog}
\begin{split}
S(a,b)&=-\arctan a\,\arctan b+\frac12\bigl(\Li_2(-ab)-\Li_2(ab)\bigr)\\
&\quad+\frac12\operatorname{Re}\!\left[\Li_2\Bigl(\frac{a(b+\ii)}{1+\ii a}\Bigr)-\Li_2\Bigl(\frac{-a(b+\ii)}{1-\ii a}\Bigr)\right],
\end{split}
\end{equation}
in which every argument of $\Li_2$ lies strictly inside the open unit disc. By~\eqref{eq:U2},
\begin{equation}\label{eq:U2-dilog}
U_2=\frac4{\pi^2}\Bigl(S\bigl(\sqrt3,\tfrac13\bigr)-S\bigl(\tfrac1{\sqrt3},1\bigr)-S\bigl(\tfrac1{\sqrt2},\sqrt{\tfrac23}\bigr)\Bigr)\approx0.1583183206,
\end{equation}
which expresses $\EE[\max(G_1,\dots,G_6)]$ and $\EE[\max(G_1,\dots,G_7)]$ explicitly through classical dilogarithms (Table~\ref{tab:exact}).
\end{example}

\begin{table}[ht]
\centering
\caption{Explicit formulas for $\EE[\max(G_1,\dots,G_n)]$ ($n\le7$) from Theorem~\ref{thm:iid}, with $U_2$ given in closed dilogarithmic form by~\eqref{eq:S-dilog}--\eqref{eq:U2-dilog}.}\label{tab:exact}
\smallskip
\renewcommand{\arraystretch}{1.35}
\begin{tabular}{@{}clc@{}}
\toprule
$n$ & Exact formula for $\EE[\max(G_1,\dots,G_n)]$ & Numerical value \\
\midrule
$2$ & $\dfrac{1}{\sqrt\pi}$ & $0.564190$ \\[8pt]
$3$ & $\dfrac{3}{2\sqrt\pi}$ & $0.846284$ \\[8pt]
$4$ & $\dfrac{3}{\sqrt\pi}\Bigl(1-\dfrac2\pi\arctan\dfrac1{\sqrt2}\Bigr)$ & $1.029375$ \\[10pt]
$5$ & $\dfrac{5}{\sqrt\pi}\Bigl(1-\dfrac3\pi\arctan\dfrac1{\sqrt2}\Bigr)$ & $1.162964$ \\[10pt]
$6$ & $\dfrac{45}{2\sqrt\pi}\Bigl(\dfrac13-\dfrac2\pi\arctan\dfrac1{\sqrt2}+U_2\Bigr)$ & $1.267206$ \\[10pt]
$7$ & $\dfrac{315}{4\sqrt\pi}\Bigl(\dfrac2{15}-\dfrac4{3\pi}\arctan\dfrac1{\sqrt2}+U_2\Bigr)$ & $1.352178$ \\
\bottomrule
\end{tabular}
\end{table}

We now turn to dependent Gaussian variables. Let $n\ge2$, and let $(X_1,\dots,X_n)$ be a centered jointly Gaussian vector with an arbitrary covariance matrix. Two variables that are almost surely equal can be replaced by one of them without changing the maximum. We therefore assume that $D_{ij}\defeq\Var(X_i-X_j)>0$ for all $i\ne j$. Let $r$ denote the rank of the covariance matrix of $(X_1-X_n,\dots,X_{n-1}-X_n)$, so that $1\le r\le n-1$, and put $m\defeq r-1$.

For three variables, the formula can be found directly. We have $\max_iX_i-\min_iX_i=\frac12(|X_1-X_2|+|X_1-X_3|+|X_2-X_3|)$. By symmetry, $\EE[\min_iX_i]=-\EE[\max_iX_i]$, and $\EE|X_i-X_j|=\sqrt{2D_{ij}/\pi}$. Hence
\begin{equation}\label{eq:three}
\EE[\max(X_1,X_2,X_3)]=\frac1{2\sqrt{2\pi}}\bigl(\sqrt{D_{12}}+\sqrt{D_{13}}+\sqrt{D_{23}}\bigr).
\end{equation}
The number $\sqrt{D_{ij}}$ is the distance between $X_i$ and $X_j$ in $L^2$, so that the expected maximum is proportional to the perimeter of a triangle. The general formula is also a sum over pairs of variables. Each distance $\sqrt{D_{ij}}$ is multiplied by the probability that $X_i$ and $X_j$ are the two largest variables, given that they are equal.

Let $\mathcal E$ be the set of all pairs $i<j$ such that no variable $X_k$ is almost surely equal to $X_i+t(X_j-X_i)$ with $t<0$ or $t>1$. For $(i,j)\in\mathcal E$, let $B_{ij}$ be the set of all indices $k$ such that $X_i-X_k$ is not almost surely proportional to $X_i-X_j$, and let $\mathbf Y=(Y_k)_{k\in B_{ij}}$ be a centered Gaussian vector whose covariance matrix is the conditional covariance matrix of $(X_i-X_k)_{k\in B_{ij}}$ given $X_i=X_j$. This matrix has rank $m$. For any fixed positive weights $\lambda_k>0$, put $Z\defeq\sum_{k\in B_{ij}}\lambda_kY_k$, and for a sequence $\sigma=(\sigma_1,\dots,\sigma_m)$ of elements of $B_{ij}$ define
\begin{equation}\label{eq:S}
S_l\defeq\Var(Z\mid Y_{\sigma_1},\dots,Y_{\sigma_l}),\qquad
\eps(\sigma)\defeq\prod_{l=1}^m\sgn\Cov(Y_{\sigma_l},Z\mid Y_{\sigma_1},\dots,Y_{\sigma_{l-1}}).
\end{equation}
We say that $\sigma$ is \emph{reduced} if the following holds for every $1\le l\le m$: the conditional variance of $Y_{\sigma_l}$ given $Y_{\sigma_1},\dots,Y_{\sigma_{l-1}}$ is positive, and no $Y_k$ with $k<\sigma_l$ and positive conditional variance has conditional correlation $1$ with $Y_{\sigma_l}$. Let $\mathcal S_{ij}$ be the set of all reduced sequences. If $\sigma$ is reduced, then $S_m=0$. The event that all $Y_k$ are positive corresponds to a cone, and $Z$ corresponds to a fixed vector $\mathbf o$. This vector is projected successively onto the hyperplanes that correspond to $Y_{\sigma_1}=0$, $Y_{\sigma_2}=0$, and so on, and $S_l$ is the squared length of its $l$th projection. The successive projections span an orthoscheme cone, and $\eps(\sigma)$ is the sign with which this cone is counted (Lemma~\ref{lem:cone}). All quantities in~\eqref{eq:S} are explicit rational functions of the covariances of $(X_1,\dots,X_n)$.

If the covariance matrix of $(X_1-X_n,\dots,X_{n-1}-X_n)$ is nonsingular, then $r=n-1$, the set $\mathcal E$ contains all pairs $i<j$, and $\mathcal S_{ij}$ is the set of all $(n-2)!$ orderings of $\{1,\dots,n\}\setminus\{i,j\}$.

\begin{mainresult}
\begin{theorem}[Dependent variables]\label{thm:general}
For every choice of positive weights $\lambda_k>0$ (which may depend on $i$ and $j$),
\begin{equation}\label{eq:general}
\EE[\max(X_1,\dots,X_n)]=\sum_{(i,j)\in\mathcal E}\sqrt{\frac{D_{ij}}{2\pi}}\ \sum_{\sigma\in\mathcal S_{ij}:\ \eps(\sigma)\ne0}\eps(\sigma)\,V(0,S_{m-1},S_{m-2},\dots,S_0),
\end{equation}
where the inner sum equals $1$ if $m=0$, and where for $x_0<\dots<x_m$ and $x_{m+1}\defeq\infty$,
\begin{equation}\label{eq:V}
V(x_0,\dots,x_m)\defeq2^{-m}\sum_{\mathcal I}\ \prod_{\{a+1,\dots,a+2q\}\in\mathcal I}U(x_a,x_{a+1},\dots,x_{a+2q+1}),
\end{equation}
The sum is over disjoint, non-adjacent intervals of even length in $\{1,\dots,m\}$, including the empty collection. The coefficients of $\sqrt{D_{ij}}$ are polynomials in multiple polylogarithms of total weight at most $\lfloor(r-1)/2\rfloor$, evaluated at algebraic functions of the covariances, with powers of $\pi$ in the denominators.
\end{theorem}
\end{mainresult}

The variables in Theorem~\ref{thm:general} are centered. With different means, the cones that appear in the proof become translated polyhedra, which are not invariant under dilations, and the formula does not apply. For the same reason, the distribution function $\PP(\max_i X_i\le t)=\PP(X_1\le t,\dots,X_n\le t)$ admits a multiple-polylogarithm formula via Lemma~\ref{lem:cone} and Theorem~\ref{thm:main} at the centered threshold $t=0$, whereas for $t\ne0$ the shifted orthant is no longer a cone (for independent standard variables the distribution is directly $\Phi(t)^n$, and Theorem~\ref{thm:moments} below yields all moments of the maximum in the general dependent setting).

Formula~\eqref{eq:general} is the classical sum over the edges of a polytope, with the external angles expressed by polylogarithms. Write $X_i-X_n=\langle\mathbf a_i,\mathbf G\rangle$ with $\mathbf a_i\in\R^r$ and a standard Gaussian vector $\mathbf G$ in $\R^r$. The pairs in $\mathcal E$ whose inner sum in~\eqref{eq:general} is positive are the edges of the polytope with vertices among $\mathbf a_1,\dots,\mathbf a_n$, the number $\sqrt{D_{ij}}$ is the length of the edge, and the inner sum is the fraction of the hyperplane orthogonal to the edge that is occupied by the normal cone of the edge (Figure~\ref{fig:edges}). The rank $r$, and not the number $n$ of variables, determines the weight.

\begin{example}[Rank two and rank three]\label{ex:rank}
For $r=2$, the normal cone of an edge is a half-line, so that the inner sum equals $\frac12$ and
\[
\EE[\max(X_1,\dots,X_n)]=\frac{L}{2\sqrt{2\pi}},
\]
where $L$ is the perimeter of the convex hull of $\mathbf a_1,\dots,\mathbf a_n$. This extends~\eqref{eq:three}. For $r=3$, the inner sum is the angle of the normal cone divided by $2\pi$. For instance, the six variables $\pm G_1,\pm G_2,\pm G_3$ correspond to the vertices of an octahedron, which has $12$ edges of length $\sqrt2$ whose normal cones have the angle $\arccos\frac13$. Hence
\[
\EE[\max(|G_1|,|G_2|,|G_3|)]=12\cdot\frac{\sqrt2}{\sqrt{2\pi}}\cdot\frac{\arccos\frac13}{2\pi}=\frac{6}{\pi^{3/2}}\arccos\frac13\approx1.32639.
\]
\end{example}

\begin{example}[Worked correlated case: four-point Brownian motion]\label{ex:brownian4}
Consider a standard Brownian motion sampled at times $0,1,2,3$: $(X_0,X_1,X_2,X_3)=(0,B_1,B_2,B_3)$, so that $\Cov(X_i,X_j)=\min(i,j)$ and $D_{ij}=|i-j|$ ($r=3$, $m=2$). In Theorem~\ref{thm:general}, formula~\eqref{eq:V} together with~\eqref{eq:q1} gives $V(0,S_1,S_0)=\frac14\bigl(1-\frac2\pi\arctan\sqrt{S_1/(S_0-S_1)}\bigr)$. Taking unit weights $\lambda_k=1$ for the pair $(0,1)$ ($D_{01}=1$), conditioning on $B_1=0$ gives covariance $\bigl(\begin{smallmatrix}1&1\\1&2\end{smallmatrix}\bigr)$ for $(Y_2,Y_3)=(-B_2,-B_3)$ and $S_0=\Var(Y_2+Y_3)=5$:
\begin{itemize}
\item $\sigma=(2,3)$: $S_1=\Var(Z\mid Y_2)=1$, $\eps(2,3)=+1$, $V(0,1,5)=\frac14(1-\frac2\pi\arctan\frac12)$;
\item $\sigma=(3,2)$: $S_1=\Var(Z\mid Y_3)=\frac12$, $\eps(3,2)=+1$, $V(0,\frac12,5)=\frac14(1-\frac2\pi\arctan\frac13)$.
\end{itemize}
Since $\arctan\frac12+\arctan\frac13=\frac\pi4$, the inner sum for $(0,1)$ equals $\frac38$ (matching $\frac14+\frac1{2\pi}\arcsin\frac1{\sqrt2}$). Repeating this calculation yields the six conditional orthant probabilities:
\[
\begin{array}{c|cccccc}
(i,j)&(0,1)&(0,2)&(0,3)&(1,2)&(1,3)&(2,3)\\
\hline
\PP(\mathbf Y>0)&3/8&1/4&1/3&1/4&1/4&3/8 .
\end{array}
\]
Substituting into~\eqref{eq:general} gives $\EE[\max(0,B_1,B_2,B_3)]=(1+1/\sqrt2+1/\sqrt3)/\sqrt{2\pi}\approx0.911367$. This agrees with Spitzer's identity on an equidistant grid, $\EE[\max_{0\le j\le m}B_{jh}]=\sqrt{h/(2\pi)}\sum_{j=1}^m j^{-1/2}$~\cite{JanssenVanLeeuwaarden2009}, while Theorem~\ref{thm:general} also applies to arbitrary irregular grids.
\end{example}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small]
\begin{scope}
\coordinate (a) at (0,0); \coordinate (b) at (2.5,-0.35); \coordinate (c) at (3.4,1.5); \coordinate (d) at (1.7,2.7); \coordinate (e) at (-0.3,1.75);
\filldraw[fill=black!5, draw=seriesone, line width=1.2pt, line join=round] (a)--(b)--(c)--(d)--(e)--cycle;
\foreach \p/\q in {a/b,b/c,c/d,d/e,e/a} \draw[-{Stealth[length=2mm]}, seriestwo!90!black, line width=.9pt] ($(\p)!.5!(\q)$) -- ($(\p)!.5!(\q)!7.5mm!-90:(\q)$);
\foreach \p in {a,b,c,d,e} \fill (\p) circle (1.7pt);
\fill (1.35,1.15) circle (1.7pt);
\node[below left=-1pt] at (a) {$\mathbf a_1$}; \node[below right=-1pt] at (b) {$\mathbf a_2$}; \node[right=1pt] at (c) {$\mathbf a_3$};
\node[above=1pt] at (d) {$\mathbf a_4$}; \node[left=1pt] at (e) {$\mathbf a_5$}; \node[right=1pt] at (1.35,1.15) {$\mathbf a_6$};
\node at (1.55,-1.75) {rank $r=2$};
\end{scope}
\begin{scope}[xshift=8.2cm, yshift=1.05cm, x={(-1.3cm,-0.38cm)}, y={(1.15cm,-0.42cm)}, z={(0cm,1.6cm)}]
\coordinate (p1) at (1,0,0); \coordinate (m1) at (-1,0,0); \coordinate (p2) at (0,1,0); \coordinate (m2) at (0,-1,0); \coordinate (p3) at (0,0,1); \coordinate (m3) at (0,0,-1);
\draw[dashed, black!55] (m1)--(m2) (m2)--(m3) (m1)--(m3);
\draw[line width=.8pt] (p1)--(m2) (p1)--(p2) (p1)--(p3) (p1)--(m3) (p2)--(m3) (m2)--(p3) (m1)--(p2) (m1)--(p3);
\coordinate (mid) at (0,.5,.5); \coordinate (s1) at (.62,1.12,1.12); \coordinate (s2) at (-.62,1.12,1.12);
\fill[seriestwo!35] (mid) -- (s1) -- (s2) -- cycle;
\draw[seriestwo!90!black, line width=.9pt] (s1) -- (mid) -- (s2);
\draw[seriesone, line width=1.8pt] (p2)--(p3);
\foreach \p in {p1,m1,p2,m2,p3,m3} \fill (\p) circle (1.7pt);
\node[above=1pt] at (p3) {$\mathbf e_3$}; \node[below=1pt] at (m3) {$-\mathbf e_3$}; \node[right=1pt] at (p2) {$\mathbf e_2$}; \node[left=1pt] at (m2) {$-\mathbf e_2$};
\node[below left=-2pt] at (p1) {$\mathbf e_1$}; \node[right=1pt, black!65] at (m1) {$-\mathbf e_1$};
\node[anchor=west, font=\footnotesize, text=seriestwo!85!black] at (-0.65,1.35,1.25) {normal cone ($\arccos\tfrac13$)};
\node[anchor=west, font=\footnotesize, text=seriesone!90!black] at (-0.35,1.30,0.22) {edge ($\sqrt{D_{ij}}$)};
\end{scope}
\node at (8.2,-1.75) {rank $r=3$};
\end{tikzpicture}
\caption{The edges and normal cones in Theorem~\ref{thm:general}. Left: six variables whose differences have rank $2$. Only the five edges of the convex hull contribute, and the normal cone of an edge is a half-line (arrow). The point $\mathbf a_6$ does not contribute. Right: the variables $\pm G_1,\pm G_2,\pm G_3$. The normal cone of the thick edge (of length $\sqrt{D_{ij}}=\sqrt2$) between $\mathbf e_2$ and $\mathbf e_3$ is the shaded sector, with angle $\arccos\frac13$.}\label{fig:edges}
\end{figure}

Suppose that $\Var X_i>0$ for all $i$ and that $X_i\ne\pm X_j$ with positive probability for all $i\ne j$. If the vector $(X_1,\dots,X_n)$ has rank $r_0\ge1$, then the differences of the $2n$ variables $\pm X_1,\dots,\pm X_n$ also have rank $r_0$, because $X_i-(-X_i)=2X_i$. Theorem~\ref{thm:general} therefore gives $\EE[\max(|X_1|,\dots,|X_n|)]$ with polylogarithms of weight at most $\lfloor(r_0-1)/2\rfloor$.

\begin{example}[Independent absolute Gaussian maxima]\label{ex:absolute}
For $n\ge2$ and independent standard Gaussian variables $G_i$, write $A_n=\max_{i\le n}|G_i|$. Integration by parts with $2\Phi(x)-1$ on $x>0$ gives
\[
\EE[A_n]=4n(n-1)\int_0^\infty \varphi(x)^2(2\Phi(x)-1)^{n-2}\,dx
=\frac{2^{n-1}n!}{\sqrt\pi}\,V(0,2,3,\dots,n).
\]
Indeed, $\varphi^2$ is $1/(2\sqrt\pi)$ times the density of an independent $\Gamma\sim\mathcal N(0,1/2)$. In the integral, $\Gamma>0$ and all $n-2$ other variables lie between $-\Gamma$ and $\Gamma$. Choosing their signs and ordering their magnitudes contributes the factor $2^{n-2}(n-2)!$. The resulting ordered positive cone has precisions $(2,1,\dots,1)$. For example, the two nonempty intervals in~\eqref{eq:V} for $n=4$ give
\[
\EE[A_4]=\frac{24}{\sqrt\pi}\Bigl(\frac12-\frac2\pi\arctan\frac1{\sqrt2}\Bigr)
\approx1.464728 .
\]
\end{example}

In~\eqref{eq:V}, the empty collection $\mathcal I=\emptyset$ contributes $1$, and by Lemma~\ref{lem:blocks} the quantity $V(x_0,\dots,x_m)$ equals the ordering probability $\PP(N_1>\dots>N_m>0)$ for independent centered Gaussian variables with variances $1/(x_i-x_{i-1})$. For direct numerical evaluation, the following positive-term expansion avoids both analytic continuation and alternating cancellations, and it converges for every $x_0<\dots<x_m$. We use the convention $(-1)!!\defeq0!!\defeq1$.

\begin{proposition}[Positive series]\label{prop:series}
Let $m\ge1$, set $r_i\defeq(x_m-x_{m-i})/(x_m-x_{m-i-1})\in\oointerval01$ for $1\le i\le m-1$, and put $\kappa_m\defeq(2\pi)^{-m/2}$ if $m$ is even and $\kappa_m\defeq\frac12(2\pi)^{-(m-1)/2}$ if $m$ is odd. Then
\begin{equation}\label{eq:series}
V(x_0,\dots,x_m)=\kappa_m\prod_{i=1}^{m-1}\sqrt{1-r_i}\ \sum_{k_1<\dots<k_{m-1}}\ \prod_{i=1}^{m-1}\frac{(k_i-1)!!}{k_i!!}\,r_i^{k_i/2},
\end{equation}
where the sum ranges over all integers $0<k_1<\dots<k_{m-1}$ satisfying $k_i\equiv i\pmod2$. In particular, for $n\ge3$, the expected maximum of $n$ independent standard Gaussian variables equals $\frac{n!}{2\sqrt\pi}$ times the right-hand side of~\eqref{eq:series} with $m=n-2$ and
\[
r_i=\frac{i(i+3)}{(i+1)(i+2)}.
\]
\end{proposition}

For instance, when $n=4$ ($m=2$, $r_1=\frac23$, $\kappa_2=(2\pi)^{-1}$), Proposition~\ref{prop:series} yields the geometrically convergent positive series
\[
\EE[\max(G_1,\dots,G_4)]=\frac{2\sqrt2}{\pi^{3/2}}\sum_{r=0}^\infty\frac{(2r)!!}{(2r+1)!!}\Bigl(\frac23\Bigr)^r,
\]
whose partial sums approach $1.029375\dots$ monotonically from below.

\begin{remark}[Numerical behavior outside $\mathcal D$]\label{rem:singular-domain}
For independent standard Gaussian variables, the configuration $(0,1,\dots,2q,2q+2)$ lies strictly inside $\mathcal D$ for $q=1$ ($n=4,5$), on the boundary $\partial\mathcal D$ for $q=2$ ($n=6,7$), and strictly outside $\overline{\mathcal D}$ for every $q\ge3$ (i.e., $n\ge8$; already at $q=3$ one has $C(0,3,4,7)=\frac{3\cdot4}{1\cdot8}=\frac32>1$). Thus, for $n\ge8$, the quadrangulation series~\eqref{eq:main} diverges and requires analytic continuation. More generally, the series converges absolutely only on $\mathcal D$. If $c(0,a,b,2q+1)\ge1$ for some odd $a<b$ with $b$ even, take a quadrangulation with this root, fix admissible labels of the other quadrilaterals, and let the label $K$ of the root tend to infinity. The terms are of the order of $c(0,a,b,2q+1)^{K/2}/K$ in absolute value, and their sum is infinite. The contour in~\eqref{eq:quad-contour} applies to every such configuration. Proposition~\ref{prop:series} gives a second way to evaluate each $V$ using positive terms. The outer sum in~\eqref{eq:general} can still have cancellations.
\end{remark}

\begin{remark}[Classical polylogarithms in weight three]
Rudenko's depth reduction theorem~\cite[Theorem 1.1]{Rudenko2023} expresses weight-three multiple polylogarithms in terms of classical trilogarithms and products of functions of lower weight. Thus the independent means at $n=8,9$ also admit classical-polylogarithm representations. Kellerhals~\cite{Kellerhals1995} already gave trilogarithmic volume formulas in dimension five and indicated the continuation to the spherical case. A compact, specialized trilogarithm expression for the constant $U_3$ remains to be worked out here. Formula~\eqref{eq:quad-contour} provides a direct value.
\end{remark}

\subsection{Order statistics and higher moments}

Let $X_{(1)}\le\dots\le X_{(n)}$ denote the order statistics of $(X_1,\dots,X_n)$. Their product moments follow from the same orthant probabilities, by means of a reduction formula. For jointly Gaussian centered variables $W_1,\dots,W_p$ and $(Y_k)_{k\in B}$, where $B$ is a finite set and $\Var Y_k>0$ for all $k\in B$, write
\begin{equation}\label{eq:M}
M(W_1,\dots,W_p\,;(Y_k)_{k\in B})\defeq\EE\Bigl[W_1\cdots W_p\,\ind{\{Y_k>0\text{ for all }k\in B\}}\Bigr].
\end{equation}

\begin{mainresult}
\begin{theorem}[Moments of order statistics]\label{thm:moments}
Let $(X_1,\dots,X_n)$ be a centered Gaussian vector with $D_{ij}>0$ for all $i\ne j$, let $r$ be the rank of the covariance matrix of $(X_1-X_n,\dots,X_{n-1}-X_n)$, and let $p\ge1$ and $k_1,\dots,k_p\in\{1,\dots,n\}$. Then
\begin{equation}\label{eq:perm}
\EE[X_{(k_1)}\cdots X_{(k_p)}]=\sum_\tau M\bigl(X_{\tau(k_1)},\dots,X_{\tau(k_p)}\,;(X_{\tau(i+1)}-X_{\tau(i)})_{1\le i\le n-1}\bigr),
\end{equation}
where $\tau$ runs over all permutations of $\{1,\dots,n\}$, and each term is computed by at most $p$ successive applications of the reduction formula
\begin{align}\label{eq:reduction}
M(W_1,\dots,W_p\,;(Y_k)_{k\in B})={}&\sum_{i=2}^p\Cov(W_1,W_i)\,M\bigl((W_j)_{j\ne1,i}\,;(Y_k)_{k\in B}\bigr)\notag\\
&+\sum_{k\in B'}\frac{\Cov(W_1,Y_k)}{\sqrt{2\pi\Var Y_k}}\,M\bigl(W_2^k,\dots,W_p^k\,;(Y_l^k)_{l\in B_k}\bigr).
\end{align}
Here $B'\subseteq B$ contains exactly one index from each class of variables $Y_k$ that are positive multiples of each other, $W^k\defeq W-\EE[W\mid Y_k]$ and $Y_l^k\defeq Y_l-\EE[Y_l\mid Y_k]$ denote the residuals after conditioning on $Y_k$, and $B_k$ is the set of all $l\in B$ with $\Var Y_l^k>0$. Consequently, $\EE[X_{(k_1)}\cdots X_{(k_p)}]$ is a finite linear combination of polynomials in multiple polylogarithms divided by powers of $\pi$. The coefficients and the arguments are algebraic functions of the covariances, and the total weight is at most
\[
\Bigl\lfloor\frac r2\Bigr\rfloor\ \text{ if $p$ is even},\qquad \Bigl\lfloor\frac{r-1}2\Bigr\rfloor\ \text{ if $p$ is odd}.
\]
\end{theorem}
\end{mainresult}

The formula for the variance of the maximum follows from $p=1$ and $p=2$. The square of the expected maximum is a polynomial of total weight at most $2\lfloor(r-1)/2\rfloor$, so the total weight in the variance can exceed $\lfloor r/2\rfloor$. For the maximum, the sum~\eqref{eq:perm} can be replaced by the sum of the $n$ terms $M(X_i,\dots,X_i\,;(X_i-X_k)_{k\ne i})$. If variables coincide almost surely, sum over permutations of the distinct values and read off each requested rank after repeating every value according to its multiplicity. For example, the second order statistic of $(X,X,Y)$ is $X$. If all the variables coincide, their product moment is the ordinary Gaussian moment of the common variable.

For independent standard Gaussian variables, every conditioning step leads to an integral of the same form, and the arguments are again square roots of rational numbers. For integers $s\ge1$ and $N\ge0$, put
\begin{equation}\label{eq:K}
K(s,N)\defeq\frac{N!}{2^N\sqrt s\,(2\pi)^{(s-1)/2}}\sum_{q=0}^{\lfloor N/2\rfloor}w_{N-2q}\,U(0,1,\dots,2q,2q+s),
\end{equation}
where the function $U$ of two points equals $1$, and define $M_p(s,N)$ for $p\ge0$ by $M_0\defeq K$ and
\begin{equation}\label{eq:iidrec}
M_p(s,N)\defeq\frac1s\bigl((p-1)\,M_{p-2}(s,N)+N\,M_{p-1}(s+1,N-1)\bigr)\qquad(p\ge1),
\end{equation}
where the first term is omitted if $p=1$ and the second term is omitted if $N=0$.

\begin{proposition}[Moments for independent variables]\label{prop:iidmoments}
Let $G_{(1)}\le\dots\le G_{(n)}$ be the order statistics of $n$ independent standard Gaussian variables. For all $1\le k\le n$ and $p\ge1$,
\begin{equation}\label{eq:iidmoments}
\EE[G_{(k)}^p]=n\binom{n-1}{k-1}\sum_{j=0}^{n-k}(-1)^j\binom{n-k}j\,M_p(1,k-1+j).
\end{equation}
In particular, for every $n\ge3$,
\begin{equation}\label{eq:secondmoment}
\EE[\max(G_1,\dots,G_n)^2]=1+\frac{n!}{2^{n-1}\sqrt3\,\pi}\sum_{q=0}^{\lfloor(n-3)/2\rfloor}w_{n-3-2q}\,U(0,1,\dots,2q,2q+3).
\end{equation}
\end{proposition}

\begin{example}[Second moment and variance of the maximum]\label{ex:variance}
By~\eqref{eq:q1}, $U(0,1,2,5)=-\frac2\pi\arctan\sqrt{\frac35}$. Formula~\eqref{eq:secondmoment} is therefore elementary for $n\le6$:
\begin{align*}
\EE[\max(G_1,G_2,G_3)^2]&=1+\frac{\sqrt3}{2\pi},&
\EE[\max(G_1,\dots,G_5)^2]&=1+\frac{5\sqrt3}{2\pi}\Bigl(1-\frac2\pi\arctan\sqrt{\tfrac35}\Bigr),\\
\EE[\max(G_1,\dots,G_4)^2]&=1+\frac{\sqrt3}\pi,&
\EE[\max(G_1,\dots,G_6)^2]&=1+\frac{5\sqrt3}{\pi}\Bigl(1-\frac3\pi\arctan\sqrt{\tfrac35}\Bigr).
\end{align*}
The first term of weight $2$ in the second moment is $U(0,1,2,3,4,7)$, at $n=7$. For the expected maximum, the first such term is $U_2$, at $n=6$. The variance of the maximum is therefore elementary for $n\le5$. Table~\ref{tab:variance} gives the numerical values.
\end{example}

\begin{table}[ht]
\centering
\caption{Mean, second moment, and variance of the maximum of $n$ independent standard Gaussian variables, computed from~\eqref{eq:iid} and~\eqref{eq:secondmoment}. The last two columns give the largest weight in the formulas for the first two moments.}\label{tab:variance}
\smallskip

\begin{tabular}{@{}cccccc@{}}
\toprule
$n$ & $\EE[\max]$ & $\EE[\max^2]$ & $\Var[\max]$ & weight, first moment & weight, second moment\\
\midrule
$2$ & $0.564190$ & $1.000000$ & $0.681690$ & $0$ & $0$\\
$3$ & $0.846284$ & $1.275664$ & $0.559467$ & $0$ & $0$\\
$4$ & $1.029375$ & $1.551329$ & $0.491715$ & $1$ & $0$\\
$5$ & $1.162964$ & $1.800020$ & $0.447534$ & $1$ & $1$\\
$6$ & $1.267206$ & $2.021739$ & $0.415927$ & $2$ & $1$\\
$7$ & $1.352178$ & $2.220304$ & $0.391918$ & $2$ & $2$\\
$8$ & $1.423600$ & $2.399535$ & $0.372897$ & $3$ & $2$\\
\bottomrule
\end{tabular}
\end{table}

\paragraph{Elliptically distributed vectors.}
In the standard radial representation of an elliptical law~\cite{CambanisHuangSimons1981}, let $\mathbf U$ be uniform on $S^{d-1}$, let $R\ge0$ be independent of $\mathbf U$, and write $\mathbf X=R\,\mathbf A\mathbf U$ with a fixed matrix $\mathbf A$. For any order-statistic product of degree $p$, its moment is the corresponding Gaussian moment for $\mathbf A\mathbf G$ multiplied by
\begin{equation}\label{eq:radial}
\frac{\EE[R^p]}{2^{p/2}\Gamma((d+p)/2)/\Gamma(d/2)} ,
\end{equation}
provided $\EE[R^p]<\infty$. Indeed, order statistics commute with multiplication by a nonnegative scalar, and a standard Gaussian vector has the polar representation $\mathbf G\stackrel d=\chi_d\mathbf U$ with independent radius and direction. In particular, if $\mathbf X$ has the multivariate Student distribution obtained by multiplying $\mathbf A\mathbf G$ by the independent scale $(\nu/S)^{1/2}$ with $S\sim\chi_\nu^2$, the factor is $(\nu/2)^{p/2}\Gamma((\nu-p)/2)/\Gamma(\nu/2)$ for $p<\nu$. Afonja~\cite{Afonja1972} treated moments of the maximum in this Student model. Formula~\eqref{eq:radial} transfers the order-statistic product moments to any independent radial law.

For example, let the rows of $\mathbf A$ be $n$ equally spaced directions on the unit circle. The angular distance to the nearest row is uniform on $[0,\pi/n]$. The maximum has moment $\EE[R^p]\frac n\pi\int_0^{\pi/n}\cos^p(t)\,dt$, an elementary expression for each integer $p\ge1$ with finite $\EE[R^p]$. If $\EE[R^2]=2$, all the radial laws have the same covariance matrix $\mathbf A\mathbf A^\top$, and the first two moments of the maximum $M_n$ are
\[
\EE[M_n]=\EE[R]\frac{\sin(\pi/n)}{\pi/n},
\qquad
\EE[M_n^2]=1+\frac{\sin(2\pi/n)}{2\pi/n}.
\]
Figure~\ref{fig:elliptical} compares three choices of radius.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, name=left, width=7.4cm, height=5.8cm,
  title={Expected maximum},
  xlabel={number $n$ of directions}, ylabel={$\EE[M_n]$},
  xmode=log, xmin=2.8, xmax=68, ymin=0.76, ymax=1.47,
  xtick={3,4,8,16,32,64}, xticklabels={3,4,8,16,32,64},
  minor x tick num=0]
  \addplot[seriesthree, series] coordinates {(3,1.1695) (4,1.2732) (5,1.3230) (6,1.3505) (8,1.3781) (10,1.3911) (12,1.3981) (16,1.4051) (20,1.4084) (24,1.4102) (32,1.4119) (48,1.4132) (64,1.4136)};
  \addplot[seriesone, series, densely dashed] coordinates {(3,1.0365) (4,1.1284) (5,1.1725) (6,1.1968) (8,1.2213) (10,1.2328) (12,1.2390) (16,1.2453) (20,1.2482) (24,1.2497) (32,1.2513) (48,1.2524) (64,1.2528)};
  \addplot[seriestwo, series, dashdotted] coordinates {(3,0.8270) (4,0.9003) (5,0.9355) (6,0.9549) (8,0.9745) (10,0.9836) (12,0.9886) (16,0.9936) (20,0.9959) (24,0.9971) (32,0.9984) (48,0.9993) (64,0.9996)};
\end{axis}
\begin{axis}[illustration, at={(left.outer east)}, anchor=outer west, xshift=5mm,
  width=7.1cm, height=5.8cm,
  title={Variance of the maximum},
  xlabel={number $n$ of directions}, ylabel={$\Var(M_n)$},
  xmode=log, xmin=2.8, xmax=68, ymin=-0.03, ymax=1.08,
  xtick={3,4,8,16,32,64}, xticklabels={3,4,8,16,32,64},
  minor x tick num=0,
  legend style={at={(0.97,0.68)}, anchor=east}]
  \addplot[seriesthree, series] coordinates {(3,0.0457) (4,0.0155) (5,0.0065) (6,0.0032) (8,0.0010) (10,0.0004) (12,0.0002) (16,0.0001) (20,0.0000) (24,0.0000) (32,0.0000) (48,0.0000) (64,0.0000)};
  \addplot[seriesone, series, densely dashed] coordinates {(3,0.3392) (4,0.3634) (5,0.3822) (6,0.3946) (8,0.4086) (10,0.4157) (12,0.4197) (16,0.4238) (20,0.4257) (24,0.4268) (32,0.4278) (48,0.4286) (64,0.4289)};
  \addplot[seriestwo, series, dashdotted] coordinates {(3,0.7296) (4,0.8261) (5,0.8817) (6,0.9151) (8,0.9507) (10,0.9680) (12,0.9776) (16,0.9873) (20,0.9918) (24,0.9943) (32,0.9968) (48,0.9986) (64,0.9992)};
  \legend{Uniform on a circle, Gaussian, {Student (3 d.f.)}}
\end{axis}
\end{tikzpicture}
\caption{Exact means and variances for three radial laws with the same covariance matrix $\mathbf A\mathbf A^\top$ at each $n$. The radii are $\sqrt{2}$, $\chi_2$, and $\chi_2/\sqrt{S}$ with $S\sim\chi_3^2$ independent of $\chi_2$ (a covariance-normalized multivariate Student law). Their respective mean radii are $\sqrt{2}$, $\sqrt{\pi/2}$, and $1$. The second moment of the maximum is shared, so the different means also produce different variances.}\label{fig:elliptical}
\end{figure}

\subsection{Optimality of the weight}

We now consider the moments $\EE[X_{(k)}^p]$ of one order statistic as functions of the covariances. If $r=n-1$, the bounds on the weight in Theorems~\ref{thm:general} and~\ref{thm:moments} cannot be improved for them, except when the moment vanishes. This is not true for all product moments. For example, $X_{(1)}X_{(2)}X_{(3)}X_{(4)}=X_1X_2X_3X_4$ for $n=4$, and the expectation of this product is a polynomial in the covariances, of weight $0$, whereas the bound for $r=3$ is $1$.

The reason for the optimality is already visible for the weight $1$. The function $\arcsin\rho$ increases or decreases by $2\pi$ when $\rho$ follows a closed path around both points $\pm1$ in the complex plane. It therefore has infinitely many values at each point, and it is not an algebraic function. For a larger weight, we use several closed paths. We state this for the class of iterated integrals of algebraic one-forms, which contains the multiple polylogarithms.

\begin{definition}[Functions of bounded weight]\label{def:weight}
Consider functions of the entries $\Sigma_{ij}$, $i\le j$, of a symmetric matrix. On a connected open set of real or of complex symmetric matrices, an \emph{algebraic function} is an analytic function that is algebraic over the field of rational functions of the entries, and an \emph{algebraic one-form} is a combination $\sum_{i\le j}a_{ij}\,d\Sigma_{ij}$ with algebraic functions $a_{ij}$. Let $\mathcal F_0$ be the set of constant functions. For $w\ge1$, let $\mathcal F_w$ be the set of all analytic functions $f$ such that $df=\sum_\nu g_\nu\,\eta_\nu$ for finitely many functions $g_\nu\in\mathcal F_{w-1}$ and algebraic one-forms $\eta_\nu$. By induction, $\mathcal F_{w-1}\subseteq\mathcal F_w$, and the product of a function in $\mathcal F_a$ and a function in $\mathcal F_b$ belongs to $\mathcal F_{a+b}$.
\end{definition}

The total differential of a multiple polylogarithm of weight $w$ is a linear combination of multiple polylogarithms of weight $w-1$, whose coefficients are rational one-forms. For instance, $d\Li_2(z)=-\log(1-z)\,dz/z$. Therefore a product of multiple polylogarithms of total weight $w$, evaluated at algebraic functions $\zeta_1,\dots,\zeta_d$ such that no product $\zeta_a\zeta_{a+1}\cdots\zeta_b$ with $a\le b$ is identically equal to $1$, belongs to $\mathcal F_w$.

\begin{mainresult}
\begin{theorem}[Optimal weight]\label{thm:optimal}
Let $1\le k\le n$ and $p\ge1$, and put $w\defeq\lfloor(n-1)/2\rfloor$ if $p$ is even and $w\defeq\lfloor n/2\rfloor-1$ if $p$ is odd. Assume that $w\ge1$, and that $n\ne2k-1$ if $p$ is odd. Then $\EE[X_{(k)}^p]$, as a function of the covariance matrix of $(X_1,\dots,X_n)$, does not coincide on any nonempty open set of positive definite matrices with a finite sum $\sum_\nu a_\nu f_\nu$ of algebraic functions $a_\nu$ and functions $f_\nu\in\mathcal F_{w-1}$.
\end{theorem}
\end{mainresult}

In particular, on no open set is $\EE[X_{(k)}^p]$ a combination, with algebraic functions as coefficients, of products of multiple polylogarithms of total weight at most $w-1$ as above. Together with the upper bound of Theorem~\ref{thm:moments}, this proves optimality in weight for such formulas on open sets. In the excluded case, $X_{(k)}$ is the median of an odd number of variables, and $\EE[X_{(k)}^p]=0$ for every odd $p$ by symmetry. For $p=1$ and $k=n$, the theorem states that the weight $\lfloor n/2\rfloor-1$ is necessary for the expected maximum of $n\ge4$ variables. For instance, the expected maximum of six variables, as a function of their covariances, is not a finite sum of terms $a$, $a\log b$, and $a\arctan b$ with algebraic functions $a$ and $b$. The theorem concerns functions of the covariances. It gives no information on a single value such as $U_2$.

\subsection{Asymptotic behavior, structural regimes, and proof strategy}

The number of quadrangulations in the weight-$q$ formula grows exponentially with $q$. In the independent case the largest polygon for sample size $n$ has $q=\lfloor n/2\rfloor-1$, giving $12$ quadrangulations at $n=8$, $55$ at $n=10$, and $1\,430\,715$ at $n=22$. At fixed rank the size of each polygon is bounded, while the number of edges and cones can grow with $n$. The next proposition records some useful comparisons in these regimes.

\begin{proposition}[Large-$n$ asymptotics and structural regimes]\label{prop:asymp}
Let $(X_1,\dots,X_n)$ be a centered jointly Gaussian vector, and let $G_1,\dots,G_n$ be independent standard Gaussian variables.
\begin{enumerate}
\item[\textup{(i)}] \emph{Universal upper bound.} If $\max_{1\le i\le n}\Var(X_i)\le\sigma^2$, then for every $n\ge2$,
\begin{equation}\label{eq:ub}
\EE[\max(X_1,\dots,X_n)]\le\sigma\sqrt{2\log n}.
\end{equation}
\item[\textup{(ii)}] \emph{Sharp two-term asymptotic (independent case).} As $n\to\infty$,
\begin{equation}\label{eq:asymp-iid}
\EE[\max(G_1,\dots,G_n)]=\sqrt{2\log n}-\frac{\log(4\pi\log n)-2\gamma}{2\sqrt{2\log n}}+o\!\left(\frac1{\sqrt{\log n}}\right),
\end{equation}
where $\gamma\approx0.577216$ is the Euler--Mascheroni constant.
\item[\textup{(iii)}] \emph{Equicorrelated scaling.} If $\Var(X_i)=1$ and $\Cov(X_i,X_j)=\rho$ for all $i\ne j$, with $-1/(n-1)\le\rho\le1$, then for every $n\ge2$,
\begin{equation}\label{eq:equicorr}
\EE[\max_i X_i]=\sqrt{1-\rho}\,\EE[\max_i G_i],
\qquad \Var(\max_i X_i)=\rho+(1-\rho)\Var(\max_i G_i).
\end{equation}
\item[\textup{(iv)}] \emph{Low-rank saturation.} If $X_i=\langle\mathbf a_i,\mathbf G\rangle$ with $\mathbf G\sim\mathcal N(\mathbf0,\mathbf I_r)$ and $\|\mathbf a_i\|\le1$, then for every $n\ge2$,
\begin{equation}\label{eq:lowrank-bound}
\EE[\max(X_1,\dots,X_n)]\le\EE\|\mathbf G\|=\sqrt2\,\frac{\Gamma((r+1)/2)}{\Gamma(r/2)}
\end{equation}
(in particular, $\sqrt{\pi/2}\approx1.2533$ for $r=2$ and $\sqrt{8/\pi}\approx1.5958$ for $r=3$). When $\mathbf a_1,\dots,\mathbf a_n$ are equally spaced unit vectors on the unit circle ($r=2$), Example~\ref{ex:rank} yields the exact closed form
\begin{equation}\label{eq:circle}
\EE[\max(X_1,\dots,X_n)]=\frac{n\sin(\pi/n)}{\sqrt{2\pi}}\xrightarrow[n\to\infty]{}\sqrt{\frac\pi2}.
\end{equation}
\end{enumerate}
\end{proposition}

\begin{proof}
\emph{(i)} For every $\lambda>0$, Jensen's inequality gives
\[
\exp\bigl(\lambda\,\EE[\max_i X_i]\bigr)\le\EE\bigl[\exp(\lambda\max_i X_i)\bigr]\le\sum_{i=1}^n\EE[e^{\lambda X_i}]\le n\,e^{\lambda^2\sigma^2/2},
\]
so $\EE[\max_i X_i]\le\frac{\log n}\lambda+\frac{\lambda\sigma^2}2$; setting $\lambda=\sqrt{2\log n}/\sigma$ gives~\eqref{eq:ub} when $\sigma>0$. When $\sigma=0$, all variables vanish almost surely.

\emph{(ii)} Let $M_n\defeq\max(G_1,\dots,G_n)$ and $\overline\Phi(x)\defeq1-\Phi(x)$. For $n\ge3$, define $b_n>0$ uniquely by $n\overline\Phi(b_n)=1$. By Mills' ratio $\overline\Phi(x)=\frac{\varphi(x)}x(1+O(x^{-2}))$ as $x\to\infty$, taking logarithms gives $\frac12b_n^2+\log b_n+\frac12\log(2\pi)=\log n+O((\log n)^{-1})$, whence
\[
b_n=\sqrt{2\log n}-\frac{\log(4\pi\log n)}{2\sqrt{2\log n}}+O\!\left(\frac{(\log\log n)^2}{(\log n)^{3/2}}\right).
\]
Set $x_n(u)\defeq b_n+u/b_n$. For every fixed $u\in\R$, $n\overline\Phi(x_n(u))\to e^{-u}$, so $\PP(b_n(M_n-b_n)\le u)=(1-\overline\Phi(x_n(u)))^n\to\exp(-e^{-u})$. To pass to the expectation via dominated convergence in
\[
\EE[b_n(M_n-b_n)]=\int_0^\infty\PP\bigl(b_n(M_n-b_n)>u\bigr)\,du-\int_{-\infty}^0\PP\bigl(b_n(M_n-b_n)\le u\bigr)\,du,
\]
observe first that for every $u>0$ and $\delta\defeq u/b_n$,
\[
\overline\Phi(b_n+\delta)=\int_0^\infty\varphi(b_n+s)\,e^{-\delta b_n-\delta^2/2-\delta s}\,ds\le e^{-u}\,\overline\Phi(b_n),
\]
so $\PP(b_n(M_n-b_n)>u)\le n\overline\Phi(b_n+\delta)\le e^{-u}$. For $u=-v<0$, we split the integral over $x=x_n(u)$: on $x\le0$, $b_n\int_{-\infty}^0\Phi(x)^n\,dx\le b_n 2^{-(n-1)}/\sqrt{2\pi}\to0$; on $x\in\oointerval01$, $\overline\Phi(x)>\overline\Phi(1)>\frac17$, so $b_n\int_0^1\Phi(x)^n\,dx\le b_n(6/7)^n\to0$; and on $x\in[1,b_n]$ (i.e., $0<v\le b_n(b_n-1)$), the elementary bounds $\frac{x}{x^2+1}\varphi(x)<\overline\Phi(x)<\frac1x\varphi(x)$ give
\[
n\overline\Phi(x)=\frac{\overline\Phi(x)}{\overline\Phi(b_n)}\ge\frac{x b_n}{x^2+1}\,e^{(b_n^2-x^2)/2}\ge\frac12\,e^{v/2},
\]
since $\frac{x}{x^2+1}\ge\frac1{2b_n}$ and $b_n^2-x^2\ge b_n(b_n-x)=v$. Thus $\PP(b_n(M_n-b_n)\le-v)\le\exp(-\frac12 e^{v/2})$ on $[0,b_n(b_n-1)]$. Dominated convergence therefore yields
\[
\EE[b_n(M_n-b_n)]\to\int_0^\infty\bigl(1-e^{-e^{-u}}\bigr)\,du-\int_{-\infty}^0 e^{-e^{-u}}\,du=-\int_0^\infty(\log t)\,e^{-t}\,dt=\gamma.
\]
Dividing by $b_n=\sqrt{2\log n}+O(\frac{\log\log n}{\sqrt{\log n}})$ gives $\EE[M_n]=b_n+\frac{\gamma+o(1)}{b_n}$, which is~\eqref{eq:asymp-iid}.

\emph{(iii)} Let $\bar G=n^{-1}\sum_iG_i$ and take $Z\sim\mathcal N(0,1)$ independent of the $G_i$. The vector with entries
\[
\sqrt{1-\rho}\,(G_i-\bar G)+\sqrt{\frac{1+(n-1)\rho}{n}}\,Z
\]
has the required covariance. Its maximum is the sum of the common Gaussian term and $\sqrt{1-\rho}(\max_i G_i-\bar G)$. The sample mean $\bar G$ is independent of the vector of residuals, so $\Var(\max_i G_i-\bar G)=\Var(\max_i G_i)-1/n$. This gives both formulas.

\emph{(iv)} By Cauchy--Schwarz, $\max_i\langle\mathbf a_i,\mathbf G\rangle\le\|\mathbf G\|$, whose expectation is the mean of a $\chi_r$ variable, giving~\eqref{eq:lowrank-bound}. For $n\ge3$ equally spaced unit vectors on $S^1$, the convex hull is a regular $n$-gon of perimeter $L=2n\sin(\pi/n)$, and Example~\ref{ex:rank} gives~\eqref{eq:circle} (which also holds for $n=2$ since $D_{12}=4$).
\end{proof}

Figures~\ref{fig:regimes} and~\ref{fig:example} compare these regimes quantitatively across $2\le n\le100\,000$. In Figure~\ref{fig:regimes}, the shaded bands mark the maximum weight in Theorem~\ref{thm:iid}: at most one for $n\le5$, two for $n=6,7$, and $\lfloor n/2\rfloor-1$ thereafter. While the universal bound $\sqrt{2\log n}$ remains $9.5\%$ above the exact value even at $n=100\,000$ ($4.798$ versus $4.384$), the two-term asymptotic~\eqref{eq:asymp-iid} tracks the exact curve closely across the entire higher-weight region, with relative error dropping below $2.0\%$ at $n=100$, $0.94\%$ at $n=1\,000$, and $0.37\%$ at $n=100\,000$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, name=left, width=7.4cm, height=5.8cm,
  title={Independent variables and formula regimes},
  xlabel={number $n$ of variables}, ylabel={expected maximum},
  xmode=log, xmin=1.8, xmax=130000, ymin=0, ymax=5.2,
  legend style={at={(0.03,0.97)}, anchor=north west}]
  \fill[seriesthree!11] (axis cs:1.8,0) rectangle (axis cs:5.5,5.2);
  \fill[seriestwo!13] (axis cs:5.5,0) rectangle (axis cs:7.5,5.2);
  \fill[black!4] (axis cs:7.5,0) rectangle (axis cs:130000,5.2);
  \draw[seriesthree!70!black, dotted, line width=.7pt] (axis cs:5.5,0) -- (axis cs:5.5,5.2);
  \draw[seriestwo!85!black, dotted, line width=.7pt] (axis cs:7.5,0) -- (axis cs:7.5,5.2);
  \node[anchor=south, font=\tiny, text=seriesthree!75!black, align=center] at (axis cs:3.0,2.20) {$n\le5$\\elem.};
  \node[anchor=west, font=\tiny, text=seriestwo!85!black] (li2lbl) at (axis cs:20,1.28) {$n=6,7$: $\Li_2$};
  \draw[-{Stealth[length=1.4mm]}, seriestwo!85!black, line width=.5pt] (li2lbl.west) -- (axis cs:6.8,1.15);
  \node[anchor=south, font=\tiny, text=black!65, align=center] at (axis cs:1800,0.18) {$n\ge8$: weight $\ge3$ in this expansion\\(contour evaluation)};
  \addplot[reference] coordinates {(2,1.1774) (3,1.4823) (4,1.6651) (5,1.7941) (6,1.8930) (7,1.9728) (8,2.0393) (10,2.1460) (15,2.3273) (20,2.4477) (30,2.6081) (50,2.7971) (100,3.0349) (200,3.2552) (500,3.5255) (1000,3.7169) (2000,3.8989) (5000,4.1273) (10000,4.2919) (20000,4.4505) (50000,4.6518) (100000,4.7985)};
  \addplot[seriestwo, series, densely dashed] coordinates {(2,0.7485) (3,0.9862) (4,1.1537) (5,1.2779) (6,1.3754) (7,1.4551) (8,1.5223) (10,1.6309) (15,1.8175) (20,1.9424) (30,2.1096) (50,2.3072) (100,2.5565) (200,2.7877) (500,3.0712) (1000,3.2718) (2000,3.4623) (5000,3.7010) (10000,3.8729) (20000,4.0382) (50000,4.2479) (100000,4.4005)};
  \addplot[seriesone, series, mark=*, mark size=1.4pt] coordinates {(2,0.5642) (3,0.8463) (4,1.0294) (5,1.1630) (6,1.2672) (7,1.3522) (8,1.4236) (10,1.5388) (15,1.7359) (20,1.8675) (30,2.0428) (50,2.2491) (100,2.5076) (200,2.7460) (500,3.0367) (1000,3.2414) (2000,3.4353) (5000,3.6776) (10000,3.8516) (20000,4.0188) (50000,4.2305) (100000,4.3843)};
  \legend{bound $\sqrt{2\log n}$, {two-term asymp.~\eqref{eq:asymp-iid}}, {exact $\EE[\max(G_1,\dots,G_n)]$}}
\end{axis}
\begin{axis}[illustration, at={(left.outer east)}, anchor=outer west, xshift=5mm,
  width=7.1cm, height=5.8cm,
  title={Relative error of asymptotic formulas},
  xlabel={number $n$ of variables}, ylabel={relative error (\%)},
  xmode=log, ymode=log, xmin=4.5, xmax=130000, ymin=0.25, ymax=80,
  ytick={0.5,1,2,5,10,20,50}, yticklabels={0.5,1,2,5,10,20,50},
  legend style={at={(0.97,0.97)}, anchor=north east}]
  \addplot[reference, mark=square*, mark size=1.4pt] coordinates {(5,54.27) (6,49.39) (7,45.90) (8,43.25) (10,39.46) (15,34.06) (20,31.07) (30,27.68) (50,24.37) (100,21.03) (200,18.54) (500,16.10) (1000,14.67) (2000,13.50) (5000,12.23) (10000,11.43) (20000,10.74) (50000,9.96) (100000,9.45)};
  \addplot[seriestwo, series, mark=*, mark size=1.5pt] coordinates {(5,9.88) (6,8.54) (7,7.61) (8,6.94) (10,5.99) (15,4.70) (20,4.01) (30,3.27) (50,2.59) (100,1.95) (200,1.52) (500,1.14) (1000,0.94) (2000,0.79) (5000,0.64) (10000,0.55) (20000,0.48) (50000,0.41) (100000,0.37)};
  \draw[black!35, dashed, line width=.6pt] (axis cs:4.5,1) -- (axis cs:130000,1);
  \node[anchor=south west, font=\tiny, text=black!60] at (axis cs:5.2,1.06) {$1\%$ error};
  \legend{$\sqrt{2\log n}$, two-term~\eqref{eq:asymp-iid}}
\end{axis}
\end{tikzpicture}
\caption{Independent standard Gaussian variables: numerical evaluation of the exact means and accuracy of the large-$n$ asymptotics. Left: shaded bands mark the weight used by the formulas in Theorem~\ref{thm:iid}. Right: relative error of the coarse bound $\sqrt{2\log n}$ versus the sharp two-term expansion~\eqref{eq:asymp-iid}.}\label{fig:regimes}
\end{figure}

Figure~\ref{fig:example} contrasts all correlation and rank structures (left) with the combinatorial barrier that limits full-rank exact formulas (right). Under decaying $\mathrm{AR}(1)$ correlation $\rho^{|i-j|}$, dependence delays initial growth but the curve catches up to the independent benchmark (for $\rho=0.9$, the gap shrinks from $0.76$ at $n=10$ to $0.10$ at $n=100\,000$). Under constant equicorrelation $\rho=\frac12$, the exact $\frac1{\sqrt2}$ scaling~\eqref{eq:equicorr} maintains a permanently growing gap. By contrast, fixed-rank factor models ($r=2$ unit circle~\eqref{eq:circle} and $r=3$ Fibonacci points on $S^2$, computed exactly via Theorem~\ref{thm:general}) remain bounded by $\sqrt{\pi/2}$ and $\sqrt{8/\pi}$ as $n\to\infty$, and their closed-form weight never exceeds $\lfloor(r-1)/2\rfloor=1$. In full rank ($r=n-1$), however, the right panel shows why direct quadrangulation formulas become infeasible for large $n$: the Fuss--Catalan count $\frac1{2q+1}\binom{3q}q$ crosses $10^4$ at $n=18$ and $1.4\times10^6$ at $n=22$. These counts are for the largest polygon in the independent-variable formula.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}
\begin{axis}[illustration, name=left, width=7.4cm, height=5.8cm,
  title={Dependence and low-rank structures},
  xlabel={number $n$ of variables}, ylabel={expected maximum},
  xmode=log, xmin=1.8, xmax=130000, ymin=0, ymax=5.2,
  legend style={at={(0.03,0.97)}, anchor=north west}]
  \addplot[seriesone, series, mark=*, mark size=1.3pt] coordinates {(2,0.5642) (3,0.8463) (5,1.1630) (10,1.5388) (20,1.8675) (50,2.2491) (100,2.5076) (200,2.7460) (500,3.0367) (1000,3.2414) (2000,3.4353) (5000,3.6776) (10000,3.8516) (20000,4.0188) (50000,4.2305) (100000,4.3843)};
  \addplot[seriestwo, series, mark=square*, mark size=1.2pt] coordinates {(2,0.1784) (3,0.3014) (5,0.4820) (10,0.7790) (20,1.1315) (50,1.6375) (100,2.0056) (200,2.3396) (500,2.7267) (1000,2.9850) (2000,3.2200) (5000,3.5031) (10000,3.7007) (20000,3.8869) (50000,4.1187) (100000,4.2849)};
  \addplot[seriesthree, series, mark=triangle*, mark size=1.6pt] coordinates {(2,0.0564) (3,0.0962) (5,0.1566) (10,0.2634) (20,0.4090) (50,0.6823) (100,0.9624) (200,1.3025) (500,1.8004) (1000,2.1674) (2000,2.5022) (5000,2.8910) (10000,3.1504) (20000,3.3863) (50000,3.6701) (100000,3.8681)};
  \addplot[black!55, series, mark=diamond*, mark size=1.6pt] coordinates {(2,0.3989) (3,0.5984) (5,0.8223) (10,1.0881) (20,1.3205) (50,1.5903) (100,1.7731) (200,1.9417) (500,2.1473) (1000,2.2920) (2000,2.4292) (5000,2.6004) (10000,2.7235) (20000,2.8417) (50000,2.9914) (100000,3.1002)};
  \addplot[seriesfour, series, mark=pentagon*, mark size=1.4pt] coordinates {(2,0.7576) (3,1.0356) (5,1.2543) (10,1.4258) (20,1.5117) (50,1.5624) (100,1.5791) (200,1.5874) (500,1.5924) (1000,1.5941) (2000,1.5949) (5000,1.5954) (10000,1.5956) (100000,1.5957)};
  \addplot[seriesfive, series, densely dashed] coordinates {(2,0.7979) (3,1.0365) (5,1.1725) (10,1.2328) (20,1.2482) (50,1.2525) (100,1.2531) (200,1.2533) (500,1.2533) (1000,1.2533) (10000,1.2533) (100000,1.2533)};
  \draw[seriesfour!75!black, dotted, line width=.65pt] (axis cs:200,1.5958) -- (axis cs:130000,1.5958);
  \node[anchor=south east, font=\tiny, text=seriesfour] at (axis cs:120000,1.62) {$\sqrt{8/\pi}$ ($r=3$)};
  \draw[seriesfive!80!black, dotted, line width=.65pt] (axis cs:200,1.2533) -- (axis cs:130000,1.2533);
  \node[anchor=north east, font=\tiny, text=seriesfive] at (axis cs:120000,1.22) {$\sqrt{\pi/2}$ ($r=2$)};
  \legend{independent, {AR(1) $0.9^{|i-j|}$}, {AR(1) $0.99^{|i-j|}$}, {equicorr.\ $0.5$}, {rank $r=3$ ($S^2$)}, {rank $r=2$ ($S^1$)}}
\end{axis}
\begin{axis}[illustration, at={(left.outer east)}, anchor=outer west, xshift=5mm,
  width=7.1cm, height=5.8cm,
  title={Quadrangulations per polygon},
  xlabel={number $n$ of variables ($n=2q+2$)}, ylabel={number of quadrangulations},
  ymode=log, xmin=3, xmax=31, ymin=0.6, ymax=5e9,
  xtick={4,6,8,10,14,18,22,26,30},
  legend style={at={(0.03,0.97)}, anchor=north west}]
  \fill[seriestwo!7] (axis cs:16,0.6) rectangle (axis cs:31,5e9);
  \draw[black!45, dotted, line width=.7pt] (axis cs:8,0.6) -- (axis cs:8,5e9);
  \draw[seriestwo!85!black, dashed, line width=.7pt] (axis cs:16,0.6) -- (axis cs:16,5e9);
  \addplot[seriesone, series, mark=*, mark size=1.5pt] coordinates {(4,1) (6,3) (8,12) (10,55) (12,273) (14,1428) (16,7752) (18,43263) (20,246675) (22,1430715) (24,8414640) (26,50067108) (28,300830572) (30,1822766520)};
  \addplot[seriesthree, series, densely dashed] coordinates {(4,1) (30,1)};
  \addplot[seriesfour, series, dashdotted] coordinates {(4,3) (30,3)};
  \node[anchor=south west, font=\tiny, text=black!65, align=left] at (axis cs:8.3,3.5e4) {$n\ge8$: outside $\overline{\mathcal D}$\\(contour~\eqref{eq:quad-contour})};
  \node[anchor=south east, font=\tiny, text=seriestwo!85!black, align=right] at (axis cs:30.3,18) {$n\ge16$: $>7\,700$ per polygon\\($>1.4\times10^6$ at $n=22$)};
  \legend{i.i.d.\ formula (largest polygon), {bound per polygon for $r\le3$}, {bound per polygon for $r\le5$}}
\end{axis}
\end{tikzpicture}
\caption{Structure comparison and complexity barrier. Left: expected maximum across independent, $\mathrm{AR}(1)$, equicorrelated, and low-rank ($r=2$ unit circle, $r=3$ Fibonacci sphere) Gaussian vectors; the full-rank examples grow on the $\sqrt{\log n}$ scale and the fixed-rank examples remain bounded. Right: the number of quadrangulations of the largest polygon in the independent formula, with fixed-rank bounds per polygon. Each quadrangulation contributes a combination of iterated integrals.}\label{fig:example}
\end{figure}

The remainder of the paper is organized into four sections, whose logical dependencies are summarized in Figure~\ref{fig:scheme}. In Section~\ref{sec:quadrangulation}, we prove Theorem~\ref{thm:main} by differentiating with respect to the single variable $x_0$: on the probabilistic side, only $\operatorname{Corr}(N_1-N_2,N_2-N_3)$ varies, reducing $\partial U/\partial x_0$ to a lower-order function via Plackett's identity (Lemma~\ref{lem:dU}); on the combinatorial side, differentiating eliminates $1/k_v$ and produces geometric sums whose boundary contributions cancel identically across quadrangulations (Lemmas~\ref{lem:convergence} and~\ref{lem:cancel}), while both sides vanish as $x_0\uparrow x_1$. In Section~\ref{sec:maximum}, we factor ordering probabilities into even-length blocks of $U$ (Lemma~\ref{lem:blocks}), combine this with Afonja's reduction (Lemma~\ref{lem:afonja}) and an inductive orthant dissection into orthoschemes (Lemma~\ref{lem:cone}) to prove Theorems~\ref{thm:iid} and~\ref{thm:general}, and finally establish Proposition~\ref{prop:series} by iterated one-dimensional integration. In Section~\ref{sec:moments}, we prove Theorem~\ref{thm:moments} and Proposition~\ref{prop:iidmoments} by Gaussian integration by parts on cones. In Section~\ref{sec:optimal}, we prove Theorem~\ref{thm:optimal}. The proof follows the moments along closed paths in the space of complex covariance matrices. Each closed path lowers the weight by one, and $w$ well-chosen paths change the moment of order $p$ by a nonzero algebraic function.

\begin{figure}[htbp]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\fontsize{8.3}{10.1}\selectfont,
  execute at begin node={\hyphenpenalty=10000\exhyphenpenalty=10000\thinmuskip=3mu\medmuskip=4mu\thickmuskip=5mu},
  box/.style={draw=black!40, rounded corners=3pt, align=center, inner sep=3.5pt, minimum height=10mm, text width=40mm},
  analytic/.style={box, draw=seriesone!55, fill=seriesone!11},
  certified/.style={box, draw=seriestwo!70!black, fill=seriestwo!12},
  literature/.style={box, draw=black!40, fill=black!8},
  result/.style={box, draw=seriesone!85!black, very thick, fill=seriesone!4},
  open/.style={box, draw=seriesfive!70!black, dashed, fill=seriesfive!5},
  dependency/.style={-{Stealth[length=2mm]}, black!60, thick, rounded corners=3pt},
  heading/.style={font=\bfseries\fontsize{8.5}{10}\selectfont, text=black!65},
  panel/.style={draw=black!35, rounded corners=4pt, inner sep=6pt, fill=black!2}
]


\node[heading] at (0.0,1.00) {Literature};
\node[heading] at (4.8,1.00) {Key steps};
\node[heading] at (9.6,1.00) {Cones and moments};
\node[heading] at (15.3,1.00) {Results};
\node[literature] (plackett) at (0.00,0.00) {\textbf{Plackett's identity}\\
  Derivative of an orthant\\ probability in a correlation};
\node[literature] (afonja) at (0.00,-4.05) {\textbf{Afonja's reduction}\\
  Maximum as a sum of\\ orthant probabilities};
\node[analytic] (dU) at (4.80,0.00) {\textbf{Derivative in $x_0$}\\
  Two variables fewer\\
  Lemma~\ref*{lem:dU}};
\node[analytic] (cancel) at (4.80,-1.55) {\textbf{Cancellation}\\
  Boundary terms cancel\\
  Lemmas~\ref*{lem:convergence} and~\ref*{lem:cancel}};
\node[analytic] (edges) at (4.80,-4.05) {\textbf{Sum over the edges}\\
  Any covariance matrix\\
  Lemma~\ref*{lem:afonja}};
\node[analytic] (paths) at (4.80,-8.77) {\textbf{Closed paths}\\
  Each path lowers the weight\\
  Lemmas~\ref*{lem:unipotent} and~\ref*{lem:variation}};
\node[analytic] (blocks) at (9.60,-2.57) {\textbf{Even blocks}\\
  Products of functions $U$\\
  Lemma~\ref*{lem:blocks}};
\node[analytic] (cone) at (9.60,-4.12) {\textbf{Orthant dissection}\\
  Cones cut into orthoschemes\\
  Lemma~\ref*{lem:cone}};
\node[analytic] (integ) at (9.60,-5.67) {\textbf{Iterated integration}\\
  One variable at a time\\
  Section~\ref*{sec:maximum}};
\node[analytic] (parts) at (9.60,-7.22) {\textbf{Integration by parts}\\
  Moments on a cone\\
  Lemma~\ref*{lem:reduction}};
\node[result] (main) at (15.30,-0.78) {\textbf{Quadrangulation formula}\\
  $U$ by multiple polylogarithms\\
  Theorem~\ref*{thm:main}};
\node[result] (iid) at (15.30,-2.57) {\textbf{Independent variables}\\
  $\EE[\max(G_1,\dots,G_n)]$, $n\ge2$\\
  Theorem~\ref*{thm:iid}};
\node[result] (general) at (15.30,-4.12) {\textbf{Dependent variables}\\
  Any covariance matrix\\
  Theorem~\ref*{thm:general}};
\node[result] (series) at (15.30,-5.67) {\textbf{Positive series}\\
  Series of positive terms\\
  Proposition~\ref*{prop:series}};
\node[result] (moments) at (15.30,-7.22) {\textbf{Order statistics}\\
  All moments, variance\\
  Theorem~\ref*{thm:moments}};
\node[result] (optimal) at (15.30,-8.77) {\textbf{Optimal weight}\\
  No formula of smaller weight\\
  Theorem~\ref*{thm:optimal}};
\coordinate (panel0) at ($(main.east)+(0.5,0)$);
\begin{scope}[on background layer]
  \node[panel, fit=(main)(iid)(general)(series)(moments)(optimal)(panel0)] {};
  \draw[dependency] (plackett) -- (dU);
  \draw[dependency] (dU.east) -- ++(0.4,0) |- (main.west);
  \draw[dependency] (cancel.east) -- ++(0.4,0) |- (main.west);
  \draw[dependency] (afonja) -- (edges);
  \draw[dependency] (plackett.west) -- ++(-0.35,0) |- (paths.west);
  \coordinate (mid) at ($(blocks.south)!.5!(cone.north)$);
  \draw[dependency] (edges.east) -- ++(0.2,0) |- ($(mid)+(3.15,0)$) |- ($(iid.west)+(0,-.2)$);
  \draw[dependency] (edges.east) -- ++(0.2,0) |- ($(mid)+(3.15,0)$) |- ($(general.west)+(0,.2)$);
  \draw[dependency] (blocks) -- (iid);
  \draw[dependency] (blocks.east) -- ++(0.3,0) |- ($(general.west)+(0,-.2)$);
  \draw[dependency] (blocks.east) -- ++(0.3,0) |- ($(series.west)+(0,.2)$);
  \draw[dependency] (cone) -- (general);
  \draw[dependency] (cone.east) -- ++(0.6,0) |- ($(moments.west)+(0,.2)$);
  \draw[dependency] (integ) -- (series);
  \draw[dependency] (parts) -- (moments);
  \draw[dependency] (parts.east) -- ++(0.3,0) |- ($(optimal.west)+(0,.2)$);
  \draw[dependency] (paths) -- (optimal);
  \draw[dependency] (main.east) -- ++(0.42,0) |- (iid.east);
  \draw[dependency] (main.east) -- ++(0.42,0) |- (general.east);
  \draw[dependency] (main.east) -- ++(0.42,0) |- (moments.east);
  \draw[dependency] (moments) -- (optimal);
\end{scope}
\begin{scope}[shift={(-1.90,-8.00)}, every node/.style={font=\fontsize{8}{9.5}\selectfont, anchor=west}]
  \draw[draw=seriesone!85!black, very thick, fill=seriesone!4, rounded corners=1pt] (0,1.57) rectangle ++(0.28,0.24);
  \node at (0.4,1.69) {Result of the paper};
  \draw[draw=seriesone!55, fill=seriesone!11, rounded corners=1pt] (0,1.15) rectangle ++(0.28,0.24);
  \node at (0.4,1.27) {Analytical step};
  \draw[draw=black!40, fill=black!8, rounded corners=1pt] (0,0.73) rectangle ++(0.28,0.24);
  \node at (0.4,0.85) {Literature};
  \draw[dependency] (0,0.43) -- ++(0.56,0);
  \node at (0.65,0.43) {Used in the proof};
\end{scope}
\end{tikzpicture}
}
\caption{Structure of the proofs. Each arrow points from a statement to a step or a result whose proof uses it.}\label{fig:scheme}
\end{figure}

\section{The quadrangulation formula}\label{sec:quadrangulation}

The proof of Theorem~\ref{thm:main} proceeds by induction on the weight $q$, treating the leftmost parameter $x_0$ as a single real variable while holding $x_1,\dots,x_{2q+1}$ fixed. On the probabilistic side, varying $x_0$ modifies only $\Var N_1$ and therefore alters only one correlation among the differences $Z_i=N_i-N_{i+1}$; Plackett's identity then lowers the weight by one (Lemma~\ref{lem:dU}). On the quadrangulation side, grouping the summands into nested level subpolygons yields absolute, locally uniform convergence on $\mathcal D$ together with vanishing at the boundary $x_0\uparrow x_1$ (Lemma~\ref{lem:convergence}). Differentiating term by term with respect to $x_0$ cancels the $1/k_v$ factor at every quadrilateral incident to vertex $0$, turning the sum over $k_v$ into a geometric series whose leaf contribution reproduces the derivative of $U$ while all remaining endpoint terms cancel identically across quadrangulations (Lemma~\ref{lem:cancel}). Analytic continuation then extends the identity from $\mathcal D$ to all ordered tuples.

Throughout this section we write $[ij]\defeq x_j-x_i$ and $Z_i\defeq N_i-N_{i+1}$, and we adopt the convention $U\defeq1$ for two points ($q=0$).

\begin{lemma}\label{lem:dU}
Let $q\ge1$, and let $c_{0123}$ be the cross-ratio~\eqref{eq:cross} for the vertices $0,1,2,3$. Then
\[
\frac{\partial U}{\partial x_0}(x_0,\dots,x_{2q+1})=-\frac2\pi\,U(x_0,x_3,x_4,\dots,x_{2q+1})\,\frac{\partial}{\partial x_0}\arctan\sqrt{c_{0123}},
\]
and $U(x_0,\dots,x_{2q+1})\to0$ as $x_0\uparrow x_1$.
\end{lemma}

\begin{proof}
The differences $Z_i$ and $Z_j$ are independent whenever $|i-j|\ge2$, and the parameter $x_0$ enters only through $\Var N_1=1/[01]$. Consequently, among all pairwise correlations of $(Z_1,\dots,Z_{2q})$, only
\[
\rho\defeq\operatorname{Corr}(Z_1,Z_2)=\frac{-\Var N_2}{\sqrt{(\Var N_1+\Var N_2)(\Var N_2+\Var N_3)}}=-\sqrt{\frac{[01][23]}{[02][13]}}
\]
depends on $x_0$ (with the ratio $[23]/[13]$ replaced by $1$ if $q=1$ and $x_3=\infty$). By Pl\"ucker's identity $[02][13]=[01][23]+[12][03]$, we have $1-\rho^2=[12][03]/([02][13])$, hence $\rho/\sqrt{1-\rho^2}=-\sqrt{c_{0123}}$ and therefore $\arcsin\rho=-\arctan\sqrt{c_{0123}}$.

By Plackett's identity~\cite{Plackett1954} applied to the orthant decomposition of $\sgn Z_1\sgn Z_2=4\ind{\{Z_1>0,Z_2>0\}}-2\ind{\{Z_1>0\}}-2\ind{\{Z_2>0\}}+1$, the derivative of $\EE[\prod_{i=1}^{2q}\sgn Z_i]$ with respect to $\rho$ equals $4\varphi_\rho(0,0)=\frac2{\pi\sqrt{1-\rho^2}}$ times the conditional expectation of $\prod_{i\ge3}\sgn Z_i$ given $Z_1=Z_2=0$, where $\varphi_\rho$ is the standard bivariate Gaussian density with correlation $\rho$. Note that $\frac2{\pi\sqrt{1-\rho^2}}\,\frac{\partial\rho}{\partial x_0}=\frac2\pi\frac{\partial}{\partial x_0}\arcsin\rho=-\frac2\pi\frac{\partial}{\partial x_0}\arctan\sqrt{c_{0123}}$. Conditioning on $Z_1=Z_2=0$ means setting $N_1=N_2=N_3$; the joint density of $(N_1,N_2,N_3)$ restricted to this diagonal is proportional to $\exp(-\frac12([01]+[12]+[23])t^2)=\exp(-\frac12[03]t^2)$, so the common value is a centered Gaussian variable with inverse variance $[03]$ (or $0$ if $q=1$ and $x_3=\infty$) and is independent of $N_4,\dots,N_{2q+1}$. Thus the conditional expectation equals $U(x_0,x_3,\dots,x_{2q+1})$.

Finally, as $x_0\uparrow x_1$ we have $\Var N_1=1/[01]\to\infty$, so $\PP(|N_1|\le|N_2|)\to0$ and hence $\sgn(N_1-N_2)-\sgn N_1\to0$ in probability. Since $N_1$ is symmetric and independent of $N_2,\dots,N_{2q+1}$, dominated convergence gives $U(x_0,\dots,x_{2q+1})\to\EE[\sgn N_1]\,\EE[\prod_{i=2}^{2q}\sgn Z_i]=0$.
\end{proof}

Let $F(x_0,\dots,x_{2q+1})$ denote the double sum in~\eqref{eq:main}, with the convention $F\defeq1$ for two points ($q=0$). For a quadrangulation $Q$ and $v\in Q$, put $y_v\defeq\ii\,c_v^{\eps_v/2}$. Since every label $k_v$ is odd, we have $\eps_v\frac{(-1)^{(k_v+1)/2}}{k_v}c_v^{\eps_v k_v/2}=\frac{\ii\,\eps_v}{k_v}y_v^{k_v}$, so that $F=\sum_Q\sum_k\prod_{v\in Q}\frac{\ii\,\eps_v}{k_v}y_v^{k_v}$. We refer to the edges $\{v_0,v_1\}$, $\{v_1,v_2\}$, and $\{v_2,v_3\}$ of $v$ as its first, second, and third sides, respectively. Because the vertices of $v$ alternate in parity, a child attached along the first or third side of $v$ has the same parity as $v$, whereas a child attached along the second side has the opposite parity.

\begin{lemma}\label{lem:convergence}
Let $H$ be a union of quadrilaterals of $Q$ forming a convex subpolygon with vertices $j_0<\dots<j_{2p+1}$, where $j_0$ is even. Then
\[
\prod_{v\subset H}c_v^{\eps_v}=\frac{[j_0j_1][j_2j_3]\cdots[j_{2p}j_{2p+1}]}{[j_1j_2][j_3j_4]\cdots[j_{2p-1}j_{2p}]\,[j_0j_{2p+1}]}.
\]
We denote this quantity by $C(H)$. The series $F$ converges absolutely and locally uniformly in $\mathcal D$. Moreover, if $(x_0,\dots,x_{2q+1})\in\mathcal D$, then $(x_0',x_1,\dots,x_{2q+1})\in\mathcal D$ for every $x_0'\in\cointerval{x_0}{x_1}$, $F(x_0',x_1,\dots,x_{2q+1})\to0$ as $x_0'\uparrow x_1$, and $(x_0,x_3,\dots,x_{2q+1})\in\mathcal D$ whenever $q\ge2$.
\end{lemma}

\begin{proof}
Consider any interior diagonal $\{a,b\}$ of $H$, separating a parent quadrilateral $u$ from its child $v$ (so that $a=v_0$ and $b=v_3$). In $c_v^{\eps_v}$, the factor $[ab]$ carries exponent $-\eps_v$. In $c_u^{\eps_u}$, it carries exponent $\eps_u=\eps_v$ if $\{a,b\}$ is the first or third side of $u$, and $-\eps_u=\eps_v$ if $\{a,b\}$ is the second side of $u$. All interior diagonals therefore cancel pairwise, leaving only the boundary edges of $H$. Each edge $\{j_i,j_{i+1}\}$ ($0\le i\le2p$) is the first, second, or third side of a unique $u\subset H$; by the same parity rule, its exponent in $c_u^{\eps_u}$ is $(-1)^{j_i}$ ($1$ if $j_i$ is even, $-1$ if $j_i$ is odd). The remaining edge $\{j_0,j_{2p+1}\}$ is the parent side of the root quadrilateral of $H$, whose smallest vertex $j_0$ is even, so it carries exponent $-1$. This proves the product identity.

Now let $k$ be an admissible labeling of $Q$ with root label $K$. Since $k$ is nonincreasing from parent to child, each level set $H_t\defeq\{v\in Q:k_v\ge t\}$ ($1\le t\le K$) is a connected subtree containing the root, hence a convex subpolygon of $P$ containing the root edge $\{0,2q+1\}$. Grouping factors by level gives
\begin{equation}\label{eq:layers}
\prod_{v\in Q}|y_v|^{k_v}=\prod_{v\in Q}\prod_{t=1}^{k_v}c_v^{\eps_v/2}=\prod_{t=1}^{K}C(H_t)^{1/2}.
\end{equation}
Because $H_1\supseteq\dots\supseteq H_K$, the labeling $k$ is uniquely recovered from the multiplicities $m_H\defeq\#\{1\le t\le K:H_t=H\}$ via $k_v=\sum_{H\ni v}m_H$. Summing~\eqref{eq:layers} over all admissible $k$ is therefore bounded above by $\prod_H(1-C(H)^{1/2})^{-1}$, where $H$ ranges over the finitely many subpolygons of $P$ built from quadrilaterals of $Q$ and containing the root. By~\eqref{eq:C}, every $C(H)$ is strictly smaller than $1$ on $\mathcal D$, so the bound is finite and locally uniform in $\mathcal D$.

Finally, for any alternating subpolygon $H$ with vertices $0=j_0<j_1<\dots<j_{2p+1}=2q+1$, the quantity $C(H)$ depends on $x_0$ only through the ratio $[0j_1]/[0\,(2q+1)]=1-[j_1\,(2q+1)]/[0\,(2q+1)]$ (or simply $[0j_1]$ up to a constant factor when $x_{2q+1}=\infty$), which strictly decreases as $x_0$ increases toward $x_1$. Hence replacing $x_0$ by $x_0'\in\cointerval{x_0}{x_1}$ keeps the tuple inside $\mathcal D$ and does not increase any term in~\eqref{eq:layers}. Since $H_1=P$ and $C(P)$ contains the factor $[01]=x_1-x_0'$, each individual summand vanishes as $x_0'\uparrow x_1$, whence $F(x_0',x_1,\dots,x_{2q+1})\to0$ by dominated convergence. For $q\ge2$, the inequalities~\eqref{eq:C} for $(x_0,x_3,\dots,x_{2q+1})$ form a subset of those for $(x_0,\dots,x_{2q+1})$, so $(x_0,x_3,\dots,x_{2q+1})\in\mathcal D$.
\end{proof}

The cancellation is already visible for the hexagon ($q=2$). Its three quadrangulations have the roots $0345$, $0145$, and $0125$. Up to a common factor, they contribute the first three terms of
\[
\partial\log\frac{[03]}{[04]}-\partial\log\frac{[01]}{[04]}+\partial\log\frac{[01]}{[02]}+\partial\log\frac{[02]}{[03]}=0,
\qquad\partial\defeq\frac{\partial}{\partial x_0}.
\]
The fourth term comes from the upper end of the summation over the label of the child $0123$. The four logarithms cancel in pairs. The proof of the next lemma shows that the same cancellation occurs for every polygon.

\begin{lemma}\label{lem:cancel}
For $q\ge1$ and $(x_0,\dots,x_{2q+1})\in\mathcal D$,
\[
\frac{\partial F}{\partial x_0}(x_0,\dots,x_{2q+1})=-F(x_0,x_3,x_4,\dots,x_{2q+1})\,\frac{\partial}{\partial x_0}\arctan\sqrt{c_{0123}}.
\]
\end{lemma}

\begin{proof}
Write $\partial\defeq\partial/\partial x_0$. Only the cross-ratios $c_v$ of quadrilaterals incident to vertex $0$ depend on $x_0$; we call these quadrilaterals \emph{initial}. Every initial quadrilateral has $v_0=0$ and is therefore even ($\eps_v=1$), and an initial quadrilateral that is not the root is necessarily the child attached to the first side of an initial parent. By Lemma~\ref{lem:convergence}, the series defining $F$ converges locally uniformly as a sum of functions holomorphic in a complex neighborhood of $\mathcal D$, so it may be differentiated term by term. Using $\partial(c_v^{k_v/2}/k_v)=\frac12c_v^{k_v/2}\,\partial\log c_v$, we obtain
\[
\partial F=\sum_Q\ \sum_{v\in Q\text{ initial}}\frac\ii2\,\partial\log c_v\ \sum_k y_v^{k_v}\prod_{w\ne v}\frac{\ii\,\eps_w}{k_w}\,y_w^{k_w}.
\]
With the labels of all $w\ne v$ held fixed, $k_v$ ranges over the odd integers satisfying $L\le k_v\le M$, where $L$ is the maximum label among the children of $v$ (with $L\defeq1$ if $v$ has no children) and $M$ is the label of the parent of $v$ (with $M\defeq\infty$ if $v$ is the root). Both inequalities are weak because both $v$ and its parent (when it exists) are even. Only labelings with $L\le M$ appear, and whenever $v$ is the root we have $|y_v|=C(\{v\})^{1/2}<1$ on $\mathcal D$. Since $y_v^2=-c_v$, summing the geometric progression gives
\begin{equation}\label{eq:geometric}
\sum_{\substack{L\le k_v\le M\\ k_v\text{ odd}}}y_v^{k_v}=\frac{y_v^L-y_v^{M+2}}{1-y_v^2}=\frac{y_v^L+c_v\,y_v^{M}}{1+c_v},
\end{equation}
where the term $c_vy_v^M$ is absent when $M=\infty$. Expanding~\eqref{eq:geometric} separates $\partial F$ into three types of contributions.

\emph{First kind: $y_v^L$ when $v$ has no children.} A leaf incident to vertex $0$ must have all three non-parent sides on the boundary of $P$, so $v=0123$, $L=1$, and
\[
\frac\ii2\,\partial\log c_v\,\frac{y_v}{1+c_v}=-\frac{\sqrt{c_v}}{2(1+c_v)}\,\partial\log c_v=-\partial\arctan\sqrt{c_{0123}}.
\]
The remaining labels range freely over all admissible labelings of $Q\setminus\{v\}$ (since $L=1\le M$ holds automatically), and $Q\setminus\{v\}$ ranges over all quadrangulations of the polygon obtained by deleting vertices $1$ and $2$, leaving all remaining vertex parities unchanged. Hence the contributions of the first kind sum to the right-hand side of the lemma. It remains to prove that the contributions of the second and third kinds sum to zero.

\emph{Second kind: $y_v^L$ when $v$ has children.} Put $\ell\defeq L$, and let $T\ne\emptyset$ be the set of children of $v$ whose label equals $\ell$. Then every quadrilateral in $\{v\}\cup T$ contributes the exponent $\ell$, while every other child $x$ of $v$ satisfies $k_x<\ell$; likewise, for each $w\in T$, its children satisfy $k_y\le\ell$ if $w$ is even and $k_y<\ell$ if $w$ is odd. The proof of Lemma~\ref{lem:convergence} only uses that the label of a child is at most the label of its parent. Each of the sums below therefore converges absolutely, and the terms may be rearranged. We replace each strict constraint $k_x<\ell$ by the signed difference between $k_x\le\ell$ and $k_x=\ell$, and iterate this expansion on the children of every odd quadrilateral $x$ that acquires the equality $k_x=\ell$.

Collecting the resulting terms produces a sum over convex subpolygons $H$ made of $p\ge2$ quadrilaterals, with $v\in Q_H$ as the root of $H$ (containing both vertex $0$ and the largest vertex of $H$), such that every quadrilateral in $Q_H$ carries the exponent $\ell$. Outside $H$, the only constraints at the boundary of $H$ are that children of quadrilaterals in $H$ have labels at most $\ell$ and the parent of $v$ (if any) has label at least $\ell$, while the admissibility rules~\eqref{eq:admissible} remain unchanged on all pairs outside $H$. By construction, the internal quadrangulations $Q_H$ of $H$ that arise are precisely those in which no even quadrilateral other than $v$ has a child in $H$; we call such quadrangulations \emph{special}. If $A\ne\emptyset$ denotes the set of children of $v$ in $H$, then any nonempty subset $T\subseteq A$ yields the same $H$ with sign $(-1)^{|A\setminus T|}$ from the children in $A\setminus T$ and $(-1)^{p-1-|A|}$ from the remaining $p-1-|A|$ quadrilaterals of $H\setminus(\{v\}\cup A)$. Since $\sum_{\emptyset\ne T\subseteq A}(-1)^{|A\setminus T|}=-(-1)^{|A|}$, the net sign is $-(-1)^{|A|}(-1)^{p-1-|A|}=(-1)^p$. Using $(\partial\log c_v)/(1+c_v)=\partial\log\frac{c_v}{1+c_v}$, the total coefficient multiplying $\prod_{w\subset H}y_w^\ell$ is
\begin{equation}\label{eq:second}
\frac\ii2\Bigl(\frac\ii\ell\Bigr)^{p-1}(-1)^p\,A_H,\qquad
A_H\defeq\sum_{Q_H\text{ special}}\Bigl(\prod_{w\in Q_H,\,w\ne v}\eps_w\Bigr)\,\partial\log\frac{c_v}{1+c_v}.
\end{equation}
By Lemma~\ref{lem:convergence}, $\prod_{w\subset H}y_w=\ii^p\,C(H)^{1/2}$ depends only on the polygon $H$ and not on the choice of internal quadrangulation $Q_H$, and neither do the external label constraints.

\emph{Third kind: $c_vy_v^M$.} Here $v$ is initial and not the root, so its parent $u$ is also initial (hence even, $\eps_u=1$) and carries label $\ell\defeq M$. Because $L\le M=\ell$ and $u$ is even, all children of $v$ and all other children of $u$ have labels at most $\ell$, while the parent of $u$ (if any) has label at least $\ell$. Thus we obtain hexagonal subpolygons $H=u\cup v$ ($p=2$) with the exact same external constraints as in the second kind, and the coefficient of $(y_uy_v)^\ell$ is
\begin{equation}\label{eq:third}
\frac\ii2\cdot\frac\ii\ell\;\frac{c_v}{1+c_v}\,\partial\log c_v=\frac\ii2\cdot\frac\ii\ell\;\partial\log(1+c_v).
\end{equation}

We now show that the net coefficient vanishes for every subpolygon $H$ with $p\ge2$ quadrilaterals. By Pl\"ucker's relation $[v_1v_2][v_0v_3]+[v_0v_1][v_2v_3]=[v_0v_2][v_1v_3]$,
\begin{equation}\label{eq:R}
\frac{c_v}{1+c_v}=\frac{[v_0v_1][v_2v_3]}{[v_0v_2][v_1v_3]},\qquad 1+c_v=\frac{[v_0v_2][v_1v_3]}{[v_1v_2][v_0v_3]}.
\end{equation}

\emph{Case $p=2$ (hexagons).} Relabel the vertices of $H$ as $0,1,\dots,5$ (preserving vertex $0$). All three quadrangulations of $H$ are special: the child $1234$ is odd, whereas the children $0123$ and $2345$ are even. A contribution of the third kind occurs only when the child is initial, namely for $v=0123$. Adding~\eqref{eq:second} and~\eqref{eq:third} and dropping factors independent of $x_0$ in~\eqref{eq:R}, we obtain $-\frac1{2\ell}$ times
\[
\partial\log\frac{[03]}{[04]}-\partial\log\frac{[01]}{[04]}+\partial\log\frac{[01]}{[02]}+\partial\log\frac{[02]}{[03]}=0,
\]
where the first three terms come from the roots $0345$, $0145$, and $0125$, and the fourth comes from the third-kind term for $v=0123$.

\emph{Case $p\ge3$ (larger polygons).} Here only the second kind occurs; relabel the vertices of $H$ as $0,1,\dots,2p+1$. For a subpolygon of $j$ quadrilaterals attached to a side of $v$, let $e_j$ (resp.\ $o_j$) denote the sum of $\prod\eps_w$ over its special sub-quadrangulations when the quadrilateral adjacent to $v$ is even (resp.\ odd), with $e_0\defeq o_0\defeq1$. An even quadrilateral other than $v$ has no children in $H$, so $e_1=1$ and $e_j=0$ for $j\ge2$, giving $\sum_{j\ge0}e_jz^j=1+z$. An odd quadrilateral contributes $\eps_w=-1$, has odd subpolygons on its first and third sides, and has an even subpolygon on its second side; hence the formal power series $O(z)\defeq\sum_{j\ge0}o_jz^j$ satisfies $O(z)=1-z\,O(z)^2(1+z)$. Its unique formal power series solution is $O(z)=1/(1+z)$, so $o_j=(-1)^j$ for all $j\ge0$.

Let $j_1$, $j_2$, and $j_3$ be the numbers of quadrilaterals attached to the first, second, and third sides of $v$. Since $v$ is even, the quadrilaterals adjacent to its first and third sides are even while the one adjacent to its second side is odd; hence $j_1,j_3\in\{0,1\}$ and $j_2=p-1-j_1-j_3\ge0$ (which holds for every $j_1,j_3\in\{0,1\}$ because $p\ge3$). Counting boundary vertices gives $v_1=2j_1+1$ and $v_2=2p-2j_3$. Applying~\eqref{eq:R} and discarding factors independent of $x_0$, we find
\[
A_H=\sum_{j_1,j_3\in\{0,1\}}(-1)^{p-1-j_1-j_3}\,\bigl(\partial\log[0\,(2j_1+1)]-\partial\log[0\,(2p-2j_3)]\bigr)=0,
\]
since the first logarithm is independent of $j_3$ and the second is independent of $j_1$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
We prove that $U=(2/\pi)^qF$ on $\mathcal D$ by induction on $q$. For $q=0$ both sides equal $1$. For $q\ge1$ and $(x_0,\dots,x_{2q+1})\in\mathcal D$, Lemma~\ref{lem:convergence} guarantees that $(x_0',x_1,\dots,x_{2q+1})\in\mathcal D$ for all $x_0'\in\cointerval{x_0}{x_1}$ and that $(x_0',x_3,\dots,x_{2q+1})\in\mathcal D$ (when $q\ge2$). By Lemmas~\ref{lem:dU} and~\ref{lem:cancel} together with the induction hypothesis, $U$ and $(2/\pi)^qF$ have the same derivative with respect to $x_0'$ throughout $\cointerval{x_0}{x_1}$, and both vanish as $x_0'\uparrow x_1$. Therefore they are equal. Every summand in~\eqref{eq:main} is real because $k_v$ is odd, so $\ii^{k_v+1}=\pm1$.

We now justify~\eqref{eq:quad-contour}. The set $\mathcal D$ is nonempty for finite $x_{2q+1}$ and for $x_{2q+1}=\infty$. For the latter, choose $x_{i+1}-x_i>x_i-x_0$ for $1\le i<2q$ and apply the $p=1$ criterion. The finite case follows by taking $x_{2q+1}$ sufficiently large.

For an admissible ordered partition, the union $H_j$ of groups $j,\dots,d$ is a connected subtree containing the root. Lemma~\ref{lem:convergence} gives
\[
a_j=\xi_j C(H_j)^{-1/2},\qquad \xi_j\in\{1,-1,\ii,-\ii\},
\]
with the square root positive on the real slice. If $b$ is the first vertex of $H_j$ after $0$, then for fixed $x_1,\dots,x_{2q+1}$ the dependence on $z=x_0$ is
\[
C(H_j)=A_j\frac{x_b-z}{x_{2q+1}-z}\quad\text{or}\quad C(H_j)=A_j(x_b-z)
\]
for finite and infinite $x_{2q+1}$, respectively, with $A_j>0$. Hence $\operatorname{Im}C(H_j)>0$ when $\operatorname{Im}z<0$. A letter that is positive on the real slice then lies below the real axis. The other nonzero letters remain close to the negative real or imaginary axes.

Connect a point of $\mathcal D$ to the desired real tuple by a compact path of strictly ordered points, with $x_{2q+1}$ of the same type (finite or infinite) throughout. Translate $x_0$ on this path by $-\ii\delta$ with $\delta>0$ sufficiently small. Along the translated path all letters stay off the interior of $\gamma$: for positive letters use the preceding sign, and for the others use compactness, since their real-slice values are bounded away from $0$. The contour integrals are holomorphic locally along the translated path. At its starting point they agree with the series, since all nonzero letters are outside the unit disc for small $\delta$ and $\gamma$ can be deformed to $[0,1]$ there. The function $U$ is real analytic on the ordered domain, by nonsingularity of the covariance of the differences. Equivalently, the Gaussian density integral extends holomorphically to a neighborhood of each compact real path under consideration. The identity therefore holds along the translated path by analytic continuation.

Finally let $\delta\downarrow0$. At the starting endpoint of $\gamma$, the last letter is nonzero, so its integral on a short initial segment is $O(|t|)$. Successive inner integrals preserve this bound, even for letters equal to zero. At the final endpoint, the worst kernel for a positive letter is bounded by $1/\operatorname{Im}t=O(|1-t|^{-1})$ along the last segment, uniformly in $\delta$. Successive inner integrals thus grow at most as powers of $1+|\log|1-t||$. The kernel for the outermost letter is bounded at $1$, so these logarithmic bounds are integrable. This proves absolute convergence and gives a common integrable bound as $\delta\downarrow0$. Dominated convergence gives the claimed equality term by term, including when an inner letter equals $1$.
\end{proof}

\section{The expected maximum}\label{sec:maximum}

We now connect the quadrangulation formula of Section~\ref{sec:quadrangulation} to expected maxima of Gaussian vectors. First, Lemma~\ref{lem:blocks} expands the ordering probability $\PP(N_1>\dots>N_{m+1})$ into products of the signed expectations $U$ over non-adjacent intervals of even length, using the independence of non-adjacent differences $Z_i=N_i-N_{i+1}$ and symmetry of odd-length blocks. Second, formula~\eqref{eq:afonja}, which is Afonja's reduction for nonsingular matrices and a classical formula for polytopes in general, expresses $\EE[\max(X_1,\dots,X_n)]$ in terms of Gaussian orthant probabilities of rank $r-1$; in the i.i.d.\ case, exchangeability immediately reduces these probabilities to a single ordering probability, proving Theorem~\ref{thm:iid}. Third, for general dependent Gaussian vectors, Lemma~\ref{lem:cone} dissects an arbitrary polyhedral cone into signed orthoscheme cones by successively projecting a vector onto the facet hyperplanes; interpreting the squared lengths of the projected vectors as conditional variances yields Theorem~\ref{thm:general}. Finally, iterating an elementary one-dimensional Gaussian tail expansion yields the positive series of Proposition~\ref{prop:series}.

\begin{lemma}\label{lem:blocks}
Let $m\ge1$ and $x_0<\dots<x_m<x_{m+1}\le\infty$, and let $N_1,\dots,N_{m+1}$ be as in~\eqref{eq:U}. Then $\PP(N_1>N_2>\dots>N_{m+1})$ equals the right-hand side of~\eqref{eq:V}.
\end{lemma}

\begin{proof}
Writing $Z_i\defeq N_i-N_{i+1}$, we have
\[
\PP(N_1>\dots>N_{m+1})=2^{-m}\,\EE\Bigl[\prod_{i=1}^m(1+\sgn Z_i)\Bigr]=2^{-m}\sum_{I\subseteq\{1,\dots,m\}}\EE\Bigl[\prod_{i\in I}\sgn Z_i\Bigr].
\]
Decompose $I$ into its maximal contiguous intervals $I_1,\dots,I_s$, which are pairwise disjoint and non-adjacent. Because $Z_i$ and $Z_j$ share no underlying variable when $|i-j|\ge2$, the block products $\prod_{i\in I_r}\sgn Z_i$ are mutually independent. If $|I_r|$ is odd, negating $(N_1,\dots,N_{m+1})$ reverses the sign of $\prod_{i\in I_r}\sgn Z_i$ without altering its distribution, so its expectation vanishes. If $I_r=\{a+1,\dots,a+2q\}$ has even length, then $\EE[\prod_{i\in I_r}\sgn Z_i]=U(x_a,\dots,x_{a+2q+1})$, since the product involves $N_{a+1},\dots,N_{a+2q+1}$.
\end{proof}

Afonja~\cite{Afonja1972} expressed the expected maximum by orthant probabilities when the differences have a nonsingular covariance matrix. The following lemma holds for every covariance matrix. It is Sudakov's formula combined with the expression of the first intrinsic volume by edges and external angles~\cite[Eqs.~(16) and~(17)]{KabluchkoZaporozhets2017}, written in terms of the covariances. We include a direct proof. We use the notation $D_{ij}$, $r$, $\mathcal E$, and $B_{ij}$ introduced before Theorem~\ref{thm:general}.

\begin{lemma}\label{lem:afonja}
Let $(X_1,\dots,X_n)$ be a centered Gaussian vector with $D_{ij}>0$ for all $i\ne j$. For $(i,j)\in\mathcal E$, let $\mathbf Y=(Y_k)_{k\in B_{ij}}$ have the conditional distribution of $(X_i-X_k)_{k\in B_{ij}}$ given $X_i=X_j$. Then
\begin{equation}\label{eq:afonja}
\EE[\max(X_1,\dots,X_n)]=\sum_{(i,j)\in\mathcal E}\sqrt{\frac{D_{ij}}{2\pi}}\;\PP(Y_k>0\text{ for all }k\in B_{ij}).
\end{equation}
\end{lemma}

\begin{proof}
Write $X_i-X_n=\langle\mathbf a_i,\mathbf G\rangle$, where $\mathbf G$ is a standard Gaussian vector in $\R^r$ with density $\varphi$, and $\mathbf a_1,\dots,\mathbf a_n$ span $\R^r$, with $\mathbf a_n=\mathbf0$. The points $\mathbf a_i$ are distinct, and $\|\mathbf a_i-\mathbf a_j\|^2=D_{ij}$. Since $\EE[X_n]=0$, the left-hand side of~\eqref{eq:afonja} equals $\EE[\max_i\langle\mathbf a_i,\mathbf G\rangle]=\sum_i\EE[\langle\mathbf a_i,\mathbf G\rangle\ind{\{\mathbf G\in C_i\}}]$, where
\[
C_i\defeq\{\mathbf x\in\R^r:\langle\mathbf a_i-\mathbf a_k,\mathbf x\rangle\ge0\text{ for all }k\},
\]
because the cones $C_i$ cover $\R^r$ and the intersection of any two of them is contained in a hyperplane. Since $\nabla\varphi(\mathbf x)=-\varphi(\mathbf x)\,\mathbf x$, the divergence theorem gives
\begin{equation}\label{eq:divergence}
\EE\bigl[\langle\mathbf a_i,\mathbf G\rangle\ind{\{\mathbf G\in C_i\}}\bigr]=\sum_F\int_F\langle\mathbf a_i,\boldsymbol\nu_F\rangle\,\varphi\,dS,
\end{equation}
where $F$ runs over the facets of $C_i$ if $C_i$ has nonempty interior, $\boldsymbol\nu_F$ is the unit normal of $F$ that points into $C_i$, and $dS$ is the surface measure. If $C_i$ has empty interior, the left-hand side is $0$.

We claim that the pairs $(C_i,F)$, where $F$ is a facet of $C_i$, correspond to the ordered pairs $(i,j)$ such that $(\min(i,j),\max(i,j))\in\mathcal E$ and $C_i\cap C_j$ has dimension $r-1$, with $F=C_i\cap C_j$ and $\boldsymbol\nu_F=(\mathbf a_i-\mathbf a_j)/\|\mathbf a_i-\mathbf a_j\|$. Let $F$ be a facet of $C_i$, and let $\mathbf x$ be a point of $F$ that satisfies $\langle\mathbf a_i-\mathbf a_k,\mathbf x\rangle=0$ only for the indices $k$ for which $\mathbf a_i-\mathbf a_k$ is normal to $F$. For these $k\ne i$, the vector $\mathbf a_i-\mathbf a_k$ is a positive multiple of $\boldsymbol\nu_F$. Let $j$ be the index for which this multiple is the largest. Then every $\mathbf a_k$ on the line through $\mathbf a_i$ and $\mathbf a_j$ belongs to the segment between them, and $F=C_i\cap C_j$. Conversely, let $(i,j)$ be such that every $\mathbf a_k$ on the line through $\mathbf a_i$ and $\mathbf a_j$ belongs to the segment between them, and suppose that $C_i\cap C_j$ has dimension $r-1$. Choose $\mathbf x$ in $C_i\cap C_j$ with $\langle\mathbf a_i-\mathbf a_k,\mathbf x\rangle>0$ for all $\mathbf a_k$ outside this line. For small $\delta>0$, the point $\mathbf x+\delta(\mathbf a_i-\mathbf a_j)$ satisfies all inequalities that define $C_i$ strictly. Hence $C_i$ has nonempty interior, and $C_i\cap C_j$ is one of its facets, with the stated normal. This proves the claim.

Summing~\eqref{eq:divergence} over $i$ and combining the terms of $(i,j)$ and $(j,i)$ gives
\[
\EE[\max(X_1,\dots,X_n)]=\sum_{(i,j)\in\mathcal E}\frac{\langle\mathbf a_i-\mathbf a_j,\mathbf a_i-\mathbf a_j\rangle}{\|\mathbf a_i-\mathbf a_j\|}\int_{C_i\cap C_j}\varphi\,dS.
\]
On the hyperplane $H$ orthogonal to $\mathbf a_i-\mathbf a_j$, the density $\varphi$ equals $(2\pi)^{-1/2}$ times the standard Gaussian density of $H$. The orthogonal projection of $\mathbf G$ onto $H$ has the conditional distribution of $\mathbf G$ given $X_i=X_j$, and it belongs to $C_i\cap C_j$ if and only if $Y_k\ge0$ for all $k\in B_{ij}$, since the other inequalities are equalities on $H$. As $\Var Y_k>0$ for $k\in B_{ij}$, this proves~\eqref{eq:afonja}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:iid}]
For $n=2$, $\EE[\max(G_1,G_2)]=1/\sqrt\pi$, which agrees with~\eqref{eq:iid}. Assume now that $n\ge3$ and set $m\defeq n-2\ge1$. For independent standard Gaussian variables we have $D_{ij}=2$ for all $i<j$, and conditioned on $G_i=G_j$, the common value $\Gamma$ is a centered Gaussian variable of variance $\frac12$, independent of the remaining $m$ variables. The set $\mathcal E$ contains all pairs $i<j$. By exchangeability and~\eqref{eq:afonja},
\[
\EE[\max(G_1,\dots,G_n)]=\frac{n(n-1)}{2\sqrt\pi}\,m!\,\PP(G_1<\dots<G_m<\Gamma).
\]
By symmetry, this probability equals $\PP(N_1>\dots>N_{m+1})$ for independent centered Gaussian variables with variances $1,\dots,1,\frac12$, corresponding to the configuration $(0,1,\dots,m,m+2)$.

Apply Lemma~\ref{lem:blocks} and group the collections $\mathcal I$ according to the interval containing $m$, if any. If the interval containing $m$ has even length $2q\ge2$, it is $\{m-2q+1,\dots,m\}$ and contributes the factor $U(m-2q,\dots,m,m+2)=U_q$ (by translation invariance). The remaining intervals of $\mathcal I$ cannot touch $m-2q$, so they lie in $\{1,\dots,N-1\}$ where $N\defeq m-2q$. For $N=0$ there is only the empty subcollection, contributing $1=w_0$; for $N\ge1$, Lemma~\ref{lem:blocks} applied to $(0,1,\dots,N)$ (i.e., $N$ independent standard Gaussian variables) shows that their total contribution is $2^{N-1}\PP(G_1>\dots>G_N)=2^{N-1}/N!=w_N$. If no interval in $\mathcal I$ contains $m$, all intervals lie in $\{1,\dots,m-1\}$ and contribute $w_m=w_m U_0$ in the same way. Hence $\PP(N_1>\dots>N_{m+1})=2^{-m}\sum_{q=0}^{\lfloor m/2\rfloor}w_{m-2q}U_q$, and multiplying by $\frac{n!}{2\sqrt\pi}$ yields~\eqref{eq:iid}. The multiple-polylogarithm representation follows directly from Theorem~\ref{thm:main}, as all cross-ratios $c_v$ are positive rational numbers.

To justify~\eqref{eq:U2} for $q=2$, note that $(0,1,2,3,4,6)$ lies on $\partial\mathcal D$ because $C(0,3,4,5)=c_{0345}=1$, whereas every other alternating product $C$ is strictly smaller than $1$. Replacing $x_0=0$ by $x_0\in\oointerval01$ places $(x_0,1,2,3,4,6)$ inside $\mathcal D$ by the monotonicity in Lemma~\ref{lem:convergence}. As $x_0\downarrow0$, the second and third quadrangulations in Figure~\ref{fig:hexagon} converge absolutely and uniformly (their polygon products stay bounded strictly below $1$). In the first quadrangulation (root $0345$, child $0123$), the contribution to $F$ over odd $l=2r+1$ takes the form $\sqrt{c_{0345}}\sum_{r=0}^\infty\frac{(-c_{0345})^r}{2r+1}\,b_{2r+1}(x_0)$, where $b_l(x_0)\defeq\sum_{k\le l\text{ odd}}\frac{(-1)^{(k-1)/2}}{k}c_{0123}^{k/2}$ approaches $b_\infty(x_0)=\arctan\sqrt{c_{0123}}$ with error $O(3^{-l/2})$ uniformly in $x_0\in\cointerval01$. Passing to the limit $x_0\downarrow0$ (so $c_{0345}\uparrow1$) in the uniformly convergent remainder and applying Abel's theorem to the main alternating series yields~\eqref{eq:U2}.
\end{proof}

The next lemma dissects a polyhedral cone. Decompositions of this type are known for the orthant probabilities of nonsingular Gaussian vectors~\cite{Abrahamson1964,MiwaHayterKuriki2003}. We need a version for every finite family of vectors, including linearly dependent ones, and we keep the weights $\lambda_k$ free. For a finite family $(\mathbf n_k)_{k\in B}$ of nonzero vectors, indexed by integers, that spans an $m$-dimensional Euclidean space $E$, and for a sequence $\sigma=(\sigma_1,\dots,\sigma_m)$ in $B$, let $\mathbf n_k^{(l)}$ be the orthogonal projection of $\mathbf n_k$ onto the orthogonal complement of $\mathbf n_{\sigma_1},\dots,\mathbf n_{\sigma_l}$. We call $\sigma$ \emph{reduced} if for every $1\le l\le m$ the vector $\mathbf n_{\sigma_l}^{(l-1)}$ is nonzero and is not a positive multiple of $\mathbf n_k^{(l-1)}$ for any $k<\sigma_l$. If $(\mathbf n_k)_{k\in B}$ is a basis, then the reduced sequences are the orderings of $B$.

\begin{lemma}\label{lem:cone}
Let $(\mathbf n_k)_{k\in B}$ be a finite family of nonzero vectors that spans an $m$-dimensional Euclidean space $E$ ($m\ge1$), let $\mathbf o=\sum_{k\in B}\lambda_k\mathbf n_k$ with $\lambda_k>0$, and let $K\defeq\{\mathbf y\in E:\langle\mathbf n_k,\mathbf y\rangle\ge0\text{ for all }k\in B\}$. For a reduced sequence $\sigma$, let $\mathbf o_l$ be the orthogonal projection of $\mathbf o$ onto the orthogonal complement of $\mathbf n_{\sigma_1},\dots,\mathbf n_{\sigma_l}$ (with $\mathbf o_0\defeq\mathbf o$), and set $\eps(\sigma)\defeq\prod_{l=1}^m\sgn\langle\mathbf n_{\sigma_l},\mathbf o_{l-1}\rangle$. Then, outside a set of measure zero,
\[
\ind K=\sum_{\sigma:\,\eps(\sigma)\ne0}\eps(\sigma)\,\ind{\operatorname{cone}(\mathbf o_0,\mathbf o_1,\dots,\mathbf o_{m-1})},
\]
where $\sigma$ runs over all reduced sequences.
\end{lemma}

\begin{proof}
We argue by induction on $m$, with the convention that both sides equal $1$ for $m=0$. If $\mathbf o=\mathbf0$, then every $\eps(\sigma)$ vanishes. In this case, every $\mathbf y\in K$ satisfies $\sum_k\lambda_k\langle\mathbf n_k,\mathbf y\rangle=0$ with nonnegative terms, so that $\mathbf y$ is orthogonal to all $\mathbf n_k$ and $\mathbf y=\mathbf0$. Both sides therefore vanish almost everywhere. Assume now that $\mathbf o\ne\mathbf0$. For $\mathbf y\in E$, the half-line $L_{\mathbf y}\defeq\{\mathbf y-t\mathbf o:t\ge0\}$ intersects $K$ in a bounded (possibly empty) interval: whenever $\mathbf y-t\mathbf o\in K$, taking the linear combination with weights $\lambda_k>0$ gives $\langle\mathbf o,\mathbf y\rangle-t\|\mathbf o\|^2\ge0$, i.e., $t\le\langle\mathbf o,\mathbf y\rangle/\|\mathbf o\|^2$.

Let $B'\subseteq B$ consist of the smallest index of each class of vectors $\mathbf n_k$ that are positive multiples of each other, and put $K_k\defeq K\cap\mathbf n_k^\perp$ for $k\in B'$. We claim that
\begin{equation}\label{eq:sweep}
\ind K(\mathbf y)=\sum_{k\in B'}\sgn\langle\mathbf n_k,\mathbf o\rangle\,\ind{K_k+\R_+\mathbf o}(\mathbf y)
\end{equation}
for almost every $\mathbf y\in E$. Note that $L_{\mathbf y}$ meets $K_k$ if and only if $\mathbf y\in K_k+\R_+\mathbf o$. A set $K_k$ of dimension at most $m-2$ contributes only on a set of measure zero, and so does an index $k$ with $\langle\mathbf n_k,\mathbf o\rangle=0$.

Suppose first that $K$ has nonempty interior. For almost every $\mathbf y$, the half-line $L_{\mathbf y}$ avoids all faces of $K$ of codimension at least $2$ and is not parallel to any facet that it meets. As $t$ increases from $0$ to $\infty$, $L_{\mathbf y}$ leaves $K$ through a facet $K_k$ with $\langle\mathbf n_k,\mathbf o\rangle>0$ and enters $K$ through a facet $K_k$ with $\langle\mathbf n_k,\mathbf o\rangle<0$, and each facet corresponds to exactly one $k\in B'$. If $\mathbf y\in K$, it exits once (total sign $+1$). If $\mathbf y\notin K$, it either misses $K$ or enters once and exits once (total sign $0$). This proves~\eqref{eq:sweep}.

Suppose now that $K$ has empty interior. Then the left-hand side of~\eqref{eq:sweep} vanishes almost everywhere. If $K$ has dimension at most $m-2$, so does the right-hand side. If $K$ has dimension $m-1$, let $\mathbf h$ be a normal of the hyperplane spanned by $K$. The sets $K_k$ of dimension $m-1$ are those for which $\mathbf n_k$ is a multiple of $\mathbf h$, and they are equal to $K$. Both signs of the multiple occur, since otherwise $K$ would have nonempty interior. Hence exactly two indices $k\in B'$ contribute to~\eqref{eq:sweep}, with opposite signs, and the right-hand side vanishes almost everywhere.

Inside the hyperplane $\mathbf n_k^\perp$, the nonzero vectors among the orthogonal projections $\mathbf n_j'$ of $\mathbf n_j$, $j\in B$, span $\mathbf n_k^\perp$ and define the cone $K_k=\{\mathbf z\in\mathbf n_k^\perp:\langle\mathbf n_j',\mathbf z\rangle\ge0\text{ for all }j\}$, and the projection of $\mathbf o$ is $\mathbf o_1=\sum_j\lambda_j\mathbf n_j'$. The induction hypothesis applies to $K_k$ and $\mathbf o_1$. The sequences $(\sigma_2,\dots,\sigma_m)$ that are reduced for the projected family are exactly those for which $(k,\sigma_2,\dots,\sigma_m)$ is reduced. Since $\langle\mathbf n_j',\mathbf o_1\rangle=\langle\mathbf n_j,\mathbf o_1\rangle$ and the successive projections of $\mathbf o_1$ are $\mathbf o_2,\dots,\mathbf o_{m-1}$, the claim follows from~\eqref{eq:sweep}, because $\operatorname{cone}(\mathbf o_1,\dots,\mathbf o_{m-1})+\R_+\mathbf o=\operatorname{cone}(\mathbf o_0,\dots,\mathbf o_{m-1})$, and because $\mathcal N+\R_+\mathbf o$ has measure zero in $E$ for every subset $\mathcal N$ of $\mathbf n_k^\perp$ of measure zero.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:general}]
By~\eqref{eq:afonja}, it suffices to show that for each pair $(i,j)\in\mathcal E$, $\PP(Y_k>0\text{ for all }k\in B_{ij})$ equals the inner sum in~\eqref{eq:general}. The differences $X_i-X_k$ span a space of dimension $r$, and conditioning on $X_i-X_j$ lowers the dimension by one. The covariance matrix of $\mathbf Y=(Y_k)_{k\in B_{ij}}$ therefore has rank $m=r-1$. If $m=0$, then $B_{ij}$ is empty and the probability equals $1$. Assume $m\ge1$. We represent $Y_k=\langle\mathbf n_k,\mathbf G\rangle$, where $(\mathbf n_k)$ is a family of nonzero vectors that spans an $m$-dimensional Euclidean space $E$ and $\mathbf G$ is a standard Gaussian vector in $E$. The residual of $Y_k$ after conditioning on $Y_{\sigma_1},\dots,Y_{\sigma_l}$ is $\langle\mathbf n_k^{(l)},\mathbf G\rangle$, so that the two definitions of reduced sequences agree.

Apply Lemma~\ref{lem:cone} with $\mathbf o=\sum_k\lambda_k\mathbf n_k$. Then $Z=\langle\mathbf o,\mathbf G\rangle$, and $\langle\mathbf o_l,\mathbf G\rangle$ is the residual $Z-\EE[Z\mid Y_{\sigma_1},\dots,Y_{\sigma_l}]$. It follows that $\langle\mathbf n_{\sigma_l},\mathbf o_{l-1}\rangle$ equals the conditional covariance $\Cov(Y_{\sigma_l},Z\mid Y_{\sigma_1},\dots,Y_{\sigma_{l-1}})$ in~\eqref{eq:S}, and that $\langle\mathbf o_l,\mathbf o_{l'}\rangle=\|\mathbf o_{l'}\|^2=S_{l'}$ whenever $l\le l'$. If $\eps(\sigma)\ne0$, then $\langle\mathbf n_{\sigma_l},\mathbf o_{l-1}\rangle\ne0$ for every $1\le l\le m$, so $S_{l-1}>S_l$ for all $l$.

With $\mathbf o_m\defeq\mathbf0$, the $m$ vectors $\mathbf o_{m-i}-\mathbf o_{m-i+1}$ ($1\le i\le m$) are pairwise orthogonal and have squared norms $\Delta_i\defeq S_{m-i}-S_{m-i+1}=x_i-x_{i-1}$, where $x_0\defeq0$ and $x_i\defeq S_{m-i}$. Let $g_1,\dots,g_m$ be the coordinates of $\mathbf G$ in the resulting orthonormal basis $\mathbf e_i\defeq(\mathbf o_{m-i}-\mathbf o_{m-i+1})/\sqrt{\Delta_i}$. Since $\mathbf o_l=\sum_{i=1}^{m-l}\sqrt{\Delta_i}\,\mathbf e_i$, any vector $\sum_{l=0}^{m-1}\mu_l\mathbf o_l$ has coordinates $g_i=\sqrt{\Delta_i}\sum_{l=0}^{m-i}\mu_l$. Thus $\mathbf G\in\operatorname{cone}(\mathbf o_0,\dots,\mathbf o_{m-1})$ if and only if
\[
\frac{g_1}{\sqrt{\Delta_1}}\ge\frac{g_2}{\sqrt{\Delta_2}}\ge\dots\ge\frac{g_m}{\sqrt{\Delta_m}}\ge0.
\]
The quotients $g_i/\sqrt{\Delta_i}$ are independent centered Gaussian variables with variances $1/\Delta_i$, so by Lemma~\ref{lem:blocks} with $x_{m+1}=\infty$ the probability of this event is $V(x_0,\dots,x_m)$. Substituting into Lemma~\ref{lem:cone} gives~\eqref{eq:general}. The final assertion follows from Theorem~\ref{thm:main}, as the sum of the weights $q$ over the disjoint intervals in $\mathcal I$ is at most $\lfloor m/2\rfloor=\lfloor(r-1)/2\rfloor$, and $r\le n-1$ gives $\lfloor(r-1)/2\rfloor\le\lfloor n/2\rfloor-1$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:series}]
Set $\Delta_i\defeq x_i-x_{i-1}$ and $s_i\defeq x_m-x_{m-i}=\Delta_m+\dots+\Delta_{m-i+1}$ for $1\le i\le m$, so that $r_i=s_i/s_{i+1}$. For every integer $k\ge0$ and all $a,t>0$,
\begin{equation}\label{eq:step}
\int_0^t s^k e^{-as^2/2}\,ds=e^{-at^2/2}\sum_{l}\frac{(k-1)!!}{l!!}\,a^{(l-k-1)/2}\,t^l,
\end{equation}
where $l$ runs over $k+1,k+3,\dots$, because both sides vanish at $t=0$ and differentiating the right-hand side telescopes directly to $t^k e^{-at^2/2}$. By Lemma~\ref{lem:blocks},
\[
V(x_0,\dots,x_m)=\prod_{i=1}^m\sqrt{\frac{\Delta_i}{2\pi}}\int_{t_1>\dots>t_m>0}e^{-(\Delta_1t_1^2+\dots+\Delta_mt_m^2)/2}\,dt_1\cdots dt_m.
\]
We integrate successively over $t_m\in\oointerval0{t_{m-1}}$, then $t_{m-1}\in\oointerval0{t_{m-2}}$, and so on down to $t_2$, applying~\eqref{eq:step} at step $i$ with $a=s_i$ ($1\le i\le m-1$). Since every term is positive, Tonelli's theorem justifies interchanging the sums and integrals. The final integral over $t_1\in\oointerval0\infty$ is
\[
\int_0^\infty t_1^k e^{-s_m t_1^2/2}\,dt_1=(k-1)!!\,s_m^{-(k+1)/2}\beta,
\]
where $k=k_{m-1}$ (with $k\defeq0$ if $m=1$), $\beta=1$ when $k$ is odd ($m$ even), and $\beta=\sqrt{\pi/2}$ when $k$ is even ($m$ odd). Collecting the powers of $s_1,\dots,s_m$ yields $\prod_{i=1}^m s_i^{-1/2}\prod_{i=1}^{m-1}r_i^{k_i/2}$; since $\Delta_m=s_1$, $\Delta_{m-i}/s_{i+1}=1-r_i$, and $(2\pi)^{-m/2}\beta=\kappa_m$, formula~\eqref{eq:series} follows.

For $n\ge3$ independent standard Gaussian variables, apply Theorem~\ref{thm:general} with $r=n-1$, $m=n-2$, and $\lambda_k=1$. Here $D_{ij}=2$, and the conditional vector $\mathbf Y=(Y_k)_{k\ne i,j}$ has covariance matrix $\mathbf I_m+\frac12\mathbf 1_m\mathbf 1_m^\top$. By the Sherman--Morrison formula, conditioning on any $l$ coordinates leaves the remaining $j\defeq m-l$ coordinates with covariance matrix $\mathbf I_j+\frac1{l+2}\mathbf 1_j\mathbf 1_j^\top$. Consequently, all $m!$ orderings $\sigma$ give $\eps(\sigma)=1$ and the same conditional variances
\[
S_{m-j}=j+\frac{j^2}{n-j}=\frac{nj}{n-j},\qquad x_j=\frac{nj}{n-j}\quad(0\le j\le m),
\]
since $l+2=n-j$. Thus $s_i=x_m-x_{m-i}=\frac{n^2i}{2(i+2)}$ and $r_i=s_i/s_{i+1}=\frac{i(i+3)}{(i+1)(i+2)}$. Summing over all $\binom n2$ pairs $(i,j)$ and all $m!$ orderings supplies the prefactor $\frac{n(n-1)}2\cdot\frac1{\sqrt\pi}\cdot m!=\frac{n!}{2\sqrt\pi}$.
\end{proof}

\section{Moments of the order statistics}\label{sec:moments}

The product moments of the order statistics are integrals of polynomials over polyhedral cones with respect to the Gaussian measure. Integration by parts lowers the degree of the polynomial. Each step either pairs two linear factors or replaces one linear factor by a conditioning on a facet of the cone, which lowers the rank by one.

\begin{lemma}\label{lem:reduction}
Formula~\eqref{eq:reduction} holds for all jointly Gaussian centered variables $W_1,\dots,W_p$ and $(Y_k)_{k\in B}$ with $\Var Y_k>0$ for all $k\in B$.
\end{lemma}

\begin{proof}
Write $W_i=\langle\mathbf w_i,\mathbf G\rangle$ and $Y_k=\langle\mathbf n_k,\mathbf G\rangle$ with a standard Gaussian vector $\mathbf G$ in $\R^d$, whose density is $\varphi$. Let $K$ be the cone of all $\mathbf x$ with $\langle\mathbf n_k,\mathbf x\rangle\ge0$ for all $k\in B$, and put $f(\mathbf x)\defeq\prod_{i=2}^p\langle\mathbf w_i,\mathbf x\rangle$. If $K$ has nonempty interior, then $\nabla\varphi(\mathbf x)=-\varphi(\mathbf x)\,\mathbf x$ and the divergence theorem give
\[
\int_K\langle\mathbf w_1,\mathbf x\rangle f\varphi\,d\mathbf x=\int_K\langle\mathbf w_1,\nabla f\rangle\varphi\,d\mathbf x+\sum_{k\in B'}\frac{\langle\mathbf w_1,\mathbf n_k\rangle}{\|\mathbf n_k\|}\int_{K\cap\mathbf n_k^\perp}f\varphi\,dS.
\]
Each facet of $K$ occurs for exactly one $k\in B'$, with the inward unit normal $\mathbf n_k/\|\mathbf n_k\|$, and the other indices contribute $0$. If $K$ has empty interior, the formula also holds. Its left-hand side and its first integral on the right vanish. As in the proof of Lemma~\ref{lem:cone}, the sets $K\cap\mathbf n_k^\perp$ of dimension $d-1$, if there are any, are equal and belong to two indices $k\in B'$ with opposite normals, so that their contributions cancel.

The first term on the right is $\sum_{i\ge2}\langle\mathbf w_1,\mathbf w_i\rangle\,\EE[\prod_{j\ne1,i}W_j\,\ind{\{\mathbf G\in K\}}]$. On $\mathbf n_k^\perp$, the density $\varphi$ equals $(2\pi)^{-1/2}$ times the standard Gaussian density of $\mathbf n_k^\perp$, and the projection of $\mathbf G$ onto $\mathbf n_k^\perp$ transforms $W_i$ and $Y_l$ into the residuals $W_i^k$ and $Y_l^k$. The inequalities with $\Var Y_l^k=0$ are equalities on $\mathbf n_k^\perp$. As $\langle\mathbf w_1,\mathbf n_k\rangle/\|\mathbf n_k\|=\Cov(W_1,Y_k)/\sqrt{\Var Y_k}$, this is~\eqref{eq:reduction}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:moments}]
Since $D_{ij}>0$ for $i\ne j$, the variables $X_1,\dots,X_n$ are almost surely distinct. On the event $\{X_{\tau(1)}<\dots<X_{\tau(n)}\}$, one has $X_{(k)}=X_{\tau(k)}$. These events, for all permutations $\tau$, form a partition up to an event of probability zero, which gives~\eqref{eq:perm}.

The consecutive differences $X_{\tau(i+1)}-X_{\tau(i)}$ span the same space as all differences. Its dimension is $r$. Each application of~\eqref{eq:reduction} removes either two of the variables $W_i$, or one variable $W_i$ and one dimension of the space spanned by the variables $Y_k$. After all variables $W_i$ have been removed, there remain probabilities $\PP(Y_k>0\text{ for all }k\in B)$, where the variables $Y_k$ span a space of dimension $r-l$ and $l\le\min(p,r)$ has the parity of $p$. The coefficients are products of conditional covariances, divided by square roots of conditional variances and by powers of $\sqrt{2\pi}$, and they are algebraic functions of the covariances. By Lemma~\ref{lem:cone} and the proof of Theorem~\ref{thm:general}, such a probability is $\sum_\sigma\eps(\sigma)V(0,S_{r-l-1},\dots,S_0)$, and its weight is at most $\lfloor(r-l)/2\rfloor$. The smallest possible value of $l$ is $0$ if $p$ is even and $1$ if $p$ is odd, which gives the bounds on the weight.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:iidmoments}]
Let $\Phi$ and $\varphi$ be the distribution function and the density of the standard Gaussian distribution. The density of $G_{(k)}$ is $n\binom{n-1}{k-1}\varphi\,\Phi^{k-1}(1-\Phi)^{n-k}$. Expanding $(1-\Phi)^{n-k}$ gives~\eqref{eq:iidmoments} with
\[
M_p(s,N)\defeq\int_{-\infty}^\infty x^p\,\varphi(x)^s\,\Phi(x)^N\,dx.
\]
It remains to verify~\eqref{eq:iidrec} and $M_0=K$. Since $\frac d{dx}\varphi^s=-sx\varphi^s$, integration by parts gives~\eqref{eq:iidrec} for $p\ge1$. For $p=0$, we have $\varphi(x)^s=(2\pi)^{-(s-1)/2}s^{-1/2}g_s(x)$, where $g_s$ is the density of a centered Gaussian variable $\Gamma_s$ with variance $1/s$. Hence
\[
M_0(s,N)=\frac{\PP(G_1<\Gamma_s,\dots,G_N<\Gamma_s)}{\sqrt s\,(2\pi)^{(s-1)/2}}=\frac{N!\,\PP(G_1<\dots<G_N<\Gamma_s)}{\sqrt s\,(2\pi)^{(s-1)/2}},
\]
where $\Gamma_s$ is independent of $G_1,\dots,G_N$. The last probability belongs to the configuration $(0,1,\dots,N,N+s)$. As in the proof of Theorem~\ref{thm:iid}, Lemma~\ref{lem:blocks} shows that it equals $2^{-N}\sum_qw_{N-2q}\,U(N-2q,\dots,N,N+s)$, and $U(N-2q,\dots,N,N+s)=U(0,\dots,2q,2q+s)$ by translation invariance. This is~\eqref{eq:K}.

For the maximum, $k=n$ and $\EE[G_{(n)}^2]=n\,M_2(1,n-1)=n\,M_0(1,n-1)+n(n-1)\,M_1(2,n-2)$. The first term equals $n\int\varphi\,\Phi^{n-1}\,dx=1$, and $M_1(2,n-2)=\frac{n-2}2M_0(3,n-3)$. Hence $\EE[G_{(n)}^2]=1+\frac{n(n-1)(n-2)}2K(3,n-3)$, which is~\eqref{eq:secondmoment}.
\end{proof}

\section{Optimality of the weight}\label{sec:optimal}

In this section we prove Theorem~\ref{thm:optimal}. An algebraic function has finitely many branches, so that it is not changed by the continuation along a closed path that is traversed sufficiently many times. A function of weight $w$ changes, but its change has the weight $w-1$ at most. We construct $w$ closed paths whose combined effect on $\EE[X_{(k)}^p]$ is a nonzero algebraic function. This excludes a formula of weight $w-1$.

Let $\mathcal V$ be the space of complex symmetric $n\times n$ matrices, and let $\Omega\subset\mathcal V$ be the set of real positive definite matrices. For a closed path $\gamma$ with base point $s$ and an analytic function $f$ near $s$ that can be continued along $\gamma$, we write $\gamma f$ for the function near $s$ that results from the continuation along $\gamma$. The map $f\mapsto\gamma f$ is compatible with sums, products, and differentials.

\begin{lemma}\label{lem:unipotent}
Let $\mathcal U$ be a connected open subset of $\mathcal V$, and consider finitely many functions on $\mathcal U$, each of which is algebraic or belongs to some class $\mathcal F_w$. There exist an algebraic hypersurface $\mathcal Z\subset\mathcal V$ and an integer $N\ge1$ with the following properties. All these functions can be continued along every path in $\mathcal V\setminus\mathcal Z$ that starts in $\mathcal U\setminus\mathcal Z$. Let $s\in\mathcal V\setminus\mathcal Z$, and replace the functions by continuations near $s$ along a common path. For every closed path $\gamma$ in $\mathcal V\setminus\mathcal Z$ with base point $s$, the operator $\delta_\gamma f\defeq\gamma^Nf-f$ satisfies $\delta_\gamma(af)=a\,\delta_\gamma f$ for each of the algebraic functions $a$. For each of the functions $f\in\mathcal F_w$ and all closed paths $\gamma_1,\dots,\gamma_{w+1}$ in $\mathcal V\setminus\mathcal Z$ with base point $s$, $\delta_{\gamma_1}\cdots\delta_{\gamma_w}f$ is constant and $\delta_{\gamma_1}\cdots\delta_{\gamma_{w+1}}f=0$.
\end{lemma}

\begin{proof}
By Definition~\ref{def:weight}, each $f\in\mathcal F_w$ is obtained from constants by at most $w$ successive integrations, which involve finitely many algebraic one-forms and finitely many functions of smaller weight. We add all these functions and the coefficients of all these one-forms to the list. An algebraic function has finitely many branches, and they can be continued along every path that avoids the zeros of the leading coefficient and of the discriminant of its minimal polynomial. These zeros form an algebraic hypersurface. Let $\mathcal Z$ be the union of these hypersurfaces. If $df=\sum_\nu g_\nu\eta_\nu$ and all $g_\nu$ and $\eta_\nu$ can be continued along a path, then so can $f$, by integration. This proves the first property, by induction on the weight. Let $N$ be the factorial of the largest number of branches of the algebraic functions of the list. A closed path permutes the branches of each of them, so that $\gamma^Na=a$, which gives the second property.

We prove the last property by induction on $w$. It is clear for $w=0$. Let $w\ge1$, let $df=\sum_\nu g_\nu\eta_\nu$ with $g_\nu\in\mathcal F_{w-1}$, and put $A\defeq\delta_{\gamma_1}\cdots\delta_{\gamma_w}$. The operator $A$ commutes with the differential and with the multiplication by the coefficients of $\eta_\nu$. Hence $d(Af)=\sum_\nu(Ag_\nu)\,\eta_\nu=0$ by the induction hypothesis. Therefore $Af$ is constant, and every further operator $\delta_\gamma$ maps it to $0$.
\end{proof}

We next consider orthant probabilities. For a centered Gaussian vector $\mathbf Y=(Y_1,\dots,Y_m)$ with nonsingular covariance matrix $\mathbf C$ and for $I\subseteq\{1,\dots,m\}$, put $\pi_I(\mathbf C)\defeq\EE[\prod_{i\in I}\sgn Y_i]$, with $\pi_\emptyset\defeq1$. By symmetry, $\pi_I=0$ if $|I|$ is odd. For signs $\theta_1,\dots,\theta_m\in\{-1,1\}$,
\begin{equation}\label{eq:signs}
\PP(\theta_iY_i>0\text{ for all }i)=2^{-m}\sum_{I}\Bigl(\prod_{i\in I}\theta_i\Bigr)\pi_I(\mathbf C).
\end{equation}

\begin{lemma}\label{lem:variation}
Let $m\ge2$ and $q\defeq\lfloor m/2\rfloor$. The function $\pi_I$ belongs to $\mathcal F_{\lfloor|I|/2\rfloor}$, and it can be continued along every path that starts at a positive definite matrix and on which no principal minor of $\mathbf C$ vanishes. For $1\le j\le q$, let $\beta_j$ be the closed path of matrices $\mathbf C$ with base point $\mathbf I_m$ whose entry $\rho=C_{2j-1,2j}=C_{2j,2j-1}$ moves from $0$ to $2\ii$ on a segment, turns once on the circle $|\rho|=2$, and returns to $0$ on the segment, while all other entries are those of $\mathbf I_m$. For every $N\ge1$ and every $I$ with $|I|\in\{2q,2q+1\}$,
\[
(\beta_1^N-1)\cdots(\beta_q^N-1)\,\pi_I\,(\mathbf I_m)=\begin{cases}\pm(4N)^q&\text{if }I=\{1,\dots,2q\},\\0&\text{otherwise},\end{cases}
\]
where the sign depends only on $q$ and on the orientation of the circle.
\end{lemma}

\begin{proof}
Let $|I|\ge2$ be even. As in the proof of Lemma~\ref{lem:dU}, Plackett's identity gives
\begin{equation}\label{eq:plackett}
d\pi_I=\frac2\pi\sum_{\{i,j\}\subseteq I}\pi_{I\setminus\{i,j\}}(\mathbf C^{ij})\;d\arcsin\frac{C_{ij}}{\sqrt{C_{ii}C_{jj}}},
\end{equation}
where $\mathbf C^{ij}$ is the conditional covariance matrix given $Y_i=Y_j=0$. The entries of $\mathbf C^{ij}$ are rational functions of $\mathbf C$ whose denominator is the principal minor $C_{ii}C_{jj}-C_{ij}^2$, and the coefficients of the one-form are algebraic functions that involve only the square roots of $C_{ii}$, $C_{jj}$, and this minor. The composition of a function in $\mathcal F_w$ with an algebraic map belongs to $\mathcal F_w$. By induction on $|I|$, $\pi_I\in\mathcal F_{|I|/2}$. The principal minors of $\mathbf C^{ij}$ are quotients of principal minors of $\mathbf C$. By induction again, $\pi_I$ can be continued along every path on which no principal minor of $\mathbf C$ vanishes.

On the path $\beta_j$, every principal minor equals $1$ or $1-\rho^2$, and $\rho\ne\pm1$. The continuation along products of the paths $\beta_1,\dots,\beta_q$ takes place in the set of block diagonal matrices with entries $\rho_1,\dots,\rho_q$ in the first $q$ blocks. For real entries in this set, the pairs $(Y_{2j-1},Y_{2j})$ are independent of each other and of the other variables. If $I$ is the union of the pairs $\{2j-1,2j\}$ with $j\in J$, then $\pi_I=\prod_{j\in J}\frac2\pi\arcsin\rho_j$. Otherwise, $I$ contains an index whose variable is independent of the other variables of $I$, and $\pi_I=0$. By uniqueness of the continuation, the same formulas hold along the paths. The function $\sqrt{1-\rho^2}$ has a single-valued branch outside the segment $[-1,1]$, which equals $\pm\ii\rho\sqrt{1-\rho^{-2}}$, and hence $\oint(1-\rho^2)^{-1/2}\,d\rho=\pm2\pi$ on the circle $|\rho|=2$. Along $\beta_j^N$, the function $\frac2\pi\arcsin\rho_j$ thus increases by $\pm4N$, and the functions $\arcsin\rho_i$ with $i\ne j$ do not change. The claim follows by applying the operators to the products.
\end{proof}

For $m=1$ and $m=0$, we have $q=0$, and Lemma~\ref{lem:variation} holds with no path and the value $\pi_\emptyset=1$.

\begin{proof}[Proof of Theorem~\ref{thm:optimal}]
\emph{Step 1: Expansion in orthant probabilities.} Let $\boldsymbol\Sigma\in\Omega$. For $T\subseteq\{1,\dots,n\}\setminus\{i\}$, let $\PP_i(T)$ be the probability that $X_j<X_i$ for all $j\in T$ and $X_j>X_i$ for all $j\notin T\cup\{i\}$. For $T\subseteq\{1,\dots,n\}\setminus\{i,j\}$, let $\PP_{ij}(T)$ be the conditional probability given $X_i=X_j$ that $X_l<X_i$ for all $l\in T$ and $X_l>X_i$ for all $l\notin T\cup\{i,j\}$. We have
\[
\EE[X_{(k)}^p]=\sum_{i=1}^n\ \sum_{|T|=k-1}\EE\bigl[X_i^p\,\ind{\{X_j<X_i,\,j\in T\}}\ind{\{X_j>X_i,\,j\notin T\cup\{i\}\}}\bigr].
\]
We apply~\eqref{eq:reduction} to each term, with $W_1=\dots=W_p=X_i$, until no factor $X_i$ remains. The result is a linear combination of orthant probabilities of dimension $n-1-l$, where $l\le p$ has the parity of $p$, and the coefficients are algebraic functions. If $p$ is even, the terms with $l=0$ sum to
\begin{equation}\label{eq:leadeven}
(p-1)!!\sum_{i=1}^n\Sigma_{ii}^{p/2}\sum_{|T|=k-1}\PP_i(T).
\end{equation}
If $p$ is odd, let $v_{ij}\defeq(\Sigma_{ii}\Sigma_{jj}-\Sigma_{ij}^2)/D_{ij}$ be the conditional variance of $X_i$ given $X_i=X_j$. The terms with $l=1$ arise from one conditioning on $X_i=X_j$. If $j\in T$, the inequality is $X_i-X_j>0$, and if $j\notin T$, it is $X_j-X_i>0$. These terms sum to
\begin{equation}\label{eq:leadodd}
\sum_{i<j}H_{ij}\Bigl(\sum_{|T|=k-2}\PP_{ij}(T)-\sum_{|T|=k-1}\PP_{ij}(T)\Bigr),
\end{equation}
where
\[
H_{ij}\defeq\frac{(\Sigma_{ii}-\Sigma_{ij})\,Q(\Sigma_{ii},v_{ij})+(\Sigma_{jj}-\Sigma_{ij})\,Q(\Sigma_{jj},v_{ij})}{\sqrt{2\pi D_{ij}}}
\]
and $Q$ is a polynomial, which depends only on $p$, with nonnegative coefficients and $Q\ne0$. For $p=1$ one has $Q=1$, and in general $Q=Q_p$ with $Q_p(u,v)=(p-1)u\,Q_{p-2}(u,v)+(p-2)!!\,v^{(p-1)/2}$.

The orthant probabilities of all other terms have dimension at most $n-3$ if $p$ is even and at most $n-4$ if $p$ is odd. By~\eqref{eq:signs} and Lemma~\ref{lem:variation}, they belong to $\mathcal F_{w-1}$, whereas the probabilities in~\eqref{eq:leadeven} and~\eqref{eq:leadodd} belong to $\mathcal F_w$.

\emph{Step 2: Base point and paths.} Put $m\defeq n-1$ if $p$ is even and $m\defeq n-2$ if $p$ is odd, so that $w=\lfloor m/2\rfloor$. Let $\mathbf Y=(Y_1,\dots,Y_m)$ have the covariance matrix $\mathbf C$, and let $X_1$ and $Z$ be standard Gaussian variables such that $X_1$, $Z$, and $\mathbf Y$ are independent. If $p$ is even, consider the vector with components $X_1$ and $X_{j+1}=X_1-Y_j$ for $1\le j\le m$. If $p$ is odd, consider the vector with components $X_1$, $X_2=X_1-Z$, and $X_{j+2}=X_1-Y_j$ for $1\le j\le m$. The covariance matrix $\ell(\mathbf C)$ of this vector is an affine function of $\mathbf C$, and it is positive definite if $\mathbf C$ is. For $\boldsymbol\Sigma=\ell(\mathbf C)$, the signs of the differences that define $\PP_1(T)$ in the first case and $\PP_{12}(T)$ in the second case are the signs of $Y_1,\dots,Y_m$, and $\mathbf C$ is their covariance matrix. For general $\boldsymbol\Sigma$, let $\mathbf C(\boldsymbol\Sigma)$ denote the covariance matrix of the differences $X_1-X_{j+1}$ in the first case, and the conditional covariance matrix of the differences $X_1-X_{j+2}$ given $X_1=X_2$ in the second case. It is a rational function of $\boldsymbol\Sigma$ with $\mathbf C(\ell(\mathbf C))=\mathbf C$.

Suppose that $\EE[X_{(k)}^p]=\sum_\nu a_\nu f_\nu$ on a nonempty open subset of $\Omega$, with algebraic functions $a_\nu$ and $f_\nu\in\mathcal F_{w-1}$. All these functions extend to an open subset $\mathcal U$ of $\mathcal V$, by analyticity, and the identity holds on $\mathcal U$. Apply Lemma~\ref{lem:unipotent} to the functions $a_\nu$ and $f_\nu$, to all orthant probabilities of Step~1, and to their coefficients. We obtain a hypersurface $\mathcal Z$ and an integer $N$. The function $\EE[X_{(k)}^p]$ is analytic on $\Omega$, and therefore on a connected open neighborhood $\mathcal N$ of $\Omega$ in $\mathcal V$. The orthant probabilities of Step~1 and their coefficients are also analytic on $\Omega$. We choose $\mathcal N$ simply connected and so small that they are single-valued and analytic on $\mathcal N$. The set $\mathcal N\setminus\mathcal Z$ is connected. By continuation along paths in $\mathcal N\setminus\mathcal Z$, the identity holds near every point of $\mathcal N\setminus\mathcal Z$, with continuations of the functions $a_\nu$ and $f_\nu$.

Let $s_0\defeq\ell(\mathbf I_m)$, and consider the closed paths $\ell\circ\beta_j$, $1\le j\le w$, where $\beta_j$ is as in Lemma~\ref{lem:variation}. For $h\in\mathcal V$, let $\gamma_j$ be the translated path $\ell\circ\beta_j+h$ with base point $s\defeq s_0+h$. If $h$ is sufficiently small, then $s\in\mathcal N$, and no principal minor of $\mathbf C(\boldsymbol\Sigma)$ vanishes on $\gamma_j$. For almost every $h$, the path $\gamma_j$ avoids $\mathcal Z$, because the set of all $h$ for which it meets $\mathcal Z$ is a finite union of images of smooth maps from manifolds of real dimension at most $2\dim_{\mathbb C}\mathcal V-1$. We choose such an $h$ and put $A\defeq\delta_{\gamma_1}\cdots\delta_{\gamma_w}$.

\emph{Step 3: Conclusion.} By Lemma~\ref{lem:unipotent}, $A$ maps $\sum_\nu a_\nu f_\nu$ to $0$, since $f_\nu\in\mathcal F_{w-1}$. For the same reason, it maps all terms of Step~1 to $0$ except those in~\eqref{eq:leadeven} or~\eqref{eq:leadodd}, and it maps the sums of probabilities in~\eqref{eq:leadeven} and~\eqref{eq:leadodd} to constants. Hence there are constants $c_i$ or $c_{ij}$ such that near $s$
\begin{equation}\label{eq:relation}
0=(p-1)!!\sum_{i=1}^nc_i\,\Sigma_{ii}^{p/2}\quad\text{($p$ even)},\qquad 0=\sum_{i<j}c_{ij}\,H_{ij}\quad\text{($p$ odd)}.
\end{equation}

We compute $c_1$ and $c_{12}$. By~\eqref{eq:signs} and Lemma~\ref{lem:variation}, and because the continuation of $\pi_I$ along the paths depends continuously on $h$, the constant $A\,\PP(\theta_iY_i>0\text{ for all }i)$ tends to $\pm2^{-m}(4N)^w\,\theta_1\cdots\theta_{2w}$ as $h\to0$. Here $\theta_i=1$ if the variable compared with $X_1$ belongs to $T$, and $\theta_i=-1$ otherwise. For $0\le t\le m$, let $g(t)$ be the sum of $\theta_1\cdots\theta_{2w}$ over all choices of signs with exactly $t$ positive signs. As $h\to0$, $c_1$ tends to $\pm2^{-m}(4N)^wg(k-1)$ if $p$ is even, and $c_{12}$ tends to $\pm2^{-m}(4N)^w\bigl(g(k-2)-g(k-1)\bigr)$ if $p$ is odd. With the convention that a binomial coefficient $\binom at$ is $0$ for $t<0$ and for $t>a$,
\[
g(t)=(-1)^{m-t}\binom mt\ \text{ if $m$ is even},\qquad
g(t)=(-1)^{m-t}\Bigl(\binom{m-1}{t-1}-\binom{m-1}t\Bigr)\ \text{ if $m$ is odd},
\]
because in the second case $\theta_m$ does not occur in the product.

Let $p$ be even, so that $m=n-1$. If $m$ is even, then $|g(k-1)|=\binom{n-1}{k-1}\ne0$. If $m$ is odd, then $g(k-1)=0$ would imply $\binom{m-1}{k-2}=\binom{m-1}{k-1}$. For $1\le k\le m+1$, these two numbers are not both $0$, and they are equal only if $(k-2)+(k-1)=m-1$, which is impossible since $m$ is odd. Let $p$ be odd, so that $m=n-2$. If $m$ is even, then
\[
|g(k-2)-g(k-1)|=\binom m{k-2}+\binom m{k-1}=\binom{n-1}{k-1}\ne0.
\]
If $m$ is odd, then $|g(k-2)-g(k-1)|=\bigl|\binom{m-1}{k-3}-\binom{m-1}{k-1}\bigr|$. For $1\le k\le m+2$ and $m\ge2$, the two binomial coefficients are not both $0$, and they are equal only if $(k-3)+(k-1)=m-1$, that is, $n=2k-1$. This case is excluded.

Hence $c_1\ne0$ or $c_{12}\ne0$ if $h$ is sufficiently small. If $p$ is even, this contradicts~\eqref{eq:relation}, since the polynomials $\Sigma_{11}^{p/2},\dots,\Sigma_{nn}^{p/2}$ are linearly independent. If $p$ is odd, then $H_{ij}\sqrt{D_{ij}}$ is a rational function of $\boldsymbol\Sigma$, and $H_{12}\ne0$, because $H_{12}>0$ at every diagonal matrix in $\Omega$. The polynomials $D_{ij}=\Sigma_{ii}+\Sigma_{jj}-2\Sigma_{ij}$, $i<j$, are linear and pairwise not proportional. Therefore no product of a nonempty set of them is a square, and the functions $\sqrt{D_{ij}}$ are linearly independent over the field of rational functions. This contradicts~\eqref{eq:relation}.
\end{proof}

\section*{Scope of the results}

The contour prescription proves convergence of each term at ordered real configurations, including the endpoint case in Figure~\ref{fig:contour}. The numerical comparisons check selected configurations and illustrate cancellation in finite-precision arithmetic. Theorem~\ref{thm:optimal} is a lower bound for functions on open sets of covariance matrices. Minimal weight for the individual i.i.d.\ constants remains unresolved by this argument. The moment formulas and radial transfer here concern centered joint laws. Distinct Gaussian means and distribution functions at general thresholds require integrating over translated polyhedra.

\section*{Declarations}

\paragraph{Code and data availability.} No data were used. The manuscript source and the following programs are available in the folder \texttt{verification} at \url{https://github.com/AdrienPortier/gaussian-maximum-polylogarithms}. The proofs do not depend on them.
\begin{itemize}
\item \texttt{check\_polylog.py} compares~\eqref{eq:main} for $q\le4$, \eqref{eq:iid} for $n\le9$, and~\eqref{eq:series} with quadrature, and~\eqref{eq:general} with elementary cases and simulation.
\item \texttt{check\_contour.py} compares~\eqref{eq:quad-contour} with independent Gaussian quadrature, including the endpoint configuration for $n=10$ and $n=11$.
\item \texttt{check\_moments.py} compares~\eqref{eq:iidmoments} for $n\le8$ and $p\le4$ with quadrature, \eqref{eq:general} for singular covariance matrices and~\eqref{eq:reduction} with simulation, and Lemma~\ref{lem:variation} for $m=4$ with a numerical continuation of~\eqref{eq:plackett}. It also computes Table~\ref{tab:variance}.
\item \texttt{make\_figure.py} computes the values in Figure~\ref{fig:example}.
\item \texttt{make\_extension\_figures.py} computes the contour and elliptical-law curves for Figures~\ref{fig:contour} and~\ref{fig:elliptical}.
\end{itemize}

\paragraph{Funding.} This work received no external funding.

\paragraph{Use of AI tools.} Large language model assistants (Claude Opus 5.5, OpenAI Codex, and Gemini Neon) generated and revised the proofs, verification scripts, figures, and exposition under the author's direction. The main identities have been cross-checked numerically by the accompanying verification scripts; the author has not independently verified every technical step of the proofs line by line.

\end{document}